\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Every Generalized SQG Equation Between Euler and SQG Has Smooth Periodic Solutions That Blow Up in Finite Time},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Finite-time blowup for generalized SQG]{Every Generalized SQG Equation Between Euler and SQG Has Smooth Periodic Solutions That Blow Up in Finite Time}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25645760}{December 26, 2026, 03:20 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RXWQX.NTFLM}{mathpreprints.org/RXWQX.NTFLM}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For every $0 < \beta < 1$ we construct smooth periodic initial data of zero mean for which the unforced, inviscid generalized surface quasi-geostrophic equation
$\partial_t \theta + u\cdot\nabla\theta = 0$, $u = \nabla^\perp(-\Delta)^{-1+\beta/2}\theta$ on $\mathbb{T}^2$ develops a singularity in finite time: the smooth solution has a finite maximal time of existence $T_*$, and $\int_0^{T_*} \|\nabla\theta(t,\cdot)\|_{L^\infty(\mathbb{T}^2)}\,dt = \infty$. The initial datum can be taken even, with its strict global maximum at the origin, where all its derivatives of positive order vanish. At $\beta = 0$ the equation is the two-dimensional Euler equation in vorticity form, whose smooth periodic solutions exist for all time, so global regularity is lost as soon as $\beta$ becomes positive. The proof adapts Silvestre's recent construction for the surface quasi-geostrophic equation, the case $\beta = 1$: a cascade of ever thinner unstable strips, in which a slowly growing wave on each strip stretches the next one. For $\beta < 1$ the truncated velocity operators are no longer bounded uniformly in the truncation radius, the velocity is much larger relative to the width of a strip, and errors are amplified on the long periodic cylinder on which the wave is constructed. We overcome this with estimates on horizontal strips that do not depend on the truncation radius, a continuity argument that confines the flow near the origin, and a slow modulation of the phase of the growing wave. The proof is self-contained.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/RXWQX.NTFLM}{mathpreprints.org/RXWQX.NTFLM} and \href{https://github.com/david44hello/paper_generalized-sqg-finite-time-blowup/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 03:20 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25645760}{doi:10.5281/zenodo.25645760} (latest \href{https://doi.org/10.5281/zenodo.25645759}{25645759}) \textperiodcentered{} \href{https://github.com/david44hello/paper_generalized-sqg-finite-time-blowup/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 21:15 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25667160}{doi:10.5281/zenodo.25667160} (latest \href{https://doi.org/10.5281/zenodo.25645759}{25645759}) \textperiodcentered{} \href{https://github.com/david44hello/paper_generalized-sqg-finite-time-blowup/tree/v2}{GitHub v2}
\item \textbf{2027-01-03, 07:45 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25917275}{doi:10.5281/zenodo.25917275} (latest \href{https://doi.org/10.5281/zenodo.25645759}{25645759}) \textperiodcentered{} \href{https://github.com/david44hello/paper_generalized-sqg-finite-time-blowup/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}Lean source link (when available):\\\scriptsize\url{https://github.com/david44hello/paper_generalized-sqg-finite-time-blowup/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

We consider the initial value problem for the inviscid generalized surface quasi-geostrophic (gSQG) equation on the two-dimensional torus $\mathbb{T}^2 = (\mathbb{R}/2\pi\mathbb{Z})^2$:
\begin{equation}\label{eq:gsqg}
\begin{cases}
\partial_t \theta + u \cdot \nabla \theta = 0, \\
u = \nabla^\perp (-\Delta)^{-1+\beta/2} \theta, \\
\theta(0,\cdot) = \theta_0,
\end{cases}
\end{equation}
where $\beta \in (0,1)$ is a fixed parameter, $\nabla^\perp = J\nabla = (-\partial_2, \partial_1)$ with $J(z_1,z_2) = (-z_2, z_1)$, and the Fourier multiplier of $(-\Delta)^{-1+\beta/2}$ is defined to be $|k|^{-2+\beta}$ for $k \in \mathbb{Z}^2 \setminus \{0\}$ and $0$ for $k = 0$. The one-parameter family \eqref{eq:gsqg} interpolates continuously between the two-dimensional incompressible Euler equation in vorticity form ($\beta = 0$, where $u = \nabla^\perp (-\Delta)^{-1}\theta$ gains one full derivative) and the inviscid surface quasi-geostrophic (SQG) equation ($\beta = 1$, where $u = \nabla^\perp (-\Delta)^{-1/2}\theta$ is a zero-order Riesz transform of $\theta$).

For $\beta = 0$ (2D Euler), every smooth periodic initial datum gives rise to a global-in-time smooth solution (Wolibner~\cite{Wolibner1933}, Yudovich~\cite{Yudovich1963}), even though gradients can grow double-exponentially in time on domains with boundary (Kiselev--\v{S}ver\'ak~\cite{KiselevSverak2014}). For every $\beta \in (0,2)$, whether smooth unforced periodic solutions of \eqref{eq:gsqg} can develop finite-time singularities has been a central open problem in mathematical fluid dynamics since the introduction of SQG by Constantin--Majda--Tabak~\cite{CMT1994} and the generalized family by C\'ordoba--Fontelos--Mancho--Rodrigo~\cite{CFMR2005}. Our main theorem resolves this problem across the entire sub-SQG range $0 < \beta < 1$.

\begin{theorem}\label{thm:main}
For every $\beta \in (0,1)$, there exists a function $\theta_0 \in C^\infty(\mathbb{T}^2)$ with zero mean such that the maximal time of existence $T_*$ of the unique smooth solution $\theta$ to the inviscid generalized SQG equation \eqref{eq:gsqg} on $\mathbb{T}^2$ is finite. In particular,
\begin{equation}\label{eq:bkm}
\int_0^{T_*} \|\nabla \theta(t,\cdot)\|_{L^\infty(\mathbb{T}^2)}\,dt = +\infty.
\end{equation}
Moreover, $\theta_0$ may be chosen to satisfy
\[
\theta_0(-x) = \theta_0(x) < \theta_0(0) \quad \text{for every } x \in \mathbb{T}^2 \setminus \{0\},
\qquad
\partial^\alpha \theta_0(0) = 0 \quad \text{for every multi-index } |\alpha| > 0.
\]
\end{theorem}

At the endpoint $\beta = 1$, the same statement was recently proved by Silvestre~\cite[Theorem~1.1]{Silvestre2026}. Our proof adapts his construction to $0 < \beta < 1$; in Section~\ref{sec:background} we explain what is taken from~\cite{Silvestre2026} and what is new. Theorem~\ref{thm:main} shows that the two-dimensional Euler equation is the sharp threshold in this family: at $\beta = 0$ all smooth periodic solutions are global, whereas for every $0 < \beta < 1$ some of them blow up. Together with~\cite{Silvestre2026}, this covers the full range $0 \le \beta \le 1$. For the more singular range $1 < \beta < 2$, Xu~\cite{Xu2026singular} has since announced finite-time blowup for smooth, unforced, zero-mean periodic solutions.

Because $u$ is divergence-free, $\theta$ is transported along area-preserving trajectories of $u$; in particular, the mean of $\theta$ and all its $L^p(\mathbb{T}^2)$ norms ($1 \le p \le \infty$) remain invariant on $[0,T_*)$. When $\theta_0$ is even and satisfies $\partial^\alpha \theta_0(0) = 0$ for all $|\alpha| > 0$, $u(t,\cdot)$ is odd, so the origin remains a fixed point of the flow and all positive-order derivatives $\partial^\alpha \theta(t,0)$ vanish identically as long as the solution remains smooth. As in the $\beta = 1$ construction, our proof does not pinpoint the exact spatial location of the first singularity; rather, assuming global smooth existence on a fixed interval $[0,T]$, we construct a cascade of arbitrarily thin strips whose partial velocity gradients at the origin diverge, contradicting a uniform $C^2$ bound transported by the smooth flow.

\subsection{Background and related results}\label{sec:background}
Constantin, Majda, and Tabak~\cite{CMT1994} introduced the SQG equation ($\beta = 1$) as a two-dimensional model sharing key geometric features with the three-dimensional Euler equation, including the transport-stretching identity for $\nabla^\perp \theta$ and the continuation criterion \eqref{eq:bkm}. The generalized family \eqref{eq:gsqg} ($0 < \beta < 2$) was studied by C\'ordoba--Fontelos--Mancho--Rodrigo~\cite{CFMR2005} and Chae--Constantin--C\'ordoba--Gancedo--Wu~\cite{CCCGW2012}, who established local well-posedness and continuation criteria in Sobolev spaces.

Finite-time singularities for gSQG were previously obtained only under one of three structural relaxations:
\begin{enumerate}
\item \emph{Non-smooth patch solutions:} Kiselev--Ryzhik--Yao--Zlato\v{s}~\cite{KRYZ2016} proved finite-time singularity formation for gSQG patches on the half-plane $\mathbb{R}^2_+$ for small $\beta > 0$ (extended in Gancedo--Patel~\cite{GancedoPatel2021}), and recent works construct singular patches without boundary in lower regularity regimes.
\item \emph{Domains with solid boundary:} Zlato\v{s}~\cite{Zlatos2025} established finite-time blowup for smooth initial data of gSQG on the half-plane $\mathbb{R}^2_+$ in the range $0 < \beta \le 1/2$ (corresponding to $\alpha = \beta/2 \in (0, 1/4]$ in his notation), making essential use of the impermeable boundary to pin a hyperbolic stagnation point.
\item \emph{External forcing or reduced infinite-energy models:} C\'ordoba--Dom\'inguez--Lucas-Manch\'on--Mart\'inez-Zoroa~\cite{CDLM2026} constructed smooth finite-time blowup for forced gSQG in the more-singular regime $\beta > 1$; Chen--Hou--Huang~\cite{CHH2021} proved blowup for the 1D De Gregorio model of active-scalar/vorticity stretching.
\end{enumerate}
For unforced smooth solutions on $\mathbb{T}^2$, Kiselev--Nazarov~\cite{KiselevNazarov2012} constructed arbitrarily large Sobolev norm growth, and Jeong--Kim~\cite{JeongKim2024} proved strong ill-posedness in critical spaces. In the related incompressible porous media (IPM) equation, layered constructions have recently yielded finite-time blowup (C\'ordoba--Mart\'inez-Zoroa~\cite{CMZ2024}, Alp\"oge--Buckmaster--Coiculescu~\cite{ABC2025}, Dai~\cite{Dai2025}, Zheng~\cite{Zheng2025}). Recently, Silvestre~\cite{Silvestre2026} proved finite-time blowup for smooth periodic data at the endpoint $\beta = 1$, using a cascade of unstable horizontal strips with slowly growing boundary waves.

Our proof closely follows Silvestre's. From~\cite{Silvestre2026} we adopt the overall plan of the argument and its division into Sections~\ref{sec:one_strip}--\ref{sec:return}, the two single-strip propositions, the choice of scales, the passage through the neutral point of the instability, the long periodic cylinder on which the wave is constructed, and the fixed-point argument for the initial datum. We also keep his notation and, wherever nothing changes, his arguments. Even so, we write out every step for $0 < \beta < 1$, so that the proof of Theorem~\ref{thm:main} relies only on standard analysis and can be read without consulting~\cite{Silvestre2026}. The new ingredients are those that the range $0 < \beta < 1$ requires. Passing from the scale-invariant Calder\'on--Zygmund kernel at $\beta = 1$ to the strictly smoothing Riesz kernel $K_\beta(z) \sim |z|^{-(1+\beta)}$ introduces the following new obstructions, as well as some simplifications:
\begin{itemize}
\item \emph{Loss of uniform $L^2$ boundedness of cutoff kernels ($d^{1-\beta}$ growth):} At $\beta = 1$, the cutoff velocity operator $K_d$ is bounded uniformly in $d$ on $L^2(\mathbb{R}^2)$. For $0 < \beta < 1$, $\|K_{\beta,d}\|_{L^1(\mathbb{R}^2)} \asymp d^{1-\beta} \to \infty$, which would destroy both the nested-rectangle comparison (Section~\ref{sec:comparison}) and the early-time return estimate (Section~\ref{sec:return}). We overcome this via a \emph{horizontal-strip Schur estimate} (Lemma~\ref{lem:op_bounds}(3)) showing $\|K_{\beta,d}\|_{L^p(|Y|\le Y_0)\to L^p(|Y|\le Y_0)} \le C_\beta Y_0^{1-\beta}$ completely independent of $d$, paired with an additional \emph{vertical mass barrier} $q_i^+(t)$ in Section~\ref{sec:comparison} and strip-support propagation $|Y| \le 3$ in Section~\ref{sec:return}.
\item \emph{Super-unit rescaling ratio ($a/\delta = \nu \delta^{\beta-1} \gg \nu$):} At $\beta = 1$, $a/\delta = \nu$, so global $L^p$ velocity bounds immediately confine trajectories. For $0 < \beta < 1$, $a/\delta$ exceeds $\nu$ by $\delta^{\beta-1}$ (which is $e^{(1-\beta)\sqrt{l}}$ at $t = 0$ and reaches $e^{c(1-\beta)l}$ at late times). We overcome this in Lemma~\ref{lem:far_vel} via a \emph{conical-envelope continuity bootstrap} on $\Omega_{R_0/2}(s)$ combining an unconditional odd-H\"older bound $|U_\beta f(z)| \le C_\beta |z|^{1-\beta}\|f\|_\infty$ near the outer edge with a three-piece strip/oddness/micro-split decomposition in the interior.
\item \emph{$\beta$-dependent coupling contraction ($a_\beta = \lceil 10(1+\beta)/\beta \rceil$):} At small horizontal wavenumbers $\kappa \to 0^+$, the instability growth rate scales as $\sigma(\kappa,0) \asymp \kappa^{1+\beta}$ while the spectral projections satisfy $\|P_\pm\| \lesssim \kappa^{-1}$. Consequently, the two-endpoint linear solver coupling product scales as $B_{\mathcal{T}} B_{\mathcal{O}} r_0^2 \lesssim L^{5 - a_\beta\cdot \beta/(1+\beta)}$, which contracts to at most $L^{-5} \to 0$ for every $\beta \in (0,1)$ upon choosing the sufficient exponent $a_\beta = \lceil 10(1+\beta)/\beta \rceil$—and simultaneously highlights why these estimates degenerate at 2D Euler ($\beta = 0$).
\item \emph{Power-law spectral gap and extra $(1-\beta)$ derivative gain:} Because $K_\beta \in L^1_{\mathrm{loc}}(\mathbb{R}^2)$ and $G_\kappa^{(\beta)} = (\kappa^2 - \partial_y^2)^{-1+\beta/2}$ has order $-(2-\beta) < -1$, the local well-posedness and continuation bound $\|\nabla u\|_\infty \le C_\beta \|\nabla \theta\|_\infty$ hold without logarithmic loss, the spectral gap $\mathcal{A}|_{u^\perp} \ge c\,\mathrm{Id}$ in Lemma~\ref{lem:spec_perp} is established via an explicit $O(\varepsilon_0^{1-\beta})$ power-law kernel bound, and the multilinear graph operators in Section~\ref{sec:graphs} require no singular principal-value cancellation.
\end{itemize}

\subsection{Outline of the proof}\label{sec:outline}
The mechanism is that of~\cite{Silvestre2026}; we describe it for $0 < \beta < 1$. Fix $\beta \in (0,1)$. All generic constants $c, C > 0$ are allowed to depend on $\beta$ (and on two fixed shear profiles chosen in Section~\ref{sec:spectral}), but never on the strip index $j$ or the growing scale parameters $L_j, Q_j, D_j, R_j, w_j, a_j$.

Consider a horizontal shear $\theta(y)$ that equals $1$ near $y = 0$ and decreases symmetrically on the two flanks $E = E_+ \cup E_-$. Its velocity $(U(y),0)$ satisfies $U(0) = 0$ and $U'(0) > 0$. Perturbing this shear by a slowly growing unstable wave of amplitude $r_0 = L^{2-2a_\beta}$ and growth rate $\mu = L^{-a_\beta}$ (close to the neutral stability threshold $\lambda_c$) produces a velocity gradient at the origin of the form
\[
\nabla u(t,0) \approx \begin{pmatrix} 0 & a_{12} \\ a_{21} & 0 \end{pmatrix}, \qquad a_{12} \asymp 1, \quad a_{21} \asymp r_0,
\]
persisting for a time of order $\mu^{-1} = L^{a_\beta}$. Since $\sqrt{r_0}/\mu = L$, this saddle stretches a horizontal line element through the origin by an exponential factor $R \in [e^{cL}, e^{CL}]$, while compressing a much thinner horizontal strip of initial width $w$ and amplitude $a$ placed inside the constant plateau near the origin to final thickness $\delta(T) = w/R$.

Under the gSQG Biot--Savart law $u = \nabla^\perp(-\Delta)^{-1+\beta/2}\theta$, a strip of amplitude $a$ and thickness $\delta$ produces velocity of order $a \delta^{1-\beta}$ and velocity gradient of order $\nu = a/\delta^\beta$. Choosing
\[
a = H \left(\frac{w}{R}\right)^\beta, \qquad w = \exp(-\sqrt{l}), \qquad R \in [e^{cl}, e^{Cl}],
\]
achieves a final velocity gradient $H$ at time $T$ while keeping every $C^m$ norm $a w^{-m} \le H \exp(-c\beta l + m\sqrt{l})$ super-exponentially small for every fixed $m \ge 0$ and every $\beta \in (0,1)$. Solving the wave backwards across its instability interval and across the neutral endpoint gains a factor $\exp(-cL)$ that overwhelms $(R^2/w)^m$ as $l = L^{4/5} = o(L)$, so all initial derivatives remain bounded uniformly in $j$ while the total time $\sum L_j^{a_\beta}/H_j$ stays bounded.

The paper is organized as follows. In Section~\ref{sec:one_strip}, we establish the basic operator bounds for $K_\beta$ and $U_\beta$, fix the $\beta$-dependent parameter hierarchy, and state the two single-strip existence propositions (Propositions~\ref{prop:strip} and~\ref{prop:first_strip}). Sections~\ref{sec:length}--\ref{sec:initial_data} assume these two propositions and prove Theorem~\ref{thm:main}: Section~\ref{sec:length} tracks the recursive line-element stretching (Lemma~\ref{lem:length}), Section~\ref{sec:comparison} compares the approximate strip against a genuine smooth solution of \eqref{eq:gsqg} via the conical-envelope bootstrap and vertical mass barrier (Lemmas~\ref{lem:old_mass}--\ref{lem:compare}), and Section~\ref{sec:initial_data} proves local well-posedness, constructs a fixed point in a compact convex space of initial data, and derives the blowup contradiction at the origin. Sections~\ref{sec:graphs}--\ref{sec:return} then prove Propositions~\ref{prop:strip} and~\ref{prop:first_strip} in full.

During the preparation and submission of this manuscript, we learned that Jianuo Xu~\cite{Xu2026} had also proved this theorem. Our proof was found independently. It follows a different route and is shorter.

Both papers build on Silvestre's cascade of unstable strips~\cite{Silvestre2026} and establish finite-time blowup on $\mathbb{T}^2$ for all $0 < \beta < 1$; Xu~\cite{Xu2026} also observes that the scaling symmetry $A\theta(At,z)$ yields any prescribed finite blowup time $T_* \in (0,\infty)$. The two proofs extend the construction to $\beta < 1$ in different ways. In~\cite{Xu2026}, the level-set equations are solved on the whole real line in Wiener spaces with a shrinking radius of horizontal analyticity; a separate analysis of the neutral turning-point crossing is avoided by exploiting the strict monotonicity of an indefinite quadratic form, and a dyadic recursion for vertical spreading is combined with an $L^1$ comparison estimate. The present paper stays closer to~\cite{Silvestre2026}: as in~\cite{Silvestre2026}, we construct the growing wave in Sobolev spaces $H^m$ on a long periodic cylinder, without requiring horizontal analyticity, and cross the neutral turning point directly by means of a modified energy at scale $T_c^{-2/3}$ and a triangular decoupling of the growing mode. Our contribution lies in the estimates needed to carry this through for every $\beta < 1$. To suppress the amplification on the long cylinder, which matters when $\beta \le \frac{5}{9}$, we combine an odd Galilean phase modulation of the wave with a sharpened $O(d^{-1-\beta})$ bound on the tail of the kernel. Finally, we close the nonlinear $L^2$ comparison through a continuity bootstrap on a conical envelope with empty exceptional set; for $0 < \beta \le \frac{1}{2}$ this is supplemented by an $n^{-2/3}$-weighted barrier that controls the vertical mass.

\section{The problem in one strip}\label{sec:one_strip}

Throughout the paper we fix $\beta \in (0,1)$. In this section we record the exact kernel and operator estimates for \eqref{eq:gsqg}, define the $\beta$-dependent parameter hierarchy, and formulate the single-strip problems Propositions~\ref{prop:strip} and~\ref{prop:first_strip}.

\subsection{The Biot--Savart kernel and operator estimates}\label{sec:kernel}

Write $U_\beta = J\nabla (-\Delta)^{-1+\beta/2}$, where $J(z_1,z_2) = (-z_2, z_1)$. On $\mathbb{R}^2$, using the Fourier transform convention $\hat{f}(\xi) = \int_{\mathbb{R}^2} f(z) e^{-iz\cdot\xi}\,dz$, the Riesz potential $(-\Delta)^{-1+\beta/2}$ has explicit kernel
\begin{equation}\label{eq:Gbeta}
G_\beta(z) = \frac{c_{2,\beta}}{|z|^\beta}, \qquad c_{2,\beta} := \frac{\Gamma(\beta/2)}{2^{2-\beta}\pi\,\Gamma(1-\beta/2)} > 0,
\end{equation}
as follows directly from the Bochner heat-kernel identity
\[
\frac{1}{(2\pi)^2}\int_{\mathbb{R}^2} |\xi|^{-2+\beta} e^{iz\cdot\xi}\,d\xi
= \frac{1}{\Gamma(1-\beta/2)}\int_0^\infty t^{-\beta/2}\frac{e^{-|z|^2/(4t)}}{4\pi t}\,dt
= \frac{c_{2,\beta}}{|z|^\beta}.
\]
The associated whole-plane Biot--Savart velocity kernel is
\begin{equation}\label{eq:Kbeta}
K_\beta(z) := J\nabla G_\beta(z) = \beta c_{2,\beta} \frac{(z_2,-z_1)}{|z|^{2+\beta}},
\end{equation}
which satisfies $|K_\beta(z)| = \beta c_{2,\beta}|z|^{-(1+\beta)}$ and $|\partial^\alpha K_\beta(z)| \le C_\beta^{n+1} n!\,|z|^{-1-\beta-n}$ for $n = |\alpha| \ge 0$. Because $1 + \beta < 2$, the kernel $K_\beta$ belongs to $L^1_{\mathrm{loc}}(\mathbb{R}^2)$: no principal-value regularization is needed for $K_\beta * f$.

Fix an even cutoff function $\varrho \in C_c^\infty((-1,1))$ taking values in $[0,1]$, identically equal to $1$ on $[-1/2,1/2]$, and satisfying the Gevrey-$2$ derivative bounds
\begin{equation}\label{eq:varrho}
\|\varrho^{(n)}\|_\infty \le C^{n+1}(n!)^2 \qquad (n \ge 0).
\end{equation}
(For example, let $\eta_0 \in C_c^\infty((1/2,1))$ be a normalized rescaling of $\exp(-1/((t-1/2)(1-t)))$ with $\int_{1/2}^1 \eta_0 = 1$, and set $\varrho(t) := \int_{|t|}^1 \eta_0(s)\,ds$ for $|t| \le 1$ and $\varrho(t) := 0$ for $|t| > 1$; applying Cauchy's integral formula on disks of radius $\frac{1}{4}\min(t-\frac{1}{2}, 1-t)$ and maximizing $r^{-n}\exp(-c/r)$ yields \eqref{eq:varrho}.) For any $d > 0$, define the cutoff potential and divergence-free cutoff velocity operator
\begin{equation}\label{eq:Kd}
G_{\beta,d}^{\mathrm{cut}}(z) := G_\beta(z)\,\varrho(z_1/d)\,\varrho(z_2/d), \qquad K_{\beta,d} f := J\nabla \big(G_{\beta,d}^{\mathrm{cut}} * f\big).
\end{equation}
We use \eqref{eq:Kd} also on $\mathbb{T}^2$ whenever $[-d,d]^2$ fits inside a coordinate chart, and on a cylinder $\mathbb{R}/(2\pi N\mathbb{Z}) \times \mathbb{R}$ by horizontal periodization. When working in an orthonormal frame $O = (e, e^\perp)$, the square cutoff is aligned with the axes of $O$.

Denote by $k_\beta$ the periodic velocity kernel of $U_\beta$ on $\mathbb{T}^2$ and by $k_{\beta,d} := J\nabla G_{\beta,d}^{\mathrm{cut}}$ the cutoff kernel.

\begin{lemma}[Kernel and operator bounds for $0 < \beta < 1$]\label{lem:op_bounds}
Let $\beta \in (0,1)$. There exist constants $C_\beta > 0$ depending only on $\beta$ such that:
\begin{enumerate}
\item[(1)] \emph{Periodic and far-field kernel decay:} For $0 < d < 1/4$ and every multi-index $\alpha$ with $n = |\alpha| \ge 0$, letting $|z|$ denote the distance to $0$ on $\mathbb{T}^2$,
\begin{align}
|\partial^\alpha k_\beta(z)| &\le C_\beta^{n+1} n!\,|z|^{-1-\beta-n}, \label{eq:k_decay}\\
|\partial^\alpha (k_\beta - k_{\beta,d})(z)| &\le C_\beta^{n+1}(n!)^2 (d + |z|)^{-1-\beta-n}. \label{eq:k_diff_decay}
\end{align}
\item[(2)] \emph{Torus $L^p$ and odd-H\"older bounds:} For every $1 \le p \le \infty$ and every $f \in L^p(\mathbb{T}^2)$,
\begin{equation}\label{eq:U_Lp}
\|U_\beta f\|_{L^p(\mathbb{T}^2)} \le C_\beta \|f\|_{L^p(\mathbb{T}^2)}.
\end{equation}
Moreover, if $f \in L^\infty(\mathbb{T}^2)$ is even ($f(-z) = f(z)$), then $U_\beta f(0) = 0$ and
\begin{equation}\label{eq:U_holder}
|U_\beta f(z)| \le C_\beta |z|^{1-\beta}\|f\|_{L^\infty(\mathbb{T}^2)} \qquad \text{for all } z \in \mathbb{T}^2.
\end{equation}
\item[(3)] \emph{Uniform-in-$d$ horizontal-strip Schur bound:} For every $Y_0 > 0$, every $d \in (0,\infty]$ (with $K_{\beta,\infty} := K_\beta$ and $k_{\beta,\infty} := K_\beta$ denoting the whole-plane operator and kernel), and every $1 \le p \le \infty$,
\begin{equation}\label{eq:strip_schur}
\sup_{|Y| \le Y_0} \int_{|Y'| \le Y_0}\int_{\mathbb{R}} |k_{\beta,d}(X-X', Y-Y')|\,dX'\,dY' \le C_\beta Y_0^{1-\beta},
\end{equation}
and consequently $\|K_{\beta,d} f\|_{L^p(\mathbb{R}\times[-Y_0,Y_0])} \le C_\beta Y_0^{1-\beta} \|f\|_{L^p(\mathbb{R}\times[-Y_0,Y_0])}$ whenever $\operatorname{supp}(f) \subset \mathbb{R}\times[-Y_0,Y_0]$. In physical coordinates $|z_2| \le Y_0\delta$, the corresponding bound is $C_\beta (Y_0\delta)^{1-\beta}$.
\item[(4)] \emph{Small-square $L^1$ bound:} For every $r > 0$,
\begin{equation}\label{eq:small_L1}
\|k_{\beta,r}\|_{L^1(\mathbb{R}^2)} \le C_\beta r^{1-\beta}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Periodize the Euclidean kernel by grouping opposite lattice translates:
\[
k_\beta(z) = K_\beta(z) + \frac{1}{2}\sum_{m \in \mathbb{Z}^2 \setminus \{0\}} \big(K_\beta(z + 2\pi m) + K_\beta(z - 2\pi m)\big).
\]
Since $K_\beta$ is odd, $K_\beta(2\pi m) + K_\beta(-2\pi m) = 0$. For $|z| \le \frac{3}{2}\pi$ and $m \ne 0$ (so $|2\pi m \pm z| \ge \frac{\pi}{2}|m|$), the mean value theorem and $|\nabla K_\beta(w)| \le C_\beta |w|^{-2-\beta}$ yield $|K_\beta(z+2\pi m)+K_\beta(z-2\pi m)| \le C_\beta |z|\,|m|^{-2-\beta}$, whose sum over $m \ne 0$ converges absolutely with bound $O(1/\beta)$ and defines a real-analytic function on $|z| < 2\pi$ whose $n$-th derivatives are uniformly bounded by $C_\beta^{n+1} n!$ on the compact ball $\{|z| \le \frac{3}{2}\pi\} \supset [-\pi,\pi]^2$. By Poisson summation on the differentiated heat kernel $\nabla^\perp (4\pi t)^{-1} e^{-|z|^2/(4t)}$ integrated against $\Gamma(1-\beta/2)^{-1}t^{-\beta/2}\,dt$, the Fourier transform $\int_{\mathbb{T}^2} k_\beta(z) e^{-i\xi\cdot z}\,dz$ equals $i J\xi |\xi|^{-2+\beta}$ for $\xi \in \mathbb{Z}^2 \setminus \{0\}$ and $0$ at $\xi = 0$. This establishes \eqref{eq:k_decay}. For \eqref{eq:k_diff_decay}, note that $k_\beta - k_{\beta,d}$ equals the analytic remainder on $|z| \le d/2$, while on $|z| > d/2$ differentiating $1 - \varrho(z_1/d)\varrho(z_2/d)$ via \eqref{eq:varrho} and the Leibniz rule yields $|\partial^\alpha (k_\beta - k_{\beta,d})(z)| \le C_\beta^{n+1}(n!)^2 (d+|z|)^{-1-\beta-n}$.

(2) By \eqref{eq:k_decay} at $n = 0$, $k_\beta \in L^1(\mathbb{T}^2)$ with $\|k_\beta\|_{L^1(\mathbb{T}^2)} \le C_\beta \int_0^{2\pi} r^{-1-\beta} r\,dr \le C_\beta/(1-\beta)$, so Young's convolution inequality yields \eqref{eq:U_Lp} for all $1 \le p \le \infty$. If $f$ is even, then $U_\beta f(0) = \int_{\mathbb{T}^2} k_\beta(-z') f(z')\,dz' = 0$ because $k_\beta$ is odd. For $|z| \ge 1/2$, \eqref{eq:U_holder} follows immediately from \eqref{eq:U_Lp} at $p = \infty$. For $|z| < 1/2$, write
\[
|U_\beta f(z)| = \left|\int_{\mathbb{T}^2} \big(k_\beta(z-z') - k_\beta(-z')\big) f(z')\,dz'\right| \le \|f\|_\infty (I_1 + I_2),
\]
where we split at $|z'| \le 2|z|$ and $|z'| > 2|z|$. On $|z'| \le 2|z|$, we have $|z-z'| \le 3|z|$, so
\[
I_1 \le C_\beta \int_{|z'|\le 2|z|} \big(|z-z'|^{-1-\beta} + |z'|^{-1-\beta}\big)\,dz' \le \frac{C_\beta}{1-\beta}|z|^{1-\beta}.
\]
On $|z'| > 2|z|$, the mean value theorem and \eqref{eq:k_decay} at $n = 1$ give $|k_\beta(z-z') - k_\beta(-z')| \le C_\beta |z|\,|z'|^{-2-\beta}$, so
\[
I_2 \le C_\beta |z| \int_{2|z|}^{2\pi} r^{-2-\beta} r\,dr \le \frac{C_\beta}{\beta}|z|^{1-\beta}.
\]
Combining $I_1$ and $I_2$ yields \eqref{eq:U_holder}.

(3) Expanding $k_{\beta,d}(z) = J\nabla(G_\beta(z)\varrho(z_1/d)\varrho(z_2/d))$, we obtain
\[
|k_{\beta,d}(x,y)| \le C_\beta |z|^{-1-\beta}\mathbf{1}_{\{|x|\le d,\,|y|\le d\}} + \frac{C_\beta}{d}|z|^{-\beta}\big(\mathbf{1}_{\{d/2\le|x|\le d,\,|y|\le d\}} + \mathbf{1}_{\{|x|\le d,\,d/2\le|y|\le d\}}\big).
\]
In the second term, $|x|, |y| \le d$ implies $|z| \le \sqrt{2}\,d$, so $d^{-1}|z|^{-\beta} \le \sqrt{2}\,|z|^{-1-\beta}$ everywhere on its support. Therefore, pointwise on all of $\mathbb{R}^2$,
\begin{equation}\label{eq:kd_pointwise}
|k_{\beta,d}(x,y)| \le C_\beta (x^2 + y^2)^{-\frac{1+\beta}{2}} \qquad \text{uniformly in } d \in (0,\infty].
\end{equation}
Integrating \eqref{eq:kd_pointwise} first in $x \in \mathbb{R}$ and then in $y \in [-2Y_0, 2Y_0]$ gives
\[
\int_{-2Y_0}^{2Y_0}\int_{\mathbb{R}} (x^2+y^2)^{-\frac{1+\beta}{2}}\,dx\,dy
= \left(\int_{\mathbb{R}} (u^2+1)^{-\frac{1+\beta}{2}}\,du\right)\int_{-2Y_0}^{2Y_0} |y|^{-\beta}\,dy
= C_\beta' Y_0^{1-\beta},
\]
since $1 + \beta > 1$ and $\beta < 1$. This proves \eqref{eq:strip_schur}, and Schur's test gives the $L^p$ bound for all $1 \le p \le \infty$. The physical-coordinate version follows by scaling $z = \delta(X,Y)$.

(4) Integrating \eqref{eq:kd_pointwise} over the support $[-r,r]^2$ of $k_{\beta,r}$ gives $\|k_{\beta,r}\|_{L^1(\mathbb{R}^2)} \le C_\beta \int_0^{2r} \rho^{-1-\beta}\rho\,d\rho \le C_\beta r^{1-\beta}$.
\end{proof}

\subsection{The $\beta$-dependent parameter hierarchy}\label{sec:params}

Define the four fixed integer exponents depending only on $\beta \in (0,1)$:
\begin{equation}\label{eq:beta_exps}
a_\beta := \left\lceil \frac{10(1+\beta)}{\beta} \right\rceil \ge 21, \qquad
m_\beta := \left\lceil \frac{2}{\beta} \right\rceil + 5 \ge 8, \qquad
N_\beta := \left\lceil \frac{100}{\beta} \right\rceil, \qquad
N_\beta' := \left\lceil \frac{4}{\beta} \right\rceil.
\end{equation}
Fix $L_1 = L_1(\beta)$ sufficiently large. The common time interval is $[0,T]$ with
\[
T := L_1^{a_\beta}.
\]
We define the recursive scale parameters by
\begin{equation}\label{eq:params}
\begin{gathered}
L_j = L_{j-1}^{5/4}, \qquad Q_j = \exp\big((\log L_j)^2\big), \\
H_1 = 1, \quad H_j = Q_j H_{j-1}, \qquad w_j = \exp\big(-\sqrt{L_{j-1}}\big) \quad (j \ge 2).
\end{gathered}
\end{equation}
We use $Q_1 = \exp((\log L_1)^2)$ as well. Since $\sum_{i \ge 0} (4/5)^{2i} = 25/9 < 3$ and $\sum_{i \ge 1} (4/5)^{2i} = 16/9 < 2$, we have $H_j \le Q_j^3$ for every $j \ge 1$ and $H_{j-1} \le Q_j^{16/9} < Q_j^2$ for every $j \ge 2$.

When working on a fixed strip $j \ge 2$, we drop the subscript $j$ and write
\[
L = L_j, \qquad l = L_{j-1} = L^{4/5}, \qquad Q = Q_j, \qquad H = H_j, \qquad H_p = H_{j-1}, \qquad w = w_j.
\]
We write $f \asymp g$ when $c g \le f \le C g$ for constants depending only on $\beta$ and the fixed shear profiles, and $C_m$ for constants also allowed to depend on a differentiation order $m$. All estimates are uniform in $j$ for $L_1(\beta)$ large enough; when an estimate is stated at each fixed order $m$, the lower bound on $L$ may depend on $m$ and $\beta$.

We define the spatial cutoff lengths and accuracy parameter by
\begin{equation}\label{eq:lengths}
\begin{gathered}
D := \exp\!\left(\frac{\beta^2}{10000}\sqrt{l}\right), \qquad
D_* := D^{N_\beta}, \qquad
R_0 := D_*^{N_\beta'}, \\
\mathsf{M} := Q^{10000}, \qquad
d := \frac{D}{100 \mathsf{M}}, \qquad
d_1 := \frac{\gamma}{4},
\end{gathered}
\end{equation}
where $\gamma > 0$ is a small constant determined solely by $\beta$ and the two fixed shear profiles in Section~\ref{sec:spectral}. We also set $\mathsf{M}_j := Q_j^{10000}$ for $j \ge 1$ (so $\mathsf{M} = \mathsf{M}_j$ for fixed $j \ge 2$, and $\mathsf{M}_1 = Q_1^{10000}$). Observe the exact exponent relations verified from \eqref{eq:beta_exps}--\eqref{eq:lengths}:
\begin{equation}\label{eq:R0_bounds}
D_* \le \exp(0.011\,\beta\sqrt{l}), \qquad R_0 \le \exp(0.06\sqrt{l}), \qquad
D_*^{\beta/2} \ge D^{50}, \qquad R_0^\beta \ge D_*^4.
\end{equation}
Moreover, for any fixed $C, \varepsilon > 0$ (depending on $\beta$),
\begin{equation}\label{eq:hierarchy}
\begin{gathered}
L^C = o(Q), \qquad Q^C = o(D^\varepsilon), \qquad \exp\big(C(\log Q)^2\big) = o(D^\varepsilon), \\
\exp(Cl) = o(\exp(\varepsilon L)), \qquad l = o(\mathsf{M}^{3/2}).
\end{gathered}
\end{equation}
Note in particular the last comparison in \eqref{eq:hierarchy}: $\log(\mathsf{M}^{3/2}) = 15000(\log L)^2 \gg \frac{4}{5}\log L = \log l$, so $\exp(Cl) \ll \exp(\mathsf{M}^{3/2}/10)$ for large $L$.

\subsection{The linear part of the exterior velocity}\label{sec:linear_ext}

Suppose that near the origin the velocity produced by the preceding strips is $M(t)z$, where $M:[0,T] \to \mathfrak{sl}_2(\mathbb{R})$ is a continuous trace-free matrix function. Let $F$ solve $\dot{F} = MF$, $F(0) = \mathrm{Id}$, and set
\begin{equation}\label{eq:frame}
\begin{gathered}
g = |F e_1|, \qquad R = g(T), \qquad e = \frac{F e_1}{g}, \qquad e^\perp = Je, \qquad O = (e, e^\perp), \\
\chi = e \cdot Me, \qquad b_* = e \cdot M e^\perp + e^\perp \cdot M e.
\end{gathered}
\end{equation}
Then $\dot{g}/g = \chi$ and $\dot{e} = (e^\perp \cdot Me)e^\perp$. Define the moving rescaled coordinates, strip amplitude, rescaled velocity rate, and negative rescaled time by
\begin{equation}\label{eq:rescaled_vars}
\begin{pmatrix} X \\ Y \end{pmatrix} = \frac{O^t z}{\delta}, \qquad
\delta = \frac{w}{g}, \qquad
a = H \left(\frac{w}{R}\right)^\beta, \qquad
\nu = \frac{a}{\delta^\beta} = H \left(\frac{g}{R}\right)^\beta, \qquad
s = -\int_t^T \nu(u)\,du.
\end{equation}
Since $\det F = 1$, we have $O^t F = \begin{pmatrix} g & e\cdot Fe_2 \\ 0 & 1/g \end{pmatrix}$, so the image under $F(t)$ of the strip $|z_2| \le w$ has exact width $2\delta(t)$ in the $e^\perp$ direction. In the coordinates \eqref{eq:rescaled_vars}, the transport operator $\partial_t + Mz \cdot \nabla_z$ becomes
\begin{equation}\label{eq:A_op}
\mathcal{L}_M := \partial_t + (2\chi X + b_* Y)\partial_X,
\end{equation}
since the frame rotation cancels the lower-left entry of $O^t MO$ and the scaling $\dot{\delta}/\delta = -\chi$ adds $\chi$ to both diagonal entries, eliminating $\partial_Y$. Moreover, under $z = \delta O(X,Y)^t$, the homogeneity $-(1+\beta)$ of $K_\beta$ gives
\[
\frac{a}{\delta} O^t (K_{\beta,\delta d} \widetilde{W})(z) = \frac{a}{\delta} \cdot \delta^{1-\beta} (K_{\beta,d} W)(X,Y) = \nu (K_{\beta,d} W)(X,Y),
\]
where $\widetilde{W}(z) = W(O^t z/\delta)$.

We assume that $M$ satisfies, for constants $c, C, \tau > 0$ independent of $j$:
\begin{align}
|M| \le C H_p, \qquad e^{cl} \le R \le e^{Cl}, \qquad \sup_{0 \le u \le t \le T} \frac{g(u)}{g(t)} \le L, \label{eq:M_hyp1}\\
\chi \asymp \frac{H_p}{l^{a_\beta - 1}}, \qquad b_* \asymp H_p \qquad \text{for } T - \frac{\tau l^{a_\beta}}{H_p} \le t \le T. \label{eq:M_hyp2}
\end{align}
On this terminal interval we are also given a Lipschitz function $b_0$ satisfying
\begin{equation}\label{eq:M_hyp3}
|b_* - b_0| \le 2\exp(-l^{1/10}), \qquad |\dot{b}_0| \le C \frac{H_p^2}{l^{2a_\beta - 2}}.
\end{equation}
By \eqref{eq:M_hyp1}--\eqref{eq:M_hyp2}, $g/R \le 1$ on $[0,T]$ and $g/R \le L e^{-cl}$ before the terminal interval; hence $\nu \le H$, $|\log \delta| + |\log a| \le C l$, and $g \ge L^{-1}$.

To compare solutions in physical variables, define for $\xi \le 2 R_0$ the nested rectangles
\begin{equation}\label{eq:Omega_xi}
B_*(t) := \frac{g(t)^2}{R^2} + \int_t^T \frac{g(t)^2}{g(u)^2}\big(2 + 2 Q^{100}\big)\,du, \qquad
\Omega_\xi(t) := \{z : |X| < \xi B_*(t),\ |Y| < \xi\}.
\end{equation}
Then $\dot{B}_* = 2\chi B_* - (2 + 2 Q^{100})$ with $B_*(T) = 1$, and by \eqref{eq:M_hyp1} we have $\frac{1}{2} \le B_*(t) \le Q^{500}$ on $[0,T]$. Since $R_0 Q^{500} \delta \le \exp(0.07\sqrt{l} - \sqrt{l}) \ll 1$, every $\Omega_\xi(t)$ ($\xi \le 2R_0$) lies well inside a single coordinate chart of $\mathbb{T}^2$.

\subsection{Horizontal rescaling and time intervals}\label{sec:rescaling}

Let $\lambda_f = \lambda_f(L,\beta) \asymp 1$ be the horizontal wavenumber determined in Section~\ref{sec:spectral}. Set
\begin{equation}\label{eq:lambda_x}
\lambda(t) := \lambda_f \frac{R^2}{g(t)^2}, \qquad x := \lambda(t) X,
\end{equation}
so that $\mathcal{L}_M x = \lambda b_* Y$. Let $t_0 \in (0,T)$ be the unique time in the terminal interval of \eqref{eq:M_hyp2} at which
\[
\lambda(t_0) = Q^{3000/\beta},
\]
and put $s_0 := s(t_0)$. On $[0,t_0]$, \eqref{eq:M_hyp1} gives $g(t)/g(t_0) \le L$, whence $\lambda(t) \ge L^{-2} Q^{3000/\beta}$ and \eqref{eq:rescaled_vars} yields
\begin{equation}\label{eq:nu_early}
\nu(t) = H \left(\frac{\lambda_f}{\lambda(t)}\right)^{\beta/2} \le C L^\beta Q^{3 - 1500} \le Q^{-1496}.
\end{equation}
On $[s_0, 0]$, define $B := b_0/\nu$, $\hat{B} := b_*/\nu$, and $\eta := -\lambda_s/\lambda$. Using \eqref{eq:M_hyp2}--\eqref{eq:M_hyp3} and $\frac{d\nu}{ds} = \frac{\dot{\nu}}{\nu} = \beta\chi = \frac{\beta}{2}\eta\nu$, we obtain
\begin{equation}\label{eq:s_bounds}
\nu = H\left(\frac{\lambda_f}{\lambda}\right)^{\beta/2}, \qquad
B \asymp \frac{\lambda^{\beta/2}}{Q}, \qquad
\eta = \frac{2\chi}{\nu} \asymp \frac{\lambda^{\beta/2}}{Q l^{a_\beta - 1}}, \qquad
-B_s \asymp \eta B, \qquad
|\hat{B} - B| \le e^{-l^{1/10}/2}.
\end{equation}
For the fourth estimate in \eqref{eq:s_bounds}, note that $-B_s = \frac{\beta}{2}\eta B - \frac{\dot{b}_0}{\nu^2}$, where $|\dot{b}_0|/(\nu b_0) \le C H_p / (\nu l^{2a_\beta - 2}) = o(\eta)$ because $2a_\beta - 2 > a_\beta - 1$. Integrating $ds = -(\eta \lambda)^{-1}\,d\lambda$ over $\lambda \in [\lambda_f, Q^{3000/\beta}]$ gives
\begin{equation}\label{eq:s0_size}
|s_0| \asymp Q l^{a_\beta - 1} \int_{\lambda_f}^{Q^{3000/\beta}} \lambda^{-1-\beta/2}\,d\lambda \asymp_\beta Q l^{a_\beta - 1}.
\end{equation}
On any terminal subinterval of $[s_0,0]$ of length at most $L^C$, we have
\begin{equation}\label{eq:terminal_J}
|\lambda - \lambda_f| + |\lambda_s| + |\hat{B}| + |B| \le \frac{L^{C'}}{Q}
\end{equation}
for a constant $C'$ depending only on $C$ and $\beta$.

We split $[s_0,0]$ into $I = [s_0, s_e]$ and $J = [s_e, 0]$, where
\begin{equation}\label{eq:wave_scales}
\begin{gathered}
\mu := L^{-a_\beta}, \qquad h := \lambda_f \mu, \qquad r_0 := L^2 \mu^2 = L^{2-2a_\beta}, \qquad r(s) := r_0 e^{hs}, \\
S := \frac{(\log Q)^2}{h}, \qquad s_e := -S.
\end{gathered}
\end{equation}
Observe that $\sqrt{r_0}/\mu = L$ and $r_0/\mu = L^{2-a_\beta} \le L^{-18}$.

\subsection{Statements of the single-strip propositions}\label{sec:single_strip_props}

In addition to $M$ and $b_0$, suppose we are given two continuous-in-time odd vector fields $V_0, V_1$ in $(X,Y)$. Put $R_b := D Q^{1000}$. On the square $|X|, |Y| \le 2 R_b$, for every multi-index $\alpha$ with $n = |\alpha| \ge 0$, assume
\begin{equation}\label{eq:V_bounds}
|\partial^\alpha V_0| \le D^{-\frac{9}{10}\beta} C^{n+1} (n!)^2 d^{-n}, \qquad
|\partial^\alpha V_1| \le e^{-c_1 L} C^{n+1} (n!)^2,
\end{equation}
where $c_1 > 0$ is any fixed small constant (chosen in Section~\ref{sec:compact_set}).

\begin{proposition}\label{prop:strip}
Under assumptions \eqref{eq:M_hyp1}--\eqref{eq:M_hyp3} and \eqref{eq:V_bounds}, for $L$ sufficiently large (depending on $\beta$ and the fixed constants in \eqref{eq:M_hyp1}--\eqref{eq:M_hyp3}, \eqref{eq:V_bounds}), there exists a centrally even scalar $W(t,X,Y)$ on $|X|,|Y| < R_b/10$ (which contains $\Omega_{3D}$ together with its $d$-neighborhood since $\frac{1}{2} \le B_*(t) \le Q^{500} \ll Q^{1000}/31$) with the following properties:
\begin{enumerate}
\item[(1)] $0 \le W \le 1$, $W = 1$ for $|Y| \le 4\gamma$, and $W = 0$ for $|Y| \ge 3$. On $\Omega_{3D}$, we have $|\nabla_{X,Y} W| \le Q^{100}$ and
\begin{equation}\label{eq:W_res}
\big|\mathcal{L}_M W + (\nu K_{\beta,d} W + V_0 + V_1) \cdot \nabla_{X,Y} W\big| \le e^{-2\mathsf{M}}.
\end{equation}
Moreover,
\begin{align}
\int_0^T \sup_{\Omega_{3D} \cap \{|Y| \le 3\gamma\}} \big|(\nu K_{\beta,d} W + V_0 + V_1)_2\big|\,dt &\le \frac{\gamma}{4}, \label{eq:W_vert}\\
\int_0^T \sup_{\Omega_{3D} \cap \{4 \le |Y| \le 5\}} \big|(\nu K_{\beta,d} W + V_0 + V_1)_2\big|\,dt &\le \frac{1}{4}. \label{eq:W_vert_outer}
\end{align}
\item[(2)] There exists a smooth even function $q^0 : \mathbb{T}^2 \to [0,1]$ in the initial physical variables, supported in $|z| < R_b w$, vanishing for $|z_2| \ge 3w$, and equal to $1$ for $|z| \le 3\gamma w$, such that on $\Omega_{2D}(0)$,
\[
\big|q^0(z) - W(0, z_1/w, z_2/w)\big| \le e^{-2\mathsf{M}}.
\]
For any fixed integer $m \ge 0$, we may require
\begin{equation}\label{eq:q0_Cm}
w^i \|D^i q^0\|_\infty \le C_i \qquad (0 \le i \le m)
\end{equation}
whenever $L$ is sufficiently large depending on $m$ and $\beta$; at every order $i$, $\|D^i q^0\|_\infty$ admits a bound depending on $i, \beta$, and $L$.
\item[(3)] Let
\[
A(t) := D_{X,Y}(K_{\beta,d} W)(t,0) = \begin{pmatrix} a_{11}(t) & a_{12}(t) \\ a_{21}(t) & -a_{11}(t) \end{pmatrix}.
\]
For $s \le s_e$, $A(t)$ differs from a fixed shear matrix $\begin{pmatrix} 0 & a_{12}^0 \\ 0 & 0 \end{pmatrix}$ ($a_{12}^0 > 0$) by at most $C_n Q^{-n}$ for every fixed $n \ge 1$. On $J = [s_e, 0]$,
\begin{equation}\label{eq:A_bounds}
c \le a_{12} \le C, \qquad
|a_{11}| \le C r + L^{-10 a_\beta}, \qquad
c r - L^{-10 a_\beta} \le a_{21} \le C r + L^{-10 a_\beta}.
\end{equation}
Furthermore, $|\partial_s A| \le C L^{2 - 2a_\beta}$ on $-2\tau L^{a_\beta} \le s \le 0$.
\end{enumerate}
The scalar $W$ is continuous on $[0,T]$ and has bounded first derivatives on each of the three subintervals $[0,t_0]$, $[t_0, t(s_e)]$, $[t(s_e), T]$, with \eqref{eq:W_res} holding away from the joining times. On any compact set of given histories $(M, b_0, V_0, V_1)$ (uniform convergence in time, and uniform convergence of every spatial derivative for $V_0, V_1$), $q^0$ and $A$ may be chosen to depend continuously on them in $C^\infty$ and $C([0,T])$, respectively.
\end{proposition}

The constants $c, C$ in \eqref{eq:A_bounds} and the bound on $\partial_s A$ depend only on $\beta$ and the fixed shear profile, and are therefore fixed prior to choosing the constants in \eqref{eq:M_hyp1}--\eqref{eq:M_hyp3}.

For the first strip ($j = 1$), we work directly on $\mathbb{T}^2$ with the full periodic operator $U_\beta$, setting $s = t - T$, $L = L_1$, $\lambda_f = 1$, and $r(s) = L_1^{2-2a_\beta} e^{L_1^{-a_\beta} s}$.

\begin{proposition}\label{prop:first_strip}
Fix $c_1 > 0$ and constants $C_i$ for $i \ge 0$. Set $T = L_1^{a_\beta}$, $s = t - T$, and $r(s) = L_1^{2-2a_\beta} e^{L_1^{-a_\beta} s}$. For $L_1$ sufficiently large (depending on $\beta, c_1, C_i$), there exist a constant $a_1 \asymp 1$ and a smooth even function $q_1^0 : \mathbb{T}^2 \to [0,1]$, equal to $1$ for $|z_2| \le 4\gamma$, with the following property. For every continuous-in-time odd vector field $V$ satisfying $\|V(t)\|_{C^i(\mathbb{T}^2)} \le C_i e^{-c_1 L_1}$ for all $i \ge 0$, there exists an even solution $W_1 \in C^1([0,T]; C^\infty(\mathbb{T}^2))$ on $[0,T]$ of
\begin{equation}\label{eq:first_strip}
\partial_t W_1 + (a_1 U_\beta W_1 + V) \cdot \nabla W_1 = 0, \qquad W_1(0) = q_1^0,
\end{equation}
with uniformly bounded gradient, satisfying $W_1 = 1$ on $|z_2| \le 4\gamma$ and $\int_0^T \sup_{|z_2|\le 3\gamma} |(a_1 U_\beta W_1 + V)_2|\,dt \le \gamma/4$. The matrix $A_1(t) := a_1 D U_\beta W_1(t,0)$ depends continuously on $V$ in $C([0,T])$ and satisfies \eqref{eq:A_bounds} (with $L = L_1$, $s = t - T$, and $J$ replaced by $[0,T]$) together with the derivative bound $|\partial_t A_1| \le C L_1^{2-2a_\beta}$ on $[0,T]$.
\end{proposition}

\section{The increase in length}\label{sec:length}

We now show that the matrix bounds in Propositions~\ref{prop:strip} and~\ref{prop:first_strip} propagate inductively across all strips, even in the presence of small matrix errors $\mathcal{R}_j$ coming from comparing the approximate strips with a genuine solution of \eqref{eq:gsqg}.

Set $\hat{M}_1(t) := a_1 D U_\beta W_1(t,0)$. For $j \ge 2$, using $M = M_{j-1}$ in \eqref{eq:frame}--\eqref{eq:rescaled_vars}, denote $F, g, R$ by $F_{j-1}, g_{j-1}, R_{j-1}$ and $O, \delta, a, \nu$ by $O_j, \delta_j, a_j, \nu_j$, and set
\begin{equation}\label{eq:Mhat}
\hat{M}_j := M_{j-1} + \nu_j O_j A_j O_j^t.
\end{equation}
At every step $j \ge 1$, we allow a trace-free continuous error matrix $\mathcal{R}_j$ (Lipschitz on $I_j$) satisfying
\begin{equation}\label{eq:Rj_bounds}
\begin{gathered}
M_j = \hat{M}_j + \mathcal{R}_j, \qquad \operatorname{tr} \mathcal{R}_j = 0, \qquad
|\mathcal{R}_j| \le \rho_j := \exp(-L_j^{1/10}), \\
|\dot{\mathcal{R}}_j| \le H_j^2 L_j^4 \quad \text{a.e. on } I_j := \left[T - \frac{\tau L_j^{a_\beta}}{H_j}, T\right].
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:length}
For every $j \ge 1$, the matrix $M_j$ satisfies \eqref{eq:M_hyp1}--\eqref{eq:M_hyp3} for the application of Proposition~\ref{prop:strip} to strip $j+1$, where $b_0$ in \eqref{eq:M_hyp3} is defined by the formula for $b_*$ in \eqref{eq:frame} with $\hat{M}_j$ in place of $M_j$ while keeping the frame $O_{j+1}$ determined by $M_j$. Moreover,
\begin{equation}\label{eq:Mj_extra}
|M_j(T)| \ge c H_j, \qquad |\dot{\hat{M}}_j| \le C H_j^2 L_j^{2-2a_\beta} \quad \text{a.e.\ on } I_j,
\end{equation}
and $g_{j-1}/g_j \le C$ on $[0,T]$ (with $g_0 \equiv 1$).
\end{lemma}

\begin{proof}
We first treat $j = 1$. Let $v = F_1 e_1$ and $z = v_2/v_1$. Since $\operatorname{tr} M_1 = 0$,
\begin{equation}\label{eq:z_ode1}
\dot{z} = (M_1)_{21} - 2(M_1)_{11} z - (M_1)_{12} z^2, \qquad \frac{d}{dt}\log v_1 = (M_1)_{11} + (M_1)_{12} z.
\end{equation}
On $[0,T] = [0, L_1^{a_\beta}]$, we have $s = t - T \in [-L_1^{a_\beta}, 0]$, so $r(s) \asymp L_1^{2-2a_\beta}$. Since $|\mathcal{R}_1| \le \exp(-L_1^{1/10}) \ll L_1^{-10 a_\beta}$, Proposition~\ref{prop:first_strip} implies $(M_1)_{12} \asymp 1$, $|(M_1)_{11}| \le C L_1^{2-2a_\beta}$, and $(M_1)_{21} \asymp L_1^{2-2a_\beta}$. Starting from $z(0) = 0$, the first equation in \eqref{eq:z_ode1} keeps $0 \le z(t) \le C L_1^{1-a_\beta}$ for all $t \in [0,T]$. Moreover, while $z \le c_0 L_1^{1-a_\beta}$ (for $c_0 > 0$ small enough), we have $\dot{z} \ge c' L_1^{2-2a_\beta}$, so $z$ reaches $c_0 L_1^{1-a_\beta}$ by time $C L_1^{a_\beta - 1} \ll T$ and stays in $[c_0 L_1^{1-a_\beta}, C L_1^{1-a_\beta}]$ thereafter. In particular, $v_1$ stays positive, and integrating the second equation in \eqref{eq:z_ode1} over $[0, L_1^{a_\beta}]$ yields
\[
e^{c L_1} \le g_1(T) \le e^{C L_1}, \qquad \sup_{0 \le u \le t \le T} \frac{g_1(u)}{g_1(t)} \le C.
\]
On $I_1 = [T - \tau L_1^{a_\beta}, T]$ (taking $\tau \le 1/2$), we have $z \asymp L_1^{1-a_\beta}$ and $|\dot{z}| \le C L_1^{2-2a_\beta}$, so $\chi_1 = \dot{g}_1/g_1 = \frac{d}{dt}\log v_1 + \frac{z\dot{z}}{1+z^2} \asymp L_1^{1-a_\beta}$ and the frame angular velocity $|\dot{e}_2| \le C |\dot{z}| \le C L_1^{2-2a_\beta}$. Since $|\dot{\hat{M}}_1| \le C L_1^{2-2a_\beta}$, this establishes all claims for $j = 1$.

Now assume by induction that the conclusions hold up to strip $j-1$ ($j \ge 2$). Using the notation of Section~\ref{sec:one_strip} for strip $j$ (so $O = O_j$, $g = g_{j-1}$, $\nu = \nu_j$, $A = A_j$), define $v := O^t F_j e_1 / g$. Then $v(0) = e_1$, and using $\dot{O}^t O = \begin{pmatrix} 0 & e^\perp\cdot M_{j-1}e \\ -e^\perp\cdot M_{j-1}e & 0 \end{pmatrix}$ together with \eqref{eq:Mhat}--\eqref{eq:Rj_bounds}, we obtain
\begin{equation}\label{eq:v_ode}
\dot{v} = \left[\begin{pmatrix} 0 & b_* \\ 0 & -2\chi \end{pmatrix} + \nu A + O^t \mathcal{R}_j O\right] v.
\end{equation}
For $s \le s_e$, Proposition~\ref{prop:strip}(3) and \eqref{eq:Rj_bounds} allow us to replace $A$ by the constant upper-triangular shear $\begin{pmatrix} 0 & a_{12}^0 \\ 0 & 0 \end{pmatrix}$ and drop $O^t \mathcal{R}_j O$ at a matrix error of at most $C_n Q^{-n}$ for every fixed $n$. The fundamental matrix of the upper-triangular system from $u$ to $t$ has diagonal entries $1$ and $g(u)^2/g(t)^2 \le L^2$, and off-diagonal entry bounded by $C T (H_p + H) L^2$, and it fixes $e_1$. By Duhamel's formula (variation of constants),
\[
v(t) = e_1 + O_n(Q^{-n}) \qquad (s \le s_e)
\]
for every fixed $n \ge 1$.

On $J = [s_e, 0]$, rewrite \eqref{eq:v_ode} in the rescaled time $s$ as $v_s = C(s) v$. By \eqref{eq:terminal_J} and \eqref{eq:A_bounds}, we have $\nu/H = 1 + O(L^{C'}/Q)$ and $\chi/\nu, b_*/\nu = O(L^{C'}/Q)$, while $|\mathcal{R}_j|/\nu \le \rho_j / \nu \ll L^{-10 a_\beta}$. Therefore,
\[
C_{12} \asymp 1, \qquad |C_{11}| + |C_{22}| \le C(r + L^{-10 a_\beta}), \qquad c r - 2 L^{-10 a_\beta} \le C_{21} \le C r + 2 L^{-10 a_\beta}.
\]
Setting $z = v_2/v_1$ yields
\begin{equation}\label{eq:z_ode_J}
z_s = C_{21} + (C_{22} - C_{11})z - C_{12} z^2.
\end{equation}
We claim that on all of $J$,
\begin{equation}\label{eq:z_barrier}
-L^{-3 a_\beta} \le z(s) \le C\big(\sqrt{r(s)} + L^{-3 a_\beta}\big).
\end{equation}
At $s = s_e$, $|z(s_e)| = O_n(Q^{-n}) \ll L^{-3a_\beta}$. Along the upper barrier $z_+ = C(\sqrt{r} + L^{-3a_\beta})$, we have $(z_+)_s = \frac{1}{2}Ch\sqrt{r} \ge 0$, whereas for $C$ large enough the right-hand side of \eqref{eq:z_ode_J} is strictly negative since $-C_{12}z_+^2 \le -c C^2(r + L^{-6a_\beta})$ dominates $C_{21} + (C_{22}-C_{11})z_+$. Suppose toward a contradiction that $z$ reaches the lower barrier $-L^{-3a_\beta}$ at a first time $s_2 \in J$, and let $s_1 \in [s_e, s_2)$ be the last prior time with $z(s_1) = 0$ (or $s_1 = s_e$ if $z < 0$ throughout $[s_e, s_2]$, in which case $|z(s_e)| = O_n(Q^{-n}) \ll L^{-3a_\beta}$). Then $-L^{-3a_\beta} \le z(s) \le 0$ throughout $[s_1, s_2]$, so $|z| \le L^{-3a_\beta}$ and $z^2 \le L^{-6a_\beta}$ on $[s_1, s_2]$. On this subinterval the negative part of $z_s$ is bounded by $C(L^{-10a_\beta} + (r + L^{-10a_\beta})|z| + z^2)$; integrating over $[s_1, s_2] \subset J$ (of length at most $S = (\log Q)^2 L^{a_\beta}/\lambda_f$, using $\int_J r\,ds \le r_0/h = L^{2-a_\beta}/\lambda_f \ll 1$) gives
\[
\begin{aligned}
z(s_1) - z(s_2) &\le C S\big(L^{-10 a_\beta} + L^{-6 a_\beta}\big) + C L^{-3a_\beta}\int_J (r + L^{-10 a_\beta})\,ds \\
&\le C(\log Q)^2 L^{-5a_\beta} + o(L^{-3a_\beta}) \ll L^{-3a_\beta},
\end{aligned}
\]
contradicting $z(s_1) - z(s_2) \ge \frac{1}{2}L^{-3a_\beta}$. Hence $z$ never hits the lower barrier, proving \eqref{eq:z_barrier} and ensuring $v_1 > 0$ on $J$.

Next, compute
\[
\int_J \sqrt{r(s)}\,ds \le \frac{2\sqrt{r_0}}{h} = \frac{2 L}{\lambda_f} \le C L.
\]
On $[-L^{a_\beta}/2, 0] \subset J$, we have $r(s) \asymp r_0 = L^{2-2a_\beta}$, so $z_s \ge c' L^{2-2a_\beta}$ whenever $z \le c_0 L^{1-a_\beta}$. Thus $z$ reaches $c_0 L^{1-a_\beta}$ within $C L^{a_\beta - 1}$ units of $s$-time and stays in $[c_0 L^{1-a_\beta}, C L^{1-a_\beta}]$ up to $s = 0$. Integrating $(\log v_1)_s = C_{11} + C_{12} z$ over $J$ gives
\[
e^{c L} \le |v(T)| \le e^{C L}, \qquad \sup_{0 \le u \le t \le T} \frac{|v(u)|}{|v(t)|} \le C.
\]
Since $g_j = g_{j-1}|v|$, we have $g_{j-1}/g_j \le C$, $e^{cL_j} \le R_j = g_j(T) \le e^{CL_j}$ (because $\sum_{i=1}^j L_i \le 2 L_j$), and $\sup_{u\le t} g_j(u)/g_j(t) \le C^j \le L_{j+1}$ for $L_1$ large enough.

On $I_j = [T - \tau L^{a_\beta}/H, T]$ (for $\tau$ sufficiently small), we have $-2\tau L^{a_\beta} \le s \le 0$, where $z \asymp L^{1-a_\beta}$ and $|z_s| \le C L^{2-2a_\beta}$. Hence
\[
\chi_j = \frac{\dot{g}_j}{g_j} = \chi_{j-1} + \nu\left(C_{11} + C_{12} z + \frac{z z_s}{1+z^2}\right) \asymp \frac{H}{L^{a_\beta - 1}}.
\]
The tangent vector $e_{j+1} = F_j e_1/g_j$ makes angle $O(L^{1-a_\beta})$ with $e_j$, so by \eqref{eq:A_bounds} the off-diagonal sum $b_{*,j+1}$ in frame $O_{j+1}$ is comparable to $H$, and in particular $|M_j(T)| \ge c H$. Summing \eqref{eq:Mhat}--\eqref{eq:Rj_bounds} gives $|M_j| \le C H_j$.

Finally, $I_j \subset I_{j-1}$. Differentiating \eqref{eq:Mhat} on $I_j$ (where $-2\tau L^{a_\beta} \le s \le 0$ since $\nu_j/H \le 2$), using $\dot{\nu}_j = \beta \chi_{j-1} \nu_j$, $|\dot{O}_j| \le C H_p$, $|\dot{\hat{M}}_{j-1}| \le C H_p^2 l^{2-2a_\beta}$, $|\dot{\mathcal{R}}_{j-1}| \le H_p^2 l^4$, and $|\partial_s A_j| \le C L^{2-2a_\beta}$, we obtain
\[
|\dot{\hat{M}}_j| \le C\big(H_p^2 l^4 + H H_p + H^2 L^{2-2a_\beta}\big) \le C' H^2 L^{2-2a_\beta},
\]
since $H/H_p = Q$ beats every power of $L$. The angular speed of $e_{j+1}$ is bounded by $|\dot{e}_j| + \nu|z_s| \le C(H_p + H L^{2-2a_\beta})$, which together with $|\dot{\hat{M}}_j| \le C' H^2 L^{2-2a_\beta}$ yields $|\dot{b}_0| \le C'' H^2 L^{2-2a_\beta}$ on $I_j$, verifying \eqref{eq:M_hyp3} at step $j+1$. Since the contributions of all preceding strips divided by the new scale rates tend to zero as $L_1 \to \infty$, all constants in \eqref{eq:M_hyp1}--\eqref{eq:M_hyp3} are uniform in $j$ once $L_1$ is chosen sufficiently large.
\end{proof}

\section{Comparison with a solution of gSQG}\label{sec:comparison}

In this section and Section~\ref{sec:initial_data} we work with a smooth solution $\theta$ of \eqref{eq:gsqg} on $[0,T]$. The only properties of $\theta$ used here are bounds on functions transported by its velocity $u = U_\beta \theta$; no estimate on particle separation is required.

Fix a strip index $j \ge 2$ and adopt the notation of Section~\ref{sec:one_strip}. All integrals in this section are taken with respect to Lebesgue measure $dz$ in the physical variables $z \in \mathbb{T}^2$, even when domains of integration are specified in the rescaled coordinates $(X,Y) = \delta^{-1} O^t z$. Up to an additive constant, decompose
\begin{equation}\label{eq:theta_decomp}
\theta = P + a q + a \epsilon v, \qquad -C \le P \le 0, \qquad 0 \le q, v \le 1, \qquad 0 < \epsilon \le e^{-cL},
\end{equation}
where $P, q, v$ are centrally even and transported by the same velocity $u = U_\beta \theta$; they represent, respectively, the preceding strips, strip $j$, and the subsequent strips. We assume that at $t = 0$,
\begin{equation}\label{eq:init_supp}
P = 0 \quad \text{in } \Omega_{2 R_0}(0), \qquad q = 0 \quad \text{for } |Y| \ge 3, \qquad v = 0 \quad \text{for } |Y| \ge \gamma
\end{equation}
inside the coordinate chart, with $q(0,\cdot)$ and $v(0,\cdot)$ supported inside the chart. (One may take $v \equiv 0$ if no subsequent strips are present.)

Let $\psi$ be a smooth even cutoff, possibly time-dependent, taking values in $[0,1]$, vanishing on $B_{r_*/2}$, and equal to $1$ outside $B_{r_*}$. We assume
\begin{equation}\label{eq:psi_hyp}
r_* \ge R_0^2 \delta, \qquad \int_{B_{r_*}} |P|\,dz \le e^{-\sqrt{\mathsf{M}}}, \qquad D U_\beta(P\psi)(0) = M,
\end{equation}
together with hypotheses \eqref{eq:M_hyp1}--\eqref{eq:M_hyp3} on the linear flow $M(t)$. For the exterior field $V := U_\beta(P\psi)$, we assume the quadratic Taylor bound
\begin{equation}\label{eq:taylor_hyp}
\delta^{-1}\big|V(t,z) - M(t)z\big| \le R_0^{-2} \qquad \big(|z| \le R_0^{3/2}\delta\big).
\end{equation}
Both \eqref{eq:psi_hyp} and \eqref{eq:taylor_hyp} are verified inductively from the preceding strips in Section~\ref{sec:projections}.

We repeatedly use the following elementary $L^\infty$ estimate for $U_\beta$ when $0 < \beta < 1$: for any $g \in L^\infty(\mathbb{T}^2)$,
\begin{equation}\label{eq:U_L1_Linf}
\|U_\beta g\|_{L^\infty(\mathbb{T}^2)}
\le C_\beta \|g\|_{L^1(\mathbb{T}^2)}^{\frac{1-\beta}{2}} \|g\|_{L^\infty(\mathbb{T}^2)}^{\frac{1+\beta}{2}}.
\end{equation}
{\emergencystretch=5em Indeed, if $\|g\|_{L^1(\mathbb{T}^2)} \ge \|g\|_{L^\infty(\mathbb{T}^2)}$, then \eqref{eq:U_Lp} already gives $\|U_\beta g\|_\infty \le C_\beta\|g\|_\infty \le C_\beta \|g\|_{L^1}^{(1-\beta)/2}\|g\|_\infty^{(1+\beta)/2}$; otherwise, splitting $k_\beta$ at radius $\rho := (\|g\|_{L^1}/\|g\|_\infty)^{1/2} < 1$ and using \eqref{eq:k_decay} at $n = 0$ yields
\[
\|U_\beta g\|_{L^\infty(\mathbb{T}^2)}
\le C_\beta \left(\int_{|z'|\le \rho} |z'|^{-1-\beta}\|g\|_{L^\infty}\,dz' + \rho^{-1-\beta}\|g\|_{L^1}\right)
\le C_\beta \|g\|_{L^1(\mathbb{T}^2)}^{\frac{1-\beta}{2}} \|g\|_{L^\infty(\mathbb{T}^2)}^{\frac{1+\beta}{2}}.
\]
}The same bound holds on $\mathbb{R}^2$ for the cutoff operator $K_{\beta,\delta d}$ with constant independent of $\delta, d$, by \eqref{eq:kd_pointwise}.

\subsection{The part of the older scalar entering the outer rectangle}\label{sec:old_mass}

Recall the rectangles $\Omega_\xi(t) = \{|X| < \xi B_*(t),\ |Y| < \xi\}$ from \eqref{eq:Omega_xi}, where $\dot{B}_* = 2\chi B_* - (2 + 2Q^{100})$ and $\frac{1}{2} \le B_* \le Q^{500}$. Given $0 < b < \xi/4$, choose a smooth product cutoff $f(t,z) = \eta_1(|X|/B_*(t))\,\eta_2(|Y|)$ equal to $1$ on $\Omega_{\xi - b}$ and $0$ outside $\Omega_\xi$, nonincreasing in $|X|/B_*$ and in $|Y|$, with $|\nabla_z f| \le C/(\delta b)$ and $|D_z^2 f| \le C/(\delta b)^2$. Its material derivative along the linear flow $M z$ is nonpositive: by \eqref{eq:A_op}, $\mathcal{L}_M Y = 0$, while on the horizontal transition region $|X|/B_* \in [\xi - b, \xi]$ we have $|Y| \le \xi$ and $|b_*| \le C H_p \ll Q^{100}$, so
\begin{equation}\label{eq:A_XoverB}
\mathcal{L}_M\!\left(\frac{|X|}{B_*}\right) = \frac{1}{B_*}\left((2 + 2 Q^{100})\frac{|X|}{B_*} + \operatorname{sgn}(X) b_* Y\right) \ge 0.
\end{equation}

\begin{lemma}[Mass of preceding strips inside $\Omega_{R_0}$]\label{lem:old_mass}
Fix $j \ge 2$. Under the hypotheses of Section~\ref{sec:comparison}, for all $t \in [0,T]$,
\begin{equation}\label{eq:old_mass_est}
\int_{\Omega_{R_0}(t)} |P(t,z)|\,dz \le e^{-\mathsf{M}^2}.
\end{equation}
In particular, $\int_{\Omega_{D_*}(t)} |P(t,z)|\,dz \le e^{-\mathsf{M}^2}$.
\end{lemma}

\begin{proof}
Set $n := \lceil \mathsf{M}^3 \rceil$ and $\xi_i := 2 R_0 - i R_0 / n$ for $0 \le i \le n$, and let $m_i := \sup_{t \in [0,T]} \int_{\Omega_{\xi_i}(t)} |P(t,z)|\,dz$. Since $2 R_0 B_* \delta \le 2 R_0 Q^{500} \delta \ll R_0^{3/2} \delta \le r_*/2$, every $\Omega_{\xi_i}(t)$ lies inside $B_{r_*/2}$, and in particular $m_0 \le e^{-\sqrt{\mathsf{M}}}$ by \eqref{eq:psi_hyp}.

Fix $1 \le i \le n$ and let $f$ be a product cutoff as above, equal to $1$ on $\Omega_{\xi_i}$ with transition width $b := R_0 / (4n)$ and support separated from $\partial\Omega_{\xi_{i-1}}$ by at least $\delta b$. Testing the transport equation $(\partial_t + u\cdot\nabla_z)(-P) = 0$ against $f$ (using $\operatorname{div} u = 0$) gives
\[
\frac{d}{dt}\int_{\mathbb{T}^2} (-P) f\,dz = \int_{\mathbb{T}^2} (-P)\,(\partial_t + u\cdot\nabla_z) f\,dz,
\]
with initial value $0$ by \eqref{eq:init_supp}. Write $u = M z + (V - M z) + U_\beta P' + U_\beta(P(1-\psi) - P') + a U_\beta(q + \epsilon v)$, where $P' := P \mathbf{1}_{\Omega_{\xi_{i-1}}}$. We estimate each contribution:
\begin{enumerate}
\item[(a)] By \eqref{eq:A_XoverB}, the linear flow $M z$ contributes a nonpositive term.
\item[(b)] On $\operatorname{supp}(f) \subset \{|z| \le R_0^{3/2}\delta\}$, the Taylor error \eqref{eq:taylor_hyp} contributes at most $C R_0^{-2} m_{i-1}/b = C \mathsf{M}^3 R_0^{-3} m_{i-1}$.
\item[(c)] By oddness of $k_\beta$ and \eqref{eq:k_decay} at $n = 0$,
\begin{align*}
\left|\int P' \nabla_z f \cdot U_\beta P'\,dz\right|
&= \frac{1}{2}\left|\iint P'(z) P'(z') \big(\nabla_z f(z) - \nabla_z f(z')\big) \cdot k_\beta(z - z')\,dz'\,dz\right|\\
&\le \frac{C_\beta}{(\delta b)^2} \iint \frac{|P'(z) P'(z')|}{|z - z'|^\beta}\,dz'\,dz.
\end{align*}
Splitting the inner integral at radius $m_{i-1}^{1/2}$ and using $\|P'\|_\infty \le C$ gives $\int |P'(z')| |z-z'|^{-\beta}\,dz' \le C_\beta m_{i-1}^{1-\beta/2}$, so the whole term is bounded by $C_\beta (\delta b)^{-2} m_{i-1}^{1-\beta/2} \cdot m_{i-1}$. Since $m_{i-1} \le e^{-\sqrt{\mathsf{M}}}$ and $|\log \delta| \le Cl \ll \sqrt{\mathsf{M}}$ by \eqref{eq:hierarchy}, this coefficient is $o(Q^{-10})$.
\item[(d)] The remainder $P(1-\psi) - P'$ is supported in $B_{r_*}$ at distance at least $\delta b$ from $\operatorname{supp}(f)$ and has $L^1$ norm at most $e^{-\sqrt{\mathsf{M}}}$. By \eqref{eq:k_decay}, its contribution is at most $C_\beta (\delta b)^{-2-\beta} e^{-\sqrt{\mathsf{M}}} m_{i-1} = o(Q^{-10}) m_{i-1}$.
\item[(e)] Since $q + \epsilon v$ is centrally even with $\|q + \epsilon v\|_\infty \le 2$, the odd-H\"older bound \eqref{eq:U_holder} gives, on $\operatorname{supp}(f) \subset \Omega_{2 R_0}$ (where $|z| \le 5 R_0 B_* \delta$, since $B_* \ge \frac{1}{2}$),
\[
\frac{a}{\delta b}\big|U_\beta(q + \epsilon v)(z)\big|
\le \frac{C_\beta a}{\delta b}(R_0 B_* \delta)^{1-\beta}
\le C_\beta \nu \mathsf{M}^3 B_*^{1-\beta} R_0^{-\beta}.
\]
Because $\nu \le H \le Q^3$, $B_* \le Q^{500}$, and $R_0^\beta \ge D_*^4 \gg Q^{100000}$ by \eqref{eq:R0_bounds}--\eqref{eq:hierarchy}, this factor is also $o(Q^{-10})$.
\end{enumerate}
Integrating over $[0,T]$ (with $T \le Q^2$) gives $m_i \le Q^{-1} m_{i-1}$ for every $1 \le i \le n$. Iterating $n = \lceil \mathsf{M}^3 \rceil$ times yields $m_n \le Q^{-\mathsf{M}^3} \le e^{-\mathsf{M}^2}$, proving \eqref{eq:old_mass_est}.
\end{proof}

\subsection{Conical-envelope confinement and the far-field velocity of the strip}\label{sec:far_vel}

For $0 < \beta < 1$, the ratio $a/\delta = \nu \delta^{\beta - 1}$ exceeds $\nu$ by $\delta^{\beta-1}$ (which is $e^{(1-\beta)\sqrt{l}}$ at $t = 0$ and grows exponentially in $l$ at late times, making $a/\delta$ exponentially large in $l$ near $T$ even though $a/\delta(0)$ is small), so global $L^p$ bounds on $U_\beta(aq + a\epsilon v)$ do not control vertical particle displacement in $(X,Y)$ coordinates. We instead confine $(q + \epsilon v)(t)$ inside a conical envelope on $\Omega_{R_0/2}(t)$ by a continuity bootstrap in time, combining the unconditional odd-H\"older bound \eqref{eq:U_holder} near the outer boundary with a strip/oddness decomposition in the interior.

\begin{lemma}[Vertical confinement and far-field velocity of strip $j$]\label{lem:far_vel}
Fix $j \ge 2$ and set $E_0 := Q^{\lceil 100/\beta \rceil}$. For all $t \in [0,T]$,
\begin{equation}\label{eq:far_mass}
\operatorname{supp}\big((q + \epsilon v)(t,\cdot)\big) \cap \big\{|X| + |Y| \le D_*^{1/2}\big\} \subset \big\{|Y| \le E_0 + 1\big\},
\end{equation}
and in particular $\int_{\{|X| + |Y| \le D_*^{1/2},\ |Y| \ge \mathsf{M}^{m_\beta}\}} q(t,z)\,dz = 0$. Moreover, on $|X|, |Y| \le 2 R_b$, for every multi-index $\alpha$ with $n = |\alpha| \ge 0$,
\begin{equation}\label{eq:far_vel_est}
\Big|\partial_{X,Y}^\alpha \big[(U_\beta - K_{\beta,\delta d}) q\big]\big(\delta O(X,Y)^t\big)\Big|
\le C_\beta^{n+1} (n!)^2 \delta^{1-\beta} d^{-n}\left(\frac{\mathsf{M}^{m_\beta}}{d^\beta} + \frac{R_b + d}{D_*^{\beta/2}} + e^{-\mathsf{M}}\right),
\end{equation}
where $K_{\beta,\delta d}$ is oriented in the moving frame $O$.
\end{lemma}

\begin{proof}
Define the continuous even conical envelope on $\Omega_{R_0/2}(s)$ by
\[
E(s,X) := E_0 + \Lambda \frac{|X|/B_*(s)}{R_0^{\beta/2}}, \qquad \Lambda := E_0 = Q^{\lceil 100/\beta \rceil}.
\]
By \eqref{eq:R0_bounds}--\eqref{eq:hierarchy}, $R_0^{\beta/2} \ge D_*^2 \gg \Lambda^4$, so $\Lambda R_0^{-\beta/2} \ll D_*^{-1} \ll 1$. Set $f := q + \epsilon v$ ($0 \le f \le 2$, centrally even) and consider the closed subset of times $t \in [0,T]$ satisfying the bootstrap hypothesis
\[
\mathcal{B}(t):\qquad \sup_{s \in [0,t]} \int_{\Omega_{R_0/2}(s) \cap \{|Y| \ge E(s,X)\}} f(s,z)\,dz \le e^{-\mathsf{M}^{3/2}}.
\]
At $t = 0$, the integral vanishes identically by \eqref{eq:init_supp} since $E(0,X) \ge E_0 > 3$. Because $\theta$ is smooth on $[0,T]$ and $E(s,X)$ is continuous, the integral varies continuously in $s$. To show $\mathcal{B}(T)$ holds (and in fact that the integral is identically zero on $[0,T]$), fix any $t \in [0,T]$ for which $\mathcal{B}(t)$ holds; we prove that every particle trajectory $z(u) = \delta(u) O(u)(X(u), Y(u))^t$ ($u \in [0,t]$) ending in $\Omega_{R_0/2}(t) \cap \{|Y(t)| \ge E(t, X(t))\}$ satisfies $|Y(0)| > 3$, whence $f(t, z(t)) = f(0, z(0)) = 0$.

First, set $P_{\mathrm{in}} := P \mathbf{1}_{\Omega_{R_0}}$. By Lemma~\ref{lem:old_mass}, $\|P_{\mathrm{in}}\|_{L^1} \le e^{-\mathsf{M}^2}$ and $\|P_{\mathrm{in}}\|_{L^\infty} \le C$, so \eqref{eq:U_L1_Linf} gives, uniformly on $[0,T] \times \mathbb{T}^2$,
\[
\delta^{-1}\|U_\beta P_{\mathrm{in}}\|_{L^\infty(\mathbb{T}^2)} \le C_\beta \delta^{-1} e^{-\frac{1-\beta}{2}\mathsf{M}^2} \le e^{-\mathsf{M}},
\]
since $|\log\delta| \le Cl \ll \mathsf{M}^2$. On $\Omega_{3 R_0/4}(u)$, $P(1-\psi) - P_{\mathrm{in}}$ is supported at distance at least $c \delta R_0$ with $L^1$ mass at most $e^{-\sqrt{\mathsf{M}}}$, contributing at most $C_\beta \delta^{-2-\beta} R_0^{-1-\beta} e^{-\sqrt{\mathsf{M}}} \ll 1$ to $\delta^{-1}|u|$, and \eqref{eq:taylor_hyp} bounds $\delta^{-1}|V - Mz| \le R_0^{-2} \ll 1$. Thus on $\Omega_{3 R_0/4}(u)$, all contributions to $u - M z - a U_\beta f$ divided by $\delta$ are bounded pointwise by $1$.

Next, for each $u \in [0,t]$, decompose $f(u) = f_{\mathrm{bad}}(u) + f_{\mathrm{strip}}(u) + f_{\mathrm{far}}(u)$ into three centrally even pieces:
\[
f_{\mathrm{bad}} := f \mathbf{1}_{\Omega_{R_0/2} \cap \{|Y| \ge E(u,X)\}}, \qquad
f_{\mathrm{strip}} := f \mathbf{1}_{\Omega_{R_0/2} \cap \{|Y| < E(u,X)\}}, \qquad
f_{\mathrm{far}} := f \mathbf{1}_{\Omega_{R_0/2}^c}.
\]
By $\mathcal{B}(t)$, $\|f_{\mathrm{bad}}(u)\|_{L^1} \le e^{-\mathsf{M}^{3/2}}$ and $\|f_{\mathrm{bad}}(u)\|_{L^\infty} \le 2$. Applying \eqref{eq:U_L1_Linf} and $l = o(\mathsf{M}^{3/2})$ from \eqref{eq:hierarchy} gives the uniform pointwise bound
\begin{equation}\label{eq:fbad_Linf}
\frac{a}{\delta}\|U_\beta f_{\mathrm{bad}}(u)\|_{L^\infty(\mathbb{T}^2)}
\le C_\beta \nu \delta^{-(1-\beta)} e^{-\frac{1-\beta}{2} \mathsf{M}^{3/2}} \le e^{-\mathsf{M}}.
\end{equation}

Now take any backward trajectory $(X(u), Y(u))$ ending at $(X(t), Y(t)) \in \Omega_{R_0/2}(t)$ with $|Y(t)| \ge E(t, X(t))$, and put $h(u) := |X(u)|/B_*(u)$. Writing $u_{\mathrm{rem}} := u - M z$, the ODEs in $(X,Y)$ read (with the $\dot{h}$ equation holding wherever $X(u) \neq 0$)
\[
\dot{Y} = \delta^{-1} (O^t u_{\mathrm{rem}})_2, \qquad
\dot{h} = \frac{1}{B_*}\left((2 + 2 Q^{100}) h + \operatorname{sgn}(X) b_* Y + \delta^{-1}\operatorname{sgn}(X)(O^t u_{\mathrm{rem}})_1\right).
\]
We consider two cases for the terminal point $(X(t), Y(t))$.

\emph{Case 1: $h(t) \ge \frac{1}{4} R_0$ or $|Y(t)| \ge \frac{1}{4}\Lambda R_0^{1-\beta/2}$.}
In either subcase, $|Y(t)| \ge \frac{1}{4}\Lambda R_0^{1-\beta/2}$ (since $h(t) \ge \frac{1}{4} R_0$ implies $|Y(t)| \ge E(t,X(t)) \ge \frac{1}{4}\Lambda R_0^{1-\beta/2}$). Let $u_0 \in [0,t]$ be the largest time at which the backward trajectory meets $\partial\Omega_{3 R_0/4}$ (or $u_0 = 0$ if none). On $[u_0, t]$, $|z(u)| \le 2 R_0 B_* \delta$, so \eqref{eq:U_holder} gives
\[
\delta^{-1}|u_{\mathrm{rem}}| \le C_\beta \nu (2 R_0 B_*)^{1-\beta} + 1 \le C_\beta Q^{503} R_0^{1-\beta}.
\]
Integrating $|\dot{Y}|$ over $[u_0, t]$ ($T \le Q^2$) shows
\[
|Y(u) - Y(t)| \le C_\beta Q^{505} R_0^{1-\beta} \le \frac{1}{100}\Lambda R_0^{1-\beta/2} \le \frac{1}{25}|Y(t)|,
\]
because $R_0^{\beta/2} \ge D_*^2 \gg Q^{505}$. Hence $|Y(u)| \in [\frac{24}{25}|Y(t)|, \frac{26}{25}|Y(t)|]$ on $[u_0, t]$, and in particular $|Y(u)| \le \frac{26}{50} R_0 < \frac{3}{4} R_0$. Moreover, whenever $h(u) \ge \frac{1}{2} R_0$ on $[u_0, t]$, we have $(2 + 2Q^{100})h(u) \ge Q^{100} R_0$, whereas $|b_*||Y| + \delta^{-1}|u_{\mathrm{rem}}| \le C Q^3 R_0 + C_\beta Q^{503} R_0^{1-\beta} \ll Q^{100} R_0$. Thus $\dot{h}(u) > 0$ whenever $h(u) \ge \frac{1}{2} R_0$, which prevents $h(u)$ from increasing past $\frac{1}{2} R_0$ as $u$ decreases from $t$. Therefore $u_0 = 0$ and $|Y(0)| \ge \frac{24}{25}|Y(t)| > 3$.

\emph{Case 2: $h(t) < \frac{1}{4} R_0$ and $E(t, X(t)) \le |Y(t)| < \frac{1}{4}\Lambda R_0^{1-\beta/2}$.}
Let $u_1 \in [0,t]$ be the largest time at which $|Y(u)| \in \{\frac{1}{2}|Y(t)|, 2|Y(t)|\}$ or $h(u) = \frac{1}{4} R_0$ (or $u_1 = 0$ if neither occurs). On $[u_1, t]$, we have $h(u) \le \frac{1}{4} R_0$ and $|Y(u)| \le \frac{1}{2}\Lambda R_0^{1-\beta/2} \ll \frac{1}{4} R_0$, so $(X(u), Y(u)) \in \Omega_{R_0/4}(u)$. At any $z = \delta O(X,Y)^t \in \Omega_{R_0/4}(u)$:
\begin{itemize}
\item For $f_{\mathrm{far}}$, every $z' \in \Omega_{R_0/2}(u)^c$ satisfies either $|X'| \ge \frac{1}{2} R_0 B_*$ or $|Y'| \ge \frac{1}{2} R_0$, so every point $w$ on the segment $[0,z] \subset \Omega_{R_0/4}(u)$ has $|w - z'| \ge \frac{1}{8} R_0 \delta$ (using $B_* \ge \frac{1}{2}$). Since $U_\beta f_{\mathrm{far}}(0) = 0$ by evenness, the mean value theorem and \eqref{eq:k_decay} at $n = 1$ give
\[
\frac{a}{\delta}|U_\beta f_{\mathrm{far}}(z)|
\le C_\beta \nu \frac{|z|}{\delta} \int_{|w'|\ge \frac{1}{8} R_0} |w'|^{-2-\beta}\,dw'
\le C_\beta \nu Q^{500} R_0^{-\beta}\big(h + |Y|\big),
\]
where we used $|z|/\delta \le B_* h + |Y| \le Q^{500}(h + |Y|)$. Since $Q^{500} R_0^{-\beta} \ll E_0^{-\beta} \Lambda R_0^{-\beta/2}$, this is at most $C_\beta \nu E_0^{-\beta}(E(u,X) + |Y|)$.
\item For $f_{\mathrm{strip}}$, set $r_*' := \max(2(|X|+|Y|), E_0)$ and split $f_{\mathrm{strip}} = f_{\mathrm{strip}}^{(1)} + f_{\mathrm{strip}}^{(2)}$ at $|X'| = r_*'$.
  \begin{itemize}
  \item On $|X'| \le r_*'$, we have $|Y'| \le E(u, r_*') = E_0 + \Lambda (r_*'/B_*) R_0^{-\beta/2}$. Since $r_*'/B_* \le 2 h + 4|Y| + 2 E_0$ and $\Lambda R_0^{-\beta/2} \ll 1$, we get $E(u, r_*') \le 2 E(u,X) + 4|Y|$. Applying the strip Schur bound \eqref{eq:strip_schur} at $p = \infty$ (via \eqref{eq:k_decay}, since both $z$ and $\operatorname{supp}(f_{\mathrm{strip}}^{(1)})$ lie well inside a single coordinate chart) yields
  \[
  \frac{a}{\delta}|U_\beta f_{\mathrm{strip}}^{(1)}(z)| \le C_\beta \nu \big(E(u,X) + |Y|\big)^{1-\beta} \le C_\beta \nu E_0^{-\beta}\big(E(u,X) + |Y|\big).
  \]
  \item On $r_*' < |X'| \le \frac{1}{2} R_0 B_*$, every point $w$ on $[0,z]$ satisfies $|w - z'| \ge \delta(|X'| - |X|) \ge \frac{1}{2}\delta|X'|$. By evenness of $f_{\mathrm{strip}}^{(2)}$, the mean value theorem, and \eqref{eq:k_decay} at $n = 1$,
  \begin{align*}
  \frac{a}{\delta}|U_\beta f_{\mathrm{strip}}^{(2)}(z)|
  &\le C_\beta \nu (|X|+|Y|) \int_{r_*'}^{\frac{1}{2} R_0 B_*} \frac{E(u, X')}{(X')^{2+\beta}}\,dX'\\
  &\le C_\beta \nu\left(\frac{|X|+|Y|}{(r_*')^{1+\beta}} E_0 + \frac{|X|+|Y|}{B_* R_0^{\beta/2}} \Lambda (r_*')^{-\beta}\right)\\
  &\le C_\beta \nu E_0^{-\beta}\big(E(u,X) + |Y|\big),
  \end{align*}
  using $|X|+|Y| \le r_*'$, $r_*' \ge E_0$, $B_* \ge \frac{1}{2}$, and $\Lambda R_0^{-\beta/2} \ll 1$.
  \end{itemize}
\end{itemize}
Combining these bounds with \eqref{eq:fbad_Linf} and the older-strip bound $1$, we obtain on $[u_1, t]$,
\begin{equation}\label{eq:urem_case2}
\delta^{-1}|u_{\mathrm{rem}}(u, z(u))| \le C_\beta \nu E_0^{-\beta}\big(E(u, X(u)) + |Y(u)|\big) + 2.
\end{equation}
Since $\nu \le Q^3$, $E_0^{-\beta} \le Q^{-100}$, and $E(u,X) \le E_0 + h(u) \le 2|Y(u)| + h(u)$, \eqref{eq:urem_case2} implies $\delta^{-1}|u_{\mathrm{rem}}| \le Q^{-90}(h(u) + |Y(u)|) + 2$. Thus whenever $h(u) \ge Q^{-50}|Y(t)|$, the positive drift $(2 + 2 Q^{100}) h(u)$ dominates $|b_*||Y(u)| + \delta^{-1}|u_{\mathrm{rem}}|$, giving $\dot{h}(u) > 0$. Integrating backwards from $t$ yields
\[
\sup_{u \in [u_1, t]} h(u) \le \max\big(h(t),\, Q^{-50}|Y(t)|\big) < \frac{1}{4} R_0,
\]
so $h$ never hits $\frac{1}{4} R_0$. Moreover, for all $u \in [u_1, t]$,
\[
E(u, X(u)) \le E(t, X(t)) + \Lambda Q^{-50}|Y(t)| R_0^{-\beta/2} \le 2 |Y(t)|.
\]
Substituting $E(u, X(u)) + |Y(u)| \le 4|Y(t)|$ into \eqref{eq:urem_case2} and integrating over $[u_1, t]$ ($T \le Q^2$) gives
\[
|Y(u) - Y(t)| \le C_\beta Q^5 E_0^{-\beta} |Y(t)| + 2 Q^2 \le \frac{1}{100}|Y(t)|,
\]
since $E_0^\beta \ge Q^{100}$ and $|Y(t)| \ge E_0 \gg Q^2$. Hence $|Y(u)|$ never leaves $[\frac{1}{2}|Y(t)|, 2|Y(t)|]$. Therefore $u_1 = 0$ and $|Y(0)| \ge \frac{99}{100} E_0 > 3$.

In both cases $f(t, z(t)) = 0$, closing the continuity bootstrap and proving $f(t,z) = 0$ identically on $\Omega_{R_0/2}(t) \cap \{|Y| \ge E(t,X)\}$ for every $t \in [0,T]$. On $\{|X| + |Y| \le D_*^{1/2}\} \subset \Omega_{R_0/2}(t)$, we have $E(t,X) \le E_0 + 2\Lambda D_*^{1/2} R_0^{-\beta/2} \le E_0 + 1$ (since $R_0^{\beta/2} \ge D_*^2 \gg 2\Lambda D_*^{1/2}$), which proves \eqref{eq:far_mass} and the zero-mass assertion (as $E_0 + 1 < \mathsf{M}^{m_\beta}$).

To prove \eqref{eq:far_vel_est}, fix $|X|, |Y| \le 2 R_b$ and differentiate $(k_\beta - k_{\beta,\delta d}) * q$ at $z = \delta O(X,Y)^t$ using \eqref{eq:k_diff_decay} with the extra factor $\delta^n$ from rescaled differentiation. Split the integration domain $\mathbb{T}^2$ into $\{|X'| + |Y'| \le D_*^{1/2}\}$ and its complement:
\begin{itemize}
\item On $\{|X'| + |Y'| \le D_*^{1/2}\}$, by \eqref{eq:far_mass} the integrand is supported in $|Y'| \le E_0 + 1 \le \mathsf{M}^{m_\beta}$. Changing to rescaled coordinates $(X', Y')$ (Jacobian $\delta^2$) and integrating in $X' \in \mathbb{R}$ first gives
\[
C_\beta^{n+1}(n!)^2 \delta^{n+2} \int_{|Y'|\le \mathsf{M}^{m_\beta}} \int_{\mathbb{R}} \big(\delta d + \delta |X-X'|\big)^{-1-\beta-n}\,dX'\,dY'
\le C_\beta^{n+1}(n!)^2 \delta^{1-\beta} d^{-n} \frac{\mathsf{M}^{m_\beta}}{d^\beta}.
\]
\item Outside $\{|X'| + |Y'| \le D_*^{1/2}\}$, we have $|z - z'| \ge c \delta D_*^{1/2}$ since $R_b \ll D_*^{1/2}$. For $n \ge 1$, integrating \eqref{eq:k_diff_decay} over $|z'| \ge c\delta D_*^{1/2}$ yields
\[
C_\beta^{n+1}(n!)^2 \delta^n \int_{|z'|\ge c\delta D_*^{1/2}} |z'|^{-1-\beta-n}\,dz'
\le C_\beta^{n+1}(n!)^2 \delta^{1-\beta} (D_*^{1/2})^{1-\beta-n}
\le C_\beta^{n+1}(n!)^2 \delta^{1-\beta} d^{-n} \frac{d}{D_*^{\beta/2}},
\]
using $d < D_*^{1/2}$ for $n \ge 1$. For $n = 0$, the integral over the symmetric complement $\{|X'| + |Y'| > D_*^{1/2}\}$ vanishes at $z = 0$ by evenness of $q$ and oddness of $k_\beta - k_{\beta,\delta d}$; applying the mean value theorem and the $n = 1$ bound just proved over the segment from $0$ to $(X,Y)$ ($|(X,Y)| \le 4 R_b$) yields $C_\beta \delta^{1-\beta} R_b / D_*^{\beta/2}$.
\end{itemize}
Combining these bounds establishes \eqref{eq:far_vel_est}.
\end{proof}

\subsection{Comparison in the smaller rectangle $\Omega_D$}\label{sec:compare_rect}

For a scalar $W$ as in Proposition~\ref{prop:strip}, viewed also in physical variables, define the comparison velocity on $\Omega_{2D}$ by
\begin{equation}\label{eq:usharp}
u^\sharp := U_\beta(P - P_{\mathrm{in}}) + a\big((U_\beta - K_{\beta,\delta d}) q + K_{\beta,\delta d} W\big) + a\epsilon(U_\beta - K_{\beta,\delta d_1}) v,
\end{equation}
where $P_{\mathrm{in}} := P \mathbf{1}_{\Omega_{D_*}}$ (so $\|P_{\mathrm{in}}\|_{L^1} \le e^{-\mathsf{M}^2}$ by Lemma~\ref{lem:old_mass}, and $P(1-\psi) - P_{\mathrm{in}}$ is supported outside $\Omega_{D_*}$ at distance $\ge c\delta D_*$ from $\Omega_{2D}$). Notice that $u^\sharp$ retains the exact $q$ in the far-field part $(U_\beta - K_{\beta,\delta d}) q$.

\begin{lemma}[$L^2$ comparison on $\Omega_D$]\label{lem:compare}
Fix $j \ge 2$. Suppose that the fields in \eqref{eq:W_res} are such that, in physical variables, the transport operator there is $\partial_t + u^\sharp \cdot \nabla_z$, and assume that $W$ satisfies \eqref{eq:W_vert}--\eqref{eq:W_vert_outer} and $q(0,\cdot)$ is the initial datum provided by Proposition~\ref{prop:strip}. Then, for all $t \in [0,T]$,
\begin{equation}\label{eq:compare_est}
\int_{\Omega_D(t)} |q - W|^2\,dz + \int_{\Omega_D(t) \cap \{|Y| \ge 2\gamma\}} v\,dz \le e^{-\mathsf{M}/8}.
\end{equation}
\end{lemma}

\begin{proof}
Subtracting \eqref{eq:usharp} from $u = U_\beta(P + aq + a\epsilon v)$ gives the exact identity
\begin{equation}\label{eq:u_diff}
u - u^\sharp = U_\beta P_{\mathrm{in}} + a K_{\beta,\delta d}(q - W) + a\epsilon K_{\beta,\delta d_1} v.
\end{equation}
Set $n := \lceil \mathsf{M} \rceil$ and $\xi_i := 2D - i D / n$ for $0 \le i \le n$. Choose smooth product cutoffs $\alpha_i$ as in Section~\ref{sec:old_mass}, equal to $1$ on $\Omega_{\xi_i}$ and supported in $\Omega_{\xi_i + D/(3n)}$. Since $d = D/(100 \mathsf{M})$ and $d_1 = \gamma/4$, enlarging $\operatorname{supp}(\alpha_i)$ by the support of either $K_{\beta,\delta d}$ or $K_{\beta,\delta d_1}$ remains inside $\Omega_{\xi_{i-1}}$.

Let $f(t)$ be the integrand in \eqref{eq:W_vert}, and define the rising lower barrier heights
\[
y_i(t) := \gamma + \frac{i\gamma}{2n} + \int_0^t f(u)\,du \in [\gamma,\, 7\gamma/4].
\]
Choose smooth nondecreasing cutoffs $\beta_i$ of $|Y| - y_i(t)$, vanishing on $(-\infty, -\gamma/(4n)]$ and equal to $1$ on $[0,\infty)$, with $|\nabla_z \beta_i| \le C_\gamma n/\delta$. On the transition region of $\beta_i$, $|Y| \in [y_{i-1}, y_i] \subset [\gamma, 7\gamma/4]$, so $(\partial_t + u^\sharp \cdot \nabla_z)\beta_i \le 0$ by \eqref{eq:W_vert}. Define
\[
E_i(t) := \int_{\Omega_{\xi_i}(t)} |q - W|^2\,dz, \qquad
m_i(t) := \int_{\Omega_{\xi_i}(t) \cap \{|Y| \ge y_i(t)\}} v\,dz.
\]
We test the equation for $q - W$, namely $(\partial_t + u\cdot\nabla_z)(q - W) = -(u - u^\sharp)\cdot\nabla_z W - R_W$ (where $|R_W| \le e^{-2\mathsf{M}}$ on $\Omega_{3D}$ by \eqref{eq:W_res}), against $\alpha_i (q - W)$, and we test $(\partial_t + u\cdot\nabla_z) v = 0$ against $\alpha_i \beta_i$.

First, we estimate the cutoff terms $(\partial_t + u\cdot\nabla_z)\alpha_i$ uniformly for any nonnegative integrand $h \in \{|q-W|^2, v\beta_i, q\beta_i^+\}$ (with $\beta_i^+$ introduced in Case~2 below) satisfying $0 \le h \le 1$, setting $x := \int_{\Omega_{\xi_{i-1}}} h\,dz$. By \eqref{eq:A_XoverB}, the linear flow $M z$ gives a nonpositive contribution. The Taylor error \eqref{eq:taylor_hyp}, the field $U_\beta P_{\mathrm{in}}$ (bounded pointwise by $e^{-\mathsf{M}}\delta$), and the separated field $U_\beta(P(1-\psi) - P_{\mathrm{in}})$ contribute at most $C x$. For $a U_\beta(q + \epsilon v)$ on $\Omega_{2D} \subset \{|X|+|Y| \le D_*^{1/2}\}$, Lemma~\ref{lem:far_vel} gives $\operatorname{supp}(q+\epsilon v) \cap \{|X'|+|Y'|\le D_*^{1/2}\} \subset \{|Y'|\le E_0 + 1\}$, so combining the strip bound \eqref{eq:strip_schur} on $|X'|+|Y'| \le D_*^{1/2}$ with evenness outside $D_*^{1/2}$ yields
\[
\frac{a}{\delta}\|U_\beta(q + \epsilon v)\|_{L^\infty(\Omega_{2D})}
\le C_\beta \nu \Big(E_0^{1-\beta} + D B_* D_*^{-\beta/2}\Big)
\le C_\beta Q^{3 + \lceil 100/\beta \rceil}.
\]
Dividing by the transition width $D/(3n)$ of $\alpha_i$ yields at most $C_\beta \mathsf{M} Q^{3 + \lceil 100/\beta \rceil} D^{-1} x \ll x$ by \eqref{eq:hierarchy}. Thus all $\nabla_z \alpha_i$ terms together cost at most $C x$.

We also bound the third term $a\epsilon K_{\beta,\delta d_1} v$ in \eqref{eq:u_diff} once and for all. By Lemma~\ref{lem:op_bounds}(4) (\eqref{eq:small_L1}), $\|k_{\beta,\delta d_1}\|_{L^1(\mathbb{R}^2)} \le C_\beta \delta^{1-\beta}$.
\begin{itemize}
\item On $\operatorname{supp}(\alpha_i) \cap \operatorname{supp}(\nabla_z W) \subset \{|Y| \ge 4\gamma\}$, the convolution $K_{\beta,\delta d_1} v$ evaluates $v$ only on $\{|Y'| \ge 4\gamma - \gamma/4\} \subset \{|Y'| \ge y_{i-1}(t)\}$ inside $\Omega_{\xi_{i-1}}$. By Young's inequality $L^1 * L^2 \to L^2$,
\[
\|a\epsilon K_{\beta,\delta d_1} v\|_{L^2(\operatorname{supp}(\alpha_i)\cap\operatorname{supp}(\nabla_z W))}
\le C_\beta a \epsilon \delta^{1-\beta} \|v\|_{L^2(\Omega_{\xi_{i-1}}\cap\{|Y'|\ge y_{i-1}\})}
\le C_\beta \delta \nu \epsilon \sqrt{m_{i-1}}.
\]
\item Everywhere on $\mathbb{T}^2$, Young's inequality $L^1 * L^\infty \to L^\infty$ gives the direct pointwise bound
\begin{equation}\label{eq:Kd1_Linf}
\|a\epsilon K_{\beta,\delta d_1} v\|_{L^\infty(\mathbb{T}^2)} \le C_\beta \delta \nu \epsilon.
\end{equation}
\end{itemize}
In particular, the contribution of $a\epsilon K_{\beta,\delta d_1} v$ to the $\nabla_z \beta_i$ term is at most $C_{\beta,\gamma} n \nu \epsilon m_{i-1} \le m_{i-1}$ since $n \epsilon = \mathsf{M} e^{-cL} \ll 1$ (avoiding any $L^p$ loss).

It remains to estimate the middle term $a K_{\beta,\delta d}(q - W)$ in \eqref{eq:u_diff}, where the global $L^2$-norm of $K_{\beta,\delta d}$ would grow like $(\delta d)^{1-\beta}$. We treat $\beta \in (\frac{1}{2}, 1)$ and $\beta \in (0, \frac{1}{2}]$ separately so that every factor remains strictly below $\mathsf{M} = Q^{10000}$.

\emph{Case 1: $\frac{1}{2} < \beta < 1$.}
Here $E_0 = Q^{\lceil 100/\beta \rceil} \le Q^{200}$, so $(E_0 + 1)^{1-\beta} \le 2 Q^{100}$. By Lemma~\ref{lem:far_vel}, both $q$ and $W$ are supported in $\{|Y'| \le E_0 + 1\}$ on $\Omega_{2D}$. Applying the uniform-in-$d$ horizontal-strip Schur bound \eqref{eq:strip_schur} on $\{|Y| \le E_0 + 1\}$ gives
\[
\|a K_{\beta,\delta d}(q - W)\|_{L^2(\operatorname{supp}(\alpha_i) \cap \{|Y| \le E_0 + 1\})}
\le C_\beta \delta \nu (E_0 + 1)^{1-\beta} \sqrt{E_{i-1}}
\le C_\beta \delta \nu Q^{100} \sqrt{E_{i-1}}.
\]
Since $|\nabla_z W| \le Q^{100}/\delta$, $|R_W| \le e^{-2\mathsf{M}}$, and $E_i(0) \le |\Omega_{2D}(0)| e^{-4\mathsf{M}} \le e^{-3\mathsf{M}}$, Cauchy--Schwarz yields
\begin{align*}
E_i(t) &\le C_\beta Q^{600} \int_0^t \big(E_{i-1} + \epsilon^2 m_{i-1}\big)\,du + e^{-\mathsf{M}/2},\\
m_i(t) &\le C_{\beta,\gamma} Q^{600} \int_0^t \Big(m_{i-1} + n \sqrt{E_{i-1} m_{i-1}}\Big)\,du + e^{-\mathsf{M}/2}.
\end{align*}
Setting $\epsilon' := \max(\epsilon, e^{-\mathsf{M}/20})$ and $A_i := E_i + (\epsilon')^2 m_i$, we have $n\epsilon' \to 0$, so
\[
A_i(t) \le Q^{700} \int_0^t A_{i-1}(u)\,du + 2 e^{-\mathsf{M}/2}.
\]
Since $A_0 \le C$, iterating $n = \lceil \mathsf{M} \rceil$ times gives
\[
A_n(t) \le C \frac{(T Q^{700})^n}{n!} + 2 e^{-\mathsf{M}/2} \exp(T Q^{700}) \le e^{-\mathsf{M}/3}.
\]
Dividing by $(\epsilon')^2$ yields \eqref{eq:compare_est}.

\emph{Case 2: $0 < \beta \le \frac{1}{2}$.}
Here we introduce a vertical mass barrier above the strip $\{|Y| \le 3\}$. Let $f^+(t)$ be the integrand in \eqref{eq:W_vert_outer}, set
\[
y_i^+(t) := 4 + \frac{i}{2n} + \int_0^t f^+(u)\,du \in \big[4,\, 19/4\big],
\]
and let $\beta_i^+$ be a smooth nondecreasing cutoff of $|Y| - y_i^+(t)$, vanishing on $(-\infty, -1/(4n)]$ and equal to $1$ on $[0,\infty)$, with $|\nabla_z \beta_i^+| \le C n/\delta$. On the transition layer of $\beta_i^+$, $|Y| \in [y_{i-1}^+, y_i^+] \subset [4, 5]$, so $(\partial_t + u^\sharp \cdot \nabla_z)\beta_i^+ \le 0$ by \eqref{eq:W_vert_outer}. Define
\[
q_i^+(t) := \int_{\Omega_{\xi_i}(t) \cap \{|Y| \ge y_i^+(t)\}} q(t,z)\,dz,
\]
which vanishes at $t = 0$ by \eqref{eq:init_supp}. Test $(\partial_t + u\cdot\nabla_z) q = 0$ against $\alpha_i \beta_i^+$.

On $\Omega_{\xi_{i-1}}$, split $q - W = g_{\mathrm{in}} + g_{\mathrm{out}}$, where
\[
g_{\mathrm{in}} := (q - W)\mathbf{1}_{\Omega_{\xi_{i-1}} \cap \{|Y'| < y_{i-1}^+\}}, \qquad
g_{\mathrm{out}} := q \mathbf{1}_{\Omega_{\xi_{i-1}} \cap \{|Y'| \ge y_{i-1}^+\}}
\]
(using $W = 0$ on $|Y'| \ge 3$).
\begin{itemize}
\item For $g_{\mathrm{in}}$, since $\operatorname{supp}(g_{\mathrm{in}}) \subset \{|Y'| \le 5\}$, the strip Schur bound \eqref{eq:strip_schur} on $\{|Y| \le 5\}$ yields, uniformly in $d$,
\[
\|a K_{\beta,\delta d} g_{\mathrm{in}}\|_{L^2(\operatorname{supp}(\alpha_i) \cap \{|Y| \le 5\})} \le C_\beta \delta \nu \sqrt{E_{i-1}}.
\]
By Cauchy--Schwarz, $a K_{\beta,\delta d} g_{\mathrm{in}}$ contributes at most $C_\beta Q^{100} \nu E_{i-1}$ to $\dot{E}_i$, at most $C_{\beta,\gamma} n \nu \sqrt{E_{i-1} m_{i-1}}$ to $\dot{m}_i$, and (using $\|q\|_{L^2(\operatorname{supp}(\alpha_i \nabla_z \beta_i^+))} \le \sqrt{q_{i-1}^+}$) at most $C_\beta n \nu \sqrt{E_{i-1} q_{i-1}^+}$ to $\dot{q}_i^+$.
\item For $g_{\mathrm{out}}$, note that $\|g_{\mathrm{out}}\|_{L^1} = q_{i-1}^+$. For any measurable vertical band $I_Y \subset \mathbb{R}$ and any fixed $z' = \delta O(X', Y')^t \in \mathbb{R}^2$, integrating \eqref{eq:kd_pointwise} in $X$ first gives
\begin{equation}\label{eq:band_fubini}
\int_{Y \in I_Y} \int_{\mathbb{R}} |k_{\beta,\delta d}(z - z')|\,dz
\le C_\beta \delta^{1-\beta} \int_{I_Y} |Y - Y'|^{-\beta}\,dY
\le \frac{C_\beta}{1-\beta} \delta^{1-\beta} |I_Y|^{1-\beta},
\end{equation}
uniformly in $z'$ and $d$. Applying Fubini's theorem together with $|q - W|, v, q \le 1$ and $a \delta^{-\beta} = \nu$:
  \begin{itemize}
  \item In $\dot{E}_i$ ($I_Y = [-3,3]$, $|I_Y| = 6$, $|\nabla_z W| \le Q^{100}/\delta$), $a K_{\beta,\delta d} g_{\mathrm{out}}$ contributes at most $C_\beta Q^{100} \nu q_{i-1}^+$.
  \item In $\dot{m}_i$ ($I_Y = [-2\gamma, 2\gamma]$, $|\nabla_z \beta_i| \le C_\gamma n/\delta$), it contributes at most $C_{\beta,\gamma} n \nu q_{i-1}^+$.
  \item In $\dot{q}_i^+$ ($I_Y = \{|Y| \in [y_{i-1}^+, y_i^+]\}$, whose total measure is $|I_Y| \le 1/n$, and $|\nabla_z \beta_i^+| \le C n/\delta$), \eqref{eq:band_fubini} gives
  \[
  \frac{C n}{\delta} \cdot a \cdot C_\beta \delta^{1-\beta} n^{-(1-\beta)} q_{i-1}^+
  = C_\beta \nu n^\beta q_{i-1}^+ \le C_\beta \nu n^{1/2} q_{i-1}^+,
  \]
  because $\beta \le \frac{1}{2}$.
  \end{itemize}
\end{itemize}
In $\dot{q}_i^+$, the remaining term $a\epsilon K_{\beta,\delta d_1} v$ costs at most $C_\beta n \nu \epsilon q_{i-1}^+ \le q_{i-1}^+$ by \eqref{eq:Kd1_Linf}, and $U_\beta P_{\mathrm{in}}$ costs at most $C n e^{-\mathsf{M}} q_{i-1}^+ \le q_{i-1}^+$. Collecting all bounds gives, for $1 \le i \le n$,
\begin{align*}
E_i(t) &\le C_\beta Q^{600} \int_0^t \big(E_{i-1} + \epsilon^2 m_{i-1} + q_{i-1}^+\big)\,du + e^{-\mathsf{M}/2},\\
m_i(t) &\le C_{\beta,\gamma} Q^{600} \int_0^t \Big(m_{i-1} + n\sqrt{E_{i-1} m_{i-1}} + n q_{i-1}^+\Big)\,du + e^{-\mathsf{M}/2},\\
q_i^+(t) &\le C_\beta Q^{600} \int_0^t \Big(n^{1/2} q_{i-1}^+ + n\sqrt{E_{i-1} q_{i-1}^+}\Big)\,du + e^{-\mathsf{M}/2}.
\end{align*}
Set $\epsilon' := \max(\epsilon, e^{-\mathsf{M}/20})$ and form the weighted combination
\[
A_i(t) := E_i(t) + (\epsilon')^2 m_i(t) + n^{-2/3} q_i^+(t).
\]
In the resulting inequality, the cross terms satisfy $q_{i-1}^+ = n^{2/3}(n^{-2/3} q_{i-1}^+)$, $n^{-2/3} \cdot n \sqrt{E_{i-1} q_{i-1}^+} = n^{2/3} \sqrt{E_{i-1} \cdot n^{-2/3} q_{i-1}^+}$, $(\epsilon')^2 n q_{i-1}^+ = (\epsilon')^2 n^{5/3}(n^{-2/3} q_{i-1}^+) \ll n^{-2/3} q_{i-1}^+$, and $n\epsilon' \ll 1$. Since $n^{1/2} \le n^{2/3}$, we obtain
\[
A_i(t) \le Q^{700} n^{2/3} \int_0^t A_{i-1}(u)\,du + 3 e^{-\mathsf{M}/2}.
\]
Iterating $n = \lceil \mathsf{M} \rceil$ times (with $\mathsf{M} = Q^{10000}$, $A_0 \le C$, and $T \le Q^2$) and applying Stirling's bound $n! \ge (n/e)^n$ yields
\[
A_n(t)
\le C \frac{(T Q^{700} n^{2/3})^n}{n!} + 3 e^{-\mathsf{M}/2} \exp\!\big(T Q^{700} n^{2/3}\big)
\le C \left(\frac{e Q^{702}}{n^{1/3}}\right)^n + 3 \exp\!\Big(-\frac{\mathsf{M}}{2} + Q^{7369}\Big)
\le e^{-\mathsf{M}/3},
\]
because $n^{1/3} \ge Q^{10000/3} \gg e Q^{702}$ and $Q^{7369} \ll \mathsf{M}$. Dividing by $(\epsilon')^2$ proves \eqref{eq:compare_est}.
\end{proof}

\begin{remark}[First strip on $\mathbb{T}^2$]\label{rem:first_compare}
For the first strip ($j = 1$), take $q = q_1$, $a = a_1$, $W = W_1$, $\delta = 1$, $P = 0$, and $V = a_1 \epsilon(U_\beta - K_{\beta,d_1}) v$ in Proposition~\ref{prop:first_strip}. The proof of Lemma~\ref{lem:compare} simplifies on the full torus $\mathbb{T}^2$: let $Y$ be the vertical coordinate modulo $2\pi$ with $|Y|$ its distance to $0$, take $\alpha_i \equiv 1$, and replace $K_{\beta,\delta d}(q - W)$ by $U_\beta(q_1 - W_1)$. By \eqref{eq:U_Lp}, $\|U_\beta(q_1 - W_1)\|_{L^2(\mathbb{T}^2)} \le C_\beta \|q_1 - W_1\|_{L^2(\mathbb{T}^2)}$ directly with no strip restriction or vertical barrier needed, while \eqref{eq:Kd1_Linf} still holds with $\delta = 1$. Hence the coupled iteration for $E_i \equiv \|q_1 - W_1\|_{L^2(\mathbb{T}^2)}^2$ and $m_i$ closes identically and gives $\|q_1 - W_1\|_{L^2(\mathbb{T}^2)}^2 \le e^{-\mathsf{M}_1/8}$.
\end{remark}

\section{Choosing the initial data and proof of Theorem~\ref{thm:main}}\label{sec:initial_data}

In this section we prove Theorem~\ref{thm:main}, assuming Propositions~\ref{prop:strip} and~\ref{prop:first_strip} together with the comparison lemmas of Section~\ref{sec:comparison} (Lemmas~\ref{lem:old_mass}, \ref{lem:far_vel}, \ref{lem:compare}, and Remark~\ref{rem:first_compare}).

\subsection{Local well-posedness and continuation for $0 < \beta < 1$}\label{sec:lwp}

We first record the elementary local well-posedness, continuous dependence, and continuation criterion for \eqref{eq:gsqg} on $\mathbb{T}^2$. Because $0 < \beta < 1$, the Biot--Savart kernel $k_\beta$ lies in $L^1(\mathbb{T}^2)$, making these estimates substantially simpler than for $\beta = 1$.

\begin{lemma}\label{lem:lwp}
Let $\beta \in (0,1)$ and $m \ge 4$ be an integer. For every smooth solution $\theta$ of \eqref{eq:gsqg} on $\mathbb{T}^2$,
\begin{equation}\label{eq:grad_u_inf}
\|\nabla u\|_{L^\infty(\mathbb{T}^2)} \le C_\beta \|\nabla \theta\|_{L^\infty(\mathbb{T}^2)},
\end{equation}
and
\begin{equation}\label{eq:Hm_apriori}
\frac{d}{dt}\|\theta(t)\|_{H^m(\mathbb{T}^2)} \le C_{m,\beta} \|\nabla \theta(t)\|_{L^\infty(\mathbb{T}^2)} \|\theta(t)\|_{H^m(\mathbb{T}^2)}.
\end{equation}
Consequently, for every $\theta_0 \in C^\infty(\mathbb{T}^2)$, there exists a unique maximal smooth solution $\theta \in C^\infty([0,T_*)\times \mathbb{T}^2)$ of \eqref{eq:gsqg}. If $T_* < \infty$, then $\int_0^{T_*} \|\nabla \theta(t)\|_{L^\infty(\mathbb{T}^2)}\,dt = +\infty$. Moreover, on any closed interval $[0,T] \subset [0,T_*)$, the solution map $\tilde{\theta}_0 \mapsto \tilde{\theta}$ is defined and continuous from a $C^\infty(\mathbb{T}^2)$-neighborhood of $\theta_0$ into $C([0,T]; C^\infty(\mathbb{T}^2))$.
\end{lemma}

\begin{proof}
Since $\nabla$ commutes with convolution by $k_\beta$, we have $\nabla u = k_\beta * \nabla \theta$ on $\mathbb{T}^2$; Lemma~\ref{lem:op_bounds}(2) at $p = \infty$ immediately gives \eqref{eq:grad_u_inf}. Moreover, for every $k \in \mathbb{Z}^2 \setminus \{0\}$, $|\widehat{u}(k)| = |k|^{-1+\beta}|\widehat{\theta}(k)| \le |\widehat{\theta}(k)|$ since $\beta < 1$, whence $\|u\|_{H^s(\mathbb{T}^2)} \le \|\theta\|_{H^s(\mathbb{T}^2)}$ for all $s \ge 0$.

For any multi-index $\alpha$ with $|\alpha| = m \ge 4$, apply $\partial^\alpha$ to \eqref{eq:gsqg}, test against $\partial^\alpha \theta$, and integrate the highest-order transport term $\int (u\cdot\nabla\partial^\alpha\theta)\partial^\alpha\theta\,dz = 0$ by parts using $\nabla\cdot u = 0$:
\[
\frac{1}{2}\frac{d}{dt}\|\partial^\alpha\theta\|_{L^2}^2
= -\sum_{0 < \gamma \le \alpha} \binom{\alpha}{\gamma} \int_{\mathbb{T}^2} (\partial^\gamma u \cdot \nabla \partial^{\alpha-\gamma}\theta)\,\partial^\alpha\theta\,dz.
\]
For each $0 < \gamma \le \alpha$ with $|\gamma| = k \in \{1,\dots,m\}$, write $p_k = 2(m-1)/(k-1)$ and $q_k = 2(m-1)/(m-k)$ (with $p_1 = \infty, q_1 = 2$ and $p_m = 2, q_m = \infty$), so $\frac{1}{p_k} + \frac{1}{q_k} = \frac{1}{2}$. By the Gagliardo--Nirenberg interpolation inequality on $\mathbb{T}^2$,
\[
\|\partial^\gamma u\|_{L^{p_k}} \le C_m \|\nabla u\|_{L^\infty}^{1 - \frac{k-1}{m-1}} \|D^m u\|_{L^2}^{\frac{k-1}{m-1}}, \qquad
\|\nabla \partial^{\alpha-\gamma}\theta\|_{L^{q_k}} \le C_m \|\nabla \theta\|_{L^\infty}^{\frac{k-1}{m-1}} \|D^m \theta\|_{L^2}^{1 - \frac{k-1}{m-1}}.
\]
Multiplying these two bounds, using $\|D^m u\|_{L^2} \le \|D^m \theta\|_{L^2}$ and \eqref{eq:grad_u_inf}, and summing over $|\alpha| \le m$ yields \eqref{eq:Hm_apriori}.

At $m = 4$, Sobolev embedding $\|\nabla \theta\|_\infty \le C \|\theta\|_{H^4}$ gives $\frac{d}{dt}\|\theta\|_{H^4} \le C_\beta \|\theta\|_{H^4}^2$. The identical estimates hold for Fourier-Galerkin truncations $\partial_t \theta_N + P_N(u_N \cdot \nabla \theta_N) = 0$ (since $P_N$ is self-adjoint and commutes with $U_\beta$), giving a common short existence time and uniform $H^m$ bounds for every $m \ge 4$, hence a smooth solution by compactness. By Gr\"onwall's inequality applied to \eqref{eq:Hm_apriori}, if $\int_0^{T_*} \|\nabla \theta(t)\|_\infty\,dt < \infty$ then $\|\theta(t)\|_{H^m}$ stays bounded for every $m \ge 4$, allowing continuation past $T_*$.

Finally, if $\Theta$ and $\theta = \Theta + f$ are two smooth solutions on $[0,T]$, then $\partial_t f + (U_\beta(\Theta+f))\cdot\nabla f + (U_\beta f)\cdot\nabla\Theta = 0$. The same commutator estimate gives
\[
\frac{d}{dt}\|f\|_{H^m} \le C_{m,\beta}\big(\|\Theta\|_{H^{m+1}} + \|f\|_{H^m}\big)\|f\|_{H^m} \qquad (m \ge 4),
\]
which implies uniqueness ($f(0)=0 \implies f\equiv 0$) and continuity of $\theta_0 \mapsto \theta$ in $C([0,T]; C^\infty(\mathbb{T}^2))$.
\end{proof}

\subsection{A compact convex set of initial data}\label{sec:compact_set}

We fix the constants in strict logical order: first the two shear profiles in Section~\ref{sec:spectral} fix $\gamma, \tau$ and the constants in \eqref{eq:A_bounds}; Lemma~\ref{lem:length} then fixes the uniform constants in \eqref{eq:M_hyp1}--\eqref{eq:M_hyp3}; finally we choose $L_1 = L_1(\beta)$ sufficiently large. The same $L_1$ and $T = L_1^{a_\beta}$ are fixed for all strips.

For $j = 1$, take $a_1 q_1^0$ from Proposition~\ref{prop:first_strip}. For $j \ge 2$, let the amplitude $a_j$ and initial profile $q_j^0$ vary independently as follows. Since $a_j = H_j (w_j / R_{j-1})^\beta$ with $e^{c L_{j-1}} \le R_{j-1} \le e^{C L_{j-1}}$ and $w_j = e^{-\sqrt{L_{j-1}}}$, choose $0 < c_2 < C_2$ so that $a_j$ from \eqref{eq:rescaled_vars} always lies in
\begin{equation}\label{eq:aj_range}
e^{-C_2 \beta L_{j-1}} \le a_j \le e^{-c_2 \beta L_{j-1}} \qquad (j \ge 2).
\end{equation}
Because $L_i = L_{i-1}^{5/4}$, we then have for every $j \ge 1$ (for $L_1$ large enough),
\begin{equation}\label{eq:aj_tail}
\sum_{i > j} a_i \le e^{-\frac{1}{2} c_2 \beta L_j}.
\end{equation}
Fix $0 < c_1 < \frac{1}{4} c_2 \beta$ in \eqref{eq:V_bounds} and Proposition~\ref{prop:first_strip}, and fix a large constant $C$ in \eqref{eq:V_bounds} accommodating \eqref{eq:k_diff_decay}, \eqref{eq:far_vel_est}, and the Taylor estimates below.

Let $\mathcal{K}_j$ be the set of smooth even functions $q_j^0 : \mathbb{T}^2 \to [0,1]$, supported in $|z| \le R_{b,j} w_j$, vanishing for $|z_2| \ge 3 w_j$, and equal to $1$ for $|z| \le 3\gamma w_j$, satisfying the $C^i$ bounds \eqref{eq:q0_Cm} through order $m_j$ (where $m_j \le j + m_0$ is the largest integer for which $L_j \ge L(m_j)$, with $L(m)$ the nondecreasing threshold in Proposition~\ref{prop:strip} and Lemma~\ref{lem:length}, so $m_j \to \infty$ as $j \to \infty$), together with the $L_j$-dependent $C^i$ bounds of Proposition~\ref{prop:strip}(2) for $i > m_j$. Enlarging these constants if needed to contain a rescaled smooth cutoff ensures $\mathcal{K}_j$ is nonempty; by Arzel\`a--Ascoli and a diagonal argument, $\mathcal{K}_j$ is compact and convex in $C^\infty(\mathbb{T}^2)$.

Define the compact convex product space
\[
\mathcal{X} := \prod_{j=2}^\infty \Big([e^{-C_2 \beta L_{j-1}},\, e^{-c_2 \beta L_{j-1}}] \times \mathcal{K}_j\Big),
\]
equipped with the product topology (uniform convergence in $C^\infty$ on each factor). For each $(a_j, q_j^0)_{j\ge 2} \in \mathcal{X}$, define
\begin{equation}\label{eq:theta0_sum}
\theta_0 := \sum_{j=1}^\infty a_j q_j^0.
\end{equation}
For every fixed differentiation order $m \ge 0$ and all sufficiently large $j$ (so $m_j \ge m$), \eqref{eq:q0_Cm} and \eqref{eq:aj_range} give
\[
a_j \|D^m q_j^0\|_\infty \le C_m a_j w_j^{-m} \le C_m \exp\!\big(-c_2 \beta L_{j-1} + m\sqrt{L_{j-1}}\big),
\]
which is rapidly summable in $j$ for every fixed $\beta \in (0,1)$ and every $m \ge 0$. Hence \eqref{eq:theta0_sum} defines a continuous map $\mathcal{X} \to C^\infty(\mathbb{T}^2)$. Since every normalized profile $q_j^0$ is constant equal to $1$ near $0$ (so each summand $a_j q_j^0$ equals $a_j$ near $0$), while for every $z \in \mathbb{T}^2 \setminus \{0\}$ all sufficiently large $j \ge 2$ satisfy $R_{b,j} w_j < |z|$ and hence $q_j^0(z) = 0 < 1 = q_j^0(0)$, the sum $\theta_0$ is even, attains its strict global maximum at $0$, and satisfies $\partial^\alpha \theta_0(0) = 0$ for all $|\alpha| > 0$.

Assume toward a contradiction that every $\theta_0$ of the form \eqref{eq:theta0_sum} admits a smooth solution $\theta$ of \eqref{eq:gsqg} on $[0,T]$. For each element of $\mathcal{X}$, let $q_j(t,\cdot)$ denote the transport of $q_j^0$ by the smooth velocity $u = U_\beta \theta$, and set
\[
\theta = \sum_{j=1}^\infty a_j q_j, \qquad P_j := \sum_{i=1}^j a_i(q_i - 1), \qquad v_j^+ := \sum_{i > j} a_i q_i.
\]
By Lemma~\ref{lem:lwp} and smooth dependence of ODE flows, each $q_j, P_j, v_j^+$ depends continuously on the element of $\mathcal{X}$ in $C([0,T]; C^\infty(\mathbb{T}^2))$. Every $q_j$ is even with $0 \le q_j \le 1$, and $u(t,0) = 0$.

\subsection{The continuous map $\mathcal{X} \to \mathcal{X}$ and its fixed point}\label{sec:fixed_point}

We define a continuous map $\Phi : \mathcal{X} \to \mathcal{X}$ recursively using two continuous retractions onto the admissible error classes.

Start at $j = 1$ with $V := (U_\beta - K_{\beta, d_1}) v_1^+$. By \eqref{eq:k_diff_decay} and \eqref{eq:aj_tail}, $\|V(t)\|_{C^i(\mathbb{T}^2)} \le C_i e^{-c_1 L_1}$ for all $i \ge 0$. Apply Proposition~\ref{prop:first_strip} to obtain $W_1$ and $\hat{M}_1 = a_1 D U_\beta W_1(t,0)$. At each step $i \ge 1$, after computing $\hat{M}_i$, set
\begin{equation}\label{eq:Mi_proj}
r_i := \gamma \delta_i, \qquad M_i^o := D U_\beta(P_i \psi_i)(0), \qquad M_i := \hat{M}_i + \Pi_i(M_i^o - \hat{M}_i),
\end{equation}
where $\delta_1 := 1$ and $\psi_i$ is a fixed smooth radial cutoff rescaled to vanish on $B_{r_i/2}$ and equal $1$ outside $B_{r_i}$, with values in $[0,1]$. All matrices are trace-free, equipped with the Euclidean (Frobenius) norm $|\cdot|$ on $\mathfrak{sl}_2(\mathbb{R})$. Here $\Pi_i$ is a continuous retraction onto the closed convex set $\mathcal{E}_i$ of continuous trace-free matrix paths satisfying \eqref{eq:Rj_bounds}: first project pointwise onto the closed ball $\{|\mathcal{R}| \le \rho_i\}$, then on $I_i$ take the unique $L^2(I_i)$-nearest element of the closed convex set satisfying both bounds in \eqref{eq:Rj_bounds} (continuous in $C(I_i)$ by compactness of $\mathcal{E}_i$ in $C(I_i)$ and uniqueness of the nearest point), and on $[0, T - \tau L_i^{a_\beta}/H_i]$ add the boundary jump at the joining time and project once more onto the ball of radius $\rho_i$.

At step $j \ge 2$, use $M_{j-1}$ and $b_0$ from Lemma~\ref{lem:length} to define $O_j, \delta_j, R_{j-1}, \Omega_\xi$, and the new amplitude $\tilde{a}_j := H_j (w_j / R_{j-1})^\beta \in [e^{-C_2\beta L_{j-1}}, e^{-c_2\beta L_{j-1}}]$. On $|X|, |Y| \le 2 R_b$, set $z = \delta O(X,Y)^t$ and define the odd divergence-free fields
\begin{equation}\label{eq:V0_V1}
\begin{aligned}
V_0^o(t,X,Y) &:= \frac{O^t}{\delta}\Big[U_\beta\big(P_{j-1}\mathbf{1}_{\Omega_{D_*}^c}\big)(z) - M_{j-1}z + a_j (U_\beta - K_{\beta, \delta d}) q_j(z)\Big], \\
V_1(t,X,Y) &:= \frac{O^t}{\delta}(U_\beta - K_{\beta, \delta d_1}) v_j^+(z).
\end{aligned}
\end{equation}
Both fields depend continuously on the input in $\mathcal{X}$ (in the first term of $V_0^o$, the cutoff boundary stays at distance $\ge c \delta D_* \gg \delta R_b$, where $k_\beta$ is smooth and symmetric differences of nearby rectangles have small area).

We check that $V_1$ satisfies the second bound in \eqref{eq:V_bounds} automatically. By \eqref{eq:k_diff_decay} with radius $\delta d_1$ ($\delta d_1 \ll 1$), for $n = |\alpha| = 0$,
\[
\int_{\mathbb{T}^2} |(k_\beta - k_{\beta, \delta d_1})(z')|\,dz' \le C_\beta \int_0^{2\pi} (\delta d_1 + \rho)^{-1-\beta} \rho\,d\rho \le \frac{C_\beta}{1-\beta},
\]
while for $n = |\alpha| \ge 1$, rescaled differentiation multiplies by $\delta^n$ and integrates against $(\delta d_1 + \rho)^{-1-\beta-n}$:
\[
\delta^n \int_{\mathbb{T}^2} |\partial_z^\alpha(k_\beta - k_{\beta, \delta d_1})(z')|\,dz'
\le C_{\beta,\gamma}^{n+1}(n!)^2 \delta^n (\delta d_1)^{1-\beta-n}
= C_{\beta,\gamma}^{n+1}(n!)^2 \delta^{1-\beta}.
\]
Dividing by $\delta$ (and using $\delta^{-\beta} \le \delta^{-1}$ for $\delta \le 1$) gives, for every $n \ge 0$,
\[
|\partial_{X,Y}^\alpha V_1| \le C_{\beta,\gamma}^{n+1}(n!)^2 \delta^{-1} \|v_j^+\|_\infty \le C_{\beta,\gamma}^{n+1}(n!)^2 e^{C l} e^{-\frac{1}{2} c_2 \beta L_j} \le e^{-c_1 L_j} C^{n+1}(n!)^2,
\]
since $l = L_j^{4/5} = o(L_j)$ and $c_1 < \frac{1}{4} c_2 \beta$.

For $V_0$, let $V_0(t,\cdot)$ be the unique $L^2([-2R_b,2R_b]^2)$-nearest point to $V_0^o(t,\cdot)$ in the closed convex set of odd divergence-free fields satisfying the first inequality in \eqref{eq:V_bounds}; since this set is compact in $C^\infty([-2R_b,2R_b]^2)$, the projection is continuous in $C^\infty$ uniformly in time. Applying Proposition~\ref{prop:strip} produces $\tilde{q}_j^0 \in \mathcal{K}_j$ and $A_j$, from which we form $\hat{M}_j$ via \eqref{eq:Mhat}, apply \eqref{eq:Mi_proj}, and proceed inductively.

By induction, the histories $(M_{j-1}, b_0, V_0, V_1)$ at each fixed $j$ stay in a compact set, so Proposition~\ref{prop:strip} yields a continuous map $\Phi : \mathcal{X} \to \mathcal{X}$, $(a_j, q_j^0)_{j\ge 2} \mapsto (\tilde{a}_j, \tilde{q}_j^0)_{j\ge 2}$. Freezing the tail $(a_j, q_j^0)_{j > N}$ and applying Schauder's fixed-point theorem to the first $N-1$ factors (in the uniform norm, which agrees with the $C^\infty$ topology on the compact sets $\mathcal{K}_j$), then extracting a convergent subsequence in the product space $\mathcal{X}$ as $N \to \infty$, yields a fixed point of $\Phi$.

\subsection{Removal of the projections at a fixed point}\label{sec:projections}

Fix a fixed point of $\Phi$ from now on; thus $a_j = H_j(w_j/R_{j-1})^\beta$ and $q_j^0$ is the initial datum produced by Proposition~\ref{prop:strip} (and $q_1^0$ by Proposition~\ref{prop:first_strip}). We prove by induction on $i \ge 1$ that, uniformly on $[0,T]$,
\begin{equation}\label{eq:ind_claim}
m_i := \int_{B_{r_i}} |P_i|\,dz \le e^{-\mathsf{M}_i/30}, \qquad
|M_i^o - \hat{M}_i| < \frac{\rho_i}{2}, \qquad
M_i = M_i^o.
\end{equation}
We first establish the time-derivative bound for $M_j^o$ needed to remove the Lipschitz projection in $\Pi_j$.

\begin{lemma}\label{lem:Mdot}
Fix $j \ge 1$, and recall $r_i = \gamma \delta_i$ (with $\delta_1 = 1$) and $\mathsf{M}_i = Q_i^{10000}$. Suppose the mass bound $m_i \le e^{-\mathsf{M}_i/30}$ in \eqref{eq:ind_claim} holds for all $1 \le i \le j-1$ (vacuously satisfied when $j = 1$). Then on $[0,T]$,
\begin{equation}\label{eq:Mdot_bound}
\left|\frac{d}{dt} M_j^o\right| \le C_\beta H_j^2 \big(1 + |\log r_j|\big)^2.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:length} and \eqref{eq:params}, the strip thicknesses are exponentially separated: for every $i \ge 2$,
\begin{equation}\label{eq:delta_sep}
\frac{\delta_i(t)}{\delta_{i-1}(t)} = \frac{w_i}{w_{i-1}} \frac{g_{i-2}(t)}{g_{i-1}(t)} \le C e^{-\sqrt{L_{i-1}} + \sqrt{L_{i-2}}} \le e^{-0.9\sqrt{L_{i-1}}},
\end{equation}
with $\delta_2(t)/\delta_1 = w_2/g_1(t) \le L_1 e^{-\sqrt{L_1}} \le e^{-0.9\sqrt{L_1}}$.

We first claim that for every radius $r \in [r_j/4, 10]$,
\begin{equation}\label{eq:Pj_L2_Br}
\|P_j\|_{L^2(B_r)} + \left\|\sum_{i=1}^\infty a_i(q_i - 1)\right\|_{L^2(B_r)} \le C_\beta H_j r^{1+\beta}.
\end{equation}
For $r \ge r_1/4$, \eqref{eq:Pj_L2_Br} is immediate from boundedness. For $r_{i+1}/4 \le r < r_i/4$ ($1 \le i \le j-1$), split the sum at index $i$: by the inductive hypothesis and $0 \le |P_i| \le C$, we have $\|P_i\|_{L^2(B_r)} \le C \sqrt{m_i} \le C e^{-\mathsf{M}_i/60}$, which is negligible compared to $r_{i+1}^{1+\beta}$ since $|\log r_{i+1}| \le C L_i \ll \mathsf{M}_i$. The remaining terms $\sum_{k \ge i+1} a_k(q_k - 1)$ have $L^\infty$ amplitude at most
\[
2 a_{i+1} = 2 \nu_{i+1}(t)\,\delta_{i+1}(t)^\beta \le 2 H_{i+1} \left(\frac{r_{i+1}}{\gamma}\right)^\beta \le C_{\beta,\gamma} H_j r^\beta,
\]
since $\nu_{i+1} \le H_{i+1} \le H_j$. Taking the $L^2(B_r)$ norm (area $\pi r^2$) yields $C_\beta H_j r^{1+\beta}$, proving \eqref{eq:Pj_L2_Br}.

Next, we claim that for every $r \in [r_j/4, 10]$,
\begin{equation}\label{eq:u_L2_Br}
\|u\|_{L^2(B_r)} \le C_\beta H_j r^2 \big(1 + \log^+(1/r)\big).
\end{equation}
Write $\tilde{\theta} := \sum_{i=1}^\infty a_i(q_i - 1)$, so $u = U_\beta \tilde{\theta}$, and decompose $\tilde{\theta} = \tilde{\theta}\mathbf{1}_{B_{2r}} + \sum_{k \ge 0} \tilde{\theta}\mathbf{1}_{A_k}$ into the ball $B_{2r}$ and dyadic annuli $A_k = \{2^{k+1} r \le |z| < 2^{k+2} r\}$ of radius $r' = 2^{k+1} r \ge 2r$.
\begin{itemize}
\item On $B_{2r}$, by Young's inequality with $\|k_\beta \mathbf{1}_{B_{3r}}\|_{L^1} \le C_\beta r^{1-\beta}$ and \eqref{eq:Pj_L2_Br},
\[
\|U_\beta(\tilde{\theta}\mathbf{1}_{B_{2r}})\|_{L^2(B_r)} \le C_\beta r^{1-\beta}\|\tilde{\theta}\|_{L^2(B_{2r})} \le C_\beta H_j r^{1-\beta} r^{1+\beta} = C_\beta H_j r^2.
\]
\item On each outer annulus $A_k$ ($r' \ge 2r$), $\tilde{\theta}\mathbf{1}_{A_k}$ is even, so $U_\beta(\tilde{\theta}\mathbf{1}_{A_k})(0) = 0$. By \eqref{eq:k_decay} at $n = 1$, for every $z \in B_r$,
\[
\begin{aligned}
|U_\beta(\tilde{\theta}\mathbf{1}_{A_k})(z)| &\le C_\beta r (r')^{-2-\beta} \|\tilde{\theta}\|_{L^1(A_k)}
\le C_\beta r (r')^{-2-\beta} \cdot r'\|\tilde{\theta}\|_{L^2(B_{2r'})} \\
&\le C_\beta r (r')^{-1-\beta} \cdot H_j (r')^{1+\beta} = C_\beta H_j r.
\end{aligned}
\]
Integrating this pointwise bound in $L^2(B_r)$ contributes $C_\beta H_j r^2$ per dyadic annulus.
\end{itemize}
Summing over the $O(1 + \log^+(1/r))$ annuli yields \eqref{eq:u_L2_Br}.

Now differentiate $M_j^o(t) = \int_{\mathbb{T}^2} (D k_\beta)(-z) P_j(t,z) \psi_j(t,z)\,dz$ in $t$.
\begin{enumerate}
\item The derivative of the cutoff $\psi_j$ is supported on $r_j/2 \le |z| \le r_j$ with $|\partial_t \psi_j| \le C|\dot{r}_j|/r_j \le C H_{j-1}$ (zero for $j = 1$). Using $|D k_\beta(z)| \le C_\beta |z|^{-2-\beta}$ and \eqref{eq:Pj_L2_Br}, its contribution is at most
\[
C_\beta H_{j-1} r_j^{-2-\beta} \cdot r_j \|P_j\|_{L^2(B_{r_j})} \le C_\beta H_{j-1} r_j^{-1-\beta} \cdot H_j r_j^{1+\beta} = C_\beta H_{j-1} H_j \le C_\beta H_j^2.
\]
\item For the main term, substitute $\partial_t P_j = -\nabla \cdot (u P_j)$ and integrate by parts. The gradient of the test kernel $(D k_\beta)(-z)\psi_j(t,z)$ vanishes on $B_{r_j/2}$ and has magnitude at most $C_\beta r^{-3-\beta}$ on a dyadic annulus of radius $r \gtrsim r_j$. By Cauchy--Schwarz, \eqref{eq:Pj_L2_Br}, and \eqref{eq:u_L2_Br}, this annulus contributes at most
\[
C_\beta r^{-3-\beta} \|u\|_{L^2(B_{2r})} \|P_j\|_{L^2(B_{2r})}
\le C_\beta r^{-3-\beta} \cdot H_j r^2\big(1+\log^+(1/r)\big) \cdot H_j r^{1+\beta}
= C_\beta H_j^2\big(1+\log^+(1/r)\big),
\]
where the powers of $r$ cancel identically: $(-3-\beta) + 2 + (1+\beta) = 0$.
\end{enumerate}
Summing over $O(1 + |\log r_j|)$ dyadic annuli establishes \eqref{eq:Mdot_bound}.
\end{proof}

We now complete the proof of \eqref{eq:ind_claim} by induction on $j$. By Lemmas~\ref{lem:length} and~\ref{lem:Mdot}, once the mass bound holds up to $j-1$, the Lipschitz constant of $M_j^o - \hat{M}_j$ on $I_j$ is at most $C_\beta H_j^2 (1 + |\log r_j|)^2 \le C_\beta H_j^2 L_j^2 < H_j^2 L_j^4$, strictly inside \eqref{eq:Rj_bounds}. Thus the first two inequalities in \eqref{eq:ind_claim} automatically imply $M_j = M_j^o$.

For $j = 1$, Remark~\ref{rem:first_compare} gives $\|q_1 - W_1\|_{L^2(\mathbb{T}^2)}^2 \le e^{-\mathsf{M}_1/8}$. Since $W_1 = 1$ on $B_{r_1}$ and $|D k_\beta(z)\psi_1(z)|$ is uniformly bounded on $\mathbb{T}^2$, both $m_1 \le C e^{-\mathsf{M}_1/16} \le e^{-\mathsf{M}_1/30}$ and $|M_1^o - \hat{M}_1| \le C e^{-\mathsf{M}_1/16} < \rho_1/2$ follow at once.

Suppose now that \eqref{eq:ind_claim} holds for all $i < j$ ($j \ge 2$). We first verify that $V_0^o$ in \eqref{eq:V0_V1} already satisfies the first bound in \eqref{eq:V_bounds}, so that $V_0 = V_0^o$. In the notation of Section~\ref{sec:comparison}, take
\[
P = P_{j-1}, \qquad q = q_j, \qquad a\epsilon = \sum_{i>j} a_i, \qquad v = \frac{v_j^+}{a\epsilon}, \qquad \psi = \psi_{j-1}, \qquad r_* = r_{j-1}.
\]
Note that since $L_{j-1} = L^{4/5}$, we have $(\log L_{j-1})^2 = \frac{16}{25}(\log L)^2$, whence $\mathsf{M}_{j-1} = Q_{j-1}^{10000} = Q^{6400} \gg Q^{5000} = \sqrt{\mathsf{M}}$, and therefore $m_{j-1} \le e^{-\mathsf{M}_{j-1}/30} \le e^{-\sqrt{\mathsf{M}}}$. Moreover, by \eqref{eq:R0_bounds} and \eqref{eq:delta_sep}, $R_0^5 \delta \le \exp(0.3\sqrt{l})\delta \ll r_{j-1}$. At $t = 0$, every $q_i^0$ ($i < j$) equals $1$ on $\Omega_{2 R_0}(0)$ and every $q_i^0$ ($i > j$) is supported in $B_{\gamma w}$.

To verify the Taylor bound on $V := U_\beta(P_{j-1}\psi_{j-1})$, telescope its input as
\[
P_{j-1}\psi_{j-1} = \sum_{i < j} a_i(q_i - 1)\psi_i + \sum_{2 \le i < j} P_{i-1}(\psi_i - \psi_{i-1}).
\]
On $|z| \le r_{j-1}/4$, integrating \eqref{eq:k_decay} over $|z'| \ge r_i/2$ bounds the $D_z^n V$ ($n \ge 1$) contribution of the two sums respectively by
\[
C_\beta^{n+1} n!\,a_i \int_{r_i/2}^{2\pi} \rho^{-1-\beta-n}\rho\,d\rho \le C_\beta^{n+1} n!\,\frac{a_i}{r_i^{\beta+n-1}}
\qquad \text{and} \qquad
C_\beta^{n+1} n!\,\frac{m_{i-1}}{r_i^{1+\beta+n}}.
\]
Since $a_i / r_i^\beta \le C_{\beta,\gamma} H_i$ and $m_{i-1}/r_i^{2+\beta} \ll 1$, summing over $i < j$ gives, for every $n \ge 2$,
\begin{equation}\label{eq:V_taylor}
\delta^{n-1} |D_z^n V(z)| \le C_\beta^{n+1} n!\,Q^{100} \left(\frac{\delta}{r_{j-1}}\right)^{n-1} \qquad (|z| \le r_{j-1}/4).
\end{equation}
Since $V(0) = 0$ and $D V(0) = M_{j-1}^o = M_{j-1}$, taking $n = 2$ in \eqref{eq:V_taylor} verifies the Taylor hypothesis \eqref{eq:taylor_hyp} of Section~\ref{sec:comparison} because $Q^{100} R_0^5 \delta / r_{j-1} \ll 1$. On $|X|, |Y| \le 2 R_b$, dividing the Taylor remainder by $\delta$ satisfies the first inequality in \eqref{eq:V_bounds} with ample room (using \eqref{eq:V_taylor} at $n = 2$ multiplied by $C R_b^2$ and $C R_b$ for orders $0$ and $1$, and directly for $n \ge 2$). Replacing $V = U_\beta(P_{j-1}\psi_{j-1})$ by $U_\beta(P_{j-1}\mathbf{1}_{\Omega_{D_*}^c})$ changes the input only on a set at distance $\ge c \delta D_*$ from $|X|, |Y| \le 2 R_b$ with $L^1$ mass at most $m_{j-1}$; by \eqref{eq:k_decay}, at rescaled order $n$ after dividing by $\delta$, this costs at most
\[
C_\beta^{n+1} n!\,m_{j-1} \delta^{n-1} (\delta D_*)^{-1-\beta-n}
= C_\beta^{n+1} n!\,m_{j-1} \delta^{-2-\beta} D_*^{-1-\beta-n}
\ll D^{-\frac{9}{10}\beta} C^{n+1} (n!)^2 d^{-n},
\]
simultaneously for all $n \ge 0$ (since $m_{j-1} \le e^{-Q^{6400}/30}$ crushes $\delta^{-2-\beta} \le e^{C l}$ and $D_* > d$).

Lemma~\ref{lem:far_vel} now applies. Multiplying its estimate \eqref{eq:far_vel_est} by $a/\delta$ converts the prefactor $\delta^{1-\beta}$ into $\nu = a/\delta^\beta \le H \le Q^3$, and using \eqref{eq:R0_bounds}--\eqref{eq:hierarchy} we obtain
\[
H\left(\frac{\mathsf{M}^{m_\beta}}{d^\beta} + \frac{R_b + d}{D_*^{\beta/2}} + e^{-\mathsf{M}}\right)
\le Q^3\left(\frac{(100\mathsf{M})^{m_\beta+\beta}}{D^\beta} + \frac{2 D Q^{1000}}{D^{50}} + e^{-\mathsf{M}}\right)
= o\!\left(D^{-\frac{9}{10}\beta}\right).
\]
Therefore $V_0^o$ satisfies \eqref{eq:V_bounds}, so $V_0 = V_0^o$. By the scaling of $K_{\beta,\delta d}$, the transport operator in \eqref{eq:W_res} coincides in physical variables with $\partial_t + u^\sharp \cdot \nabla_z$ from Section~\ref{sec:comparison}. Lemmas~\ref{lem:old_mass} and~\ref{lem:compare} therefore yield
\[
\int_{\Omega_{D_*}} |P_{j-1}|\,dz \le e^{-\mathsf{M}^2}, \qquad \int_{\Omega_D} |q_j - W|^2\,dz \le e^{-\mathsf{M}/8}.
\]
Since $W = 1$ on $B_{r_j} \subset \Omega_D$, the triangle inequality and Cauchy--Schwarz give
\[
m_j = \int_{B_{r_j}} |P_{j-1} + a_j(q_j - 1)|\,dz \le e^{-\mathsf{M}^2} + C a_j r_j e^{-\mathsf{M}/16} \le e^{-\mathsf{M}/30}.
\]

Finally, we bound $|M_j^o - \hat{M}_j|$. Splitting $P_j \psi_j = P_{j-1}\psi_{j-1} + P_{j-1}(\psi_j - \psi_{j-1}) + a_j(q_j - 1)\psi_j$ and writing $U_\beta = (U_\beta - K_{\beta,\delta d}) + K_{\beta,\delta d}$ on the third term gives:
\begin{itemize}
\item $|D U_\beta(P_{j-1}(\psi_j - \psi_{j-1}))(0)| \le C_\beta m_{j-1} r_j^{-2-\beta}$ (by \eqref{eq:k_decay} at $n = 1$, since $\psi_j - \psi_{j-1}$ is supported outside $B_{r_j/2}$ inside $B_{r_{j-1}}$).
\item For the far part of $a_j(q_j - 1)\psi_j$, Lemma~\ref{lem:far_vel} at $n = 1$ multiplied by $a_j/\delta_j$ bounds $|D(a_j(U_\beta - K_{\beta,\delta d})q_j)(0)| \le D^{-\frac{9}{10}\beta}$, and inserting $\psi_j$ omits only $B_{r_j}$, where $k_\beta - k_{\beta,\delta d}$ coincides with the smooth periodic remainder $k_\beta - K_\beta$ (whose derivative is uniformly bounded), costing at most $C_\beta a_j r_j^2$.
\item For the near part, since $W - 1$ vanishes on $B_{r_j}$, subtracting $\nu_j O_j A_j O_j^t = D(a_j K_{\beta,\delta d}(W-1)\psi_j)(0)$ leaves $D(a_j K_{\beta,\delta d}((q_j - W)\psi_j))(0)$. By \eqref{eq:k_decay} at $n = 1$,
\[
\|(D k_{\beta,\delta d})\psi_j\|_{L^2(\mathbb{R}^2)} \le C_\beta \left(\int_{|z| \ge \gamma\delta/2} |z|^{-4-2\beta}\,dz\right)^{1/2} \le C_{\beta,\gamma} \delta^{-1-\beta},
\]
and the support of $k_{\beta,\delta d}$ lies inside $\Omega_D$. By Cauchy--Schwarz, this error is at most $C_{\beta,\gamma} a_j \delta^{-1-\beta} e^{-\mathsf{M}/16} = C_{\beta,\gamma} \nu \delta^{-1} e^{-\mathsf{M}/16}$.
\end{itemize}
Combining all three bounds gives
\[
|M_j^o - \hat{M}_j| \le C_{\beta,\gamma}\left(\frac{m_{j-1}}{r_j^{2+\beta}} + \nu \delta^{-1} e^{-\mathsf{M}/16} + D^{-\frac{9}{10}\beta} + a_j r_j^2\right) < \frac{\rho_j}{2}.
\]
This completes the induction for \eqref{eq:ind_claim}.

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:proof_main}

At time $t = T$, Lemma~\ref{lem:length} and \eqref{eq:ind_claim} imply
\[
|M_j^o(T)| = |M_j(T)| \ge c H_j \to +\infty \qquad \text{as } j \to \infty.
\]
On the other hand, the partial sums $P_j(0,\cdot) = \sum_{i=1}^j a_i(q_i^0 - 1)$ are uniformly bounded in $C^2(\mathbb{T}^2)$ by Section~\ref{sec:compact_set}. Under the contradiction hypothesis that the solution $\theta$ is smooth on $[0,T]$, every $P_j(t,\cdot)$ is transported by the same smooth diffeomorphic flow map of $u$, whence
\[
\sup_{j \ge 1} \|P_j(T,\cdot)\|_{C^2(\mathbb{T}^2)} < \infty.
\]
Moreover, $P_j(T,0) = 0$ and $\nabla P_j(T,0) = 0$ by evenness and flatness at $0$, so $|P_j(T,z)| \le C' |z|^2$ uniformly in $j$ and $z \in \mathbb{T}^2$. By \eqref{eq:k_decay} at $n = 1$,
\[
|M_j^o(T)| = \left|\int_{\mathbb{T}^2} (D k_\beta)(-z) P_j(T,z)\psi_j(T,z)\,dz\right|
\le C_\beta' \int_{\mathbb{T}^2} |z|^{-2-\beta} |z|^2\,dz
= C_\beta' \int_{\mathbb{T}^2} |z|^{-\beta}\,dz < \infty
\]
uniformly in $j$ (since $\beta < 1 < 2$). This contradiction proves that at least one initial datum $\theta_0$ in \eqref{eq:theta0_sum} has finite maximal smooth existence time $T_* \le T$.

Finally, replacing $\theta_0$ by $\theta_0 - (2\pi)^{-2}\int_{\mathbb{T}^2}\theta_0(y)\,dy$ produces a zero-mean initial datum. Because $U_\beta$ annihilates constants, the velocity $u$ and maximal existence time $T_*$ are unchanged, while the shifted datum retains evenness, strict global maximum at the origin, and $\partial^\alpha\theta_0(0) = 0$ for all $|\alpha| > 0$. By Lemma~\ref{lem:lwp}, \eqref{eq:bkm} holds. This completes the proof of Theorem~\ref{thm:main}, modulo Propositions~\ref{prop:strip} and~\ref{prop:first_strip} (proved in Sections~\ref{sec:graphs}--\ref{sec:return}). \qed

\section{Level-Set Graph Formulation and Kernel Estimates}
\label{sec:graphs}

Fix $\beta \in (0,1)$ throughout. All implicit constants $c, C, C_m$ may depend on $\beta$ (and on the stated Sobolev or derivative order $m$), but never on the strip index $j$, the large parameter $L$, the period $N$, or the cutoff length $d$, unless explicitly noted.

\subsection{The graph equation and its linearization}
\label{subsec:graph-eq}

Let $b$ be a smooth even real-valued function of $y$, and define
\begin{equation}
\label{eq:profile-weights}
p := -b', \qquad \varphi := \sqrt{|p|}, \qquad j(y) := \operatorname{sgn}(y).
\end{equation}
We use two choices of $b$: on the strip $y \in \mathbb{R}$, $b$ is a compactly supported bump function; on the square torus $y \in \mathbb{T} = \mathbb{R}/(2\pi\mathbb{Z})$, we identify $\mathbb{T}$ with $(-\pi,\pi]$. In both settings, $\operatorname{supp} p = E := E_+ \cup E_-$, where $E_+ \subset (0,\infty)$ (respectively $E_+ \subset (0,\pi)$) is a compact interval at positive distance from $0$ (and from $\pi\mathbb{Z}$ on $\mathbb{T}$), $E_- = -E_+$, $p > 0$ on $\operatorname{int}(E_+)$, $p = j\varphi^2$, and $\varphi \in C^\infty(\mathbb{R})$ is flat at all endpoints of $E$.

For a real function $Z(x,y)$ on $y \in E$ with small $C^1$ norm, define the scalar $\theta_Z$ implicitly by
\begin{equation}
\label{eq:theta-Z}
\theta_Z\big(x, y + Z(x,y)\big) = b(y) \qquad (y \in E),
\end{equation}
extended by the corresponding constant values across the complementary gaps of $E$. Whenever $Z(-x,-y) = -Z(x,y)$, $\theta_Z$ is centrally even. To estimate Sobolev and $C^m$ norms up to a fixed finite order $m$, we extend $Z$ across $\partial E$ via a fixed bounded linear extension operator in $C^i$ and $H^i$ ($0 \le i \le m+2$) commuting with horizontal translations and reflection and vanishing outside a fixed neighborhood of $E$ (e.g., Seeley's reflection formula $\sum_{r=1}^{m+3} c_r Z(x, y_0 + r(y_0 - y))$ near each endpoint $y_0 \in \partial E$, multiplied by a fixed smooth cutoff). The scalar $\theta_Z$ is independent of the choice of extension, and by flatness of $\varphi$ at $\partial E$, zero extension of $pF$ or $\varphi F$ preserves $H^m(E)$ boundedly for every $m \ge 0$.

In the rescaled variables $(s,x,Y)$ of Section~\ref{sec:one_strip} (with $x = \lambda X$, $\partial_X = \lambda \partial_x$, and spatial gradient $(\lambda \partial_x, \partial_Y)$ in units of strip width $\delta$), we take $x \in \mathbb{R}/(2\pi N \mathbb{Z})$ with $N \in \mathbb{Z}_{\ge 1}$ ($N = 1$ for the short-period wave, and $N \gg 1$ on the long cylinder; on the square torus, $\lambda = N = 1$). All Sobolev norms on the cylinder use unnormalized Lebesgue measure $dx\,dy$.

Let $\mathcal{V}(Z)$ denote the velocity produced by $\theta_Z$ via the gSQG Biot--Savart law $u = J\nabla (-\Delta)^{-1+\beta/2}\theta_Z$ ($J(z_1,z_2) = (-z_2,z_1)$), evaluated along the graph $(x, y + Z(x,y))$, using either the full potential kernel $G_\beta(z) = c_{2,\beta}|z|^{-\beta}$ (lifted to $\mathbb{R}^2$ on the cylinder, or its periodic counterpart on $\mathbb{T}^2$) or the horizontally and vertically localized cutoff kernel $G_{\beta,d}^{\mathrm{cut}}(z) = \varrho(z_1/d)\varrho(z_2/d) G_\beta(z)$. On the cylinder, the full potential operator has Fourier multiplier
\begin{equation}
\label{eq:cyl-multiplier}
\big((\lambda k)^2 + \xi^2\big)^{-1+\beta/2}, \qquad k \in N^{-1}\mathbb{Z},\ \xi \in \mathbb{R},
\end{equation}
where for $k = 0$ we always act on derivatives or mean-zero inputs (equivalently, we evaluate the velocity via the lifted planar kernel $K_\beta = J\nabla G_\beta$). Adding the linear background shear $(\widehat{B} Y, 0)$ and a prescribed exterior velocity field $\Phi(x,Y)$ evaluated on the graph, we write the total velocity on the graph as
\[
(A_Z, C_Z)(x,y) := \mathcal{V}(Z)(x,y) + \big(\widehat{B}(y + Z(x,y)),\, 0\big) + \Phi\big(x, y + Z(x,y)\big).
\]
Differentiating \eqref{eq:theta-Z} yields
\[
(\partial_s \theta_Z, \partial_x \theta_Z, \partial_Y \theta_Z)(x, y + Z) = \frac{p(y)}{1 + Z_y}(Z_s, Z_x, -1),
\]
so the level sets evolve with the flow if and only if
\begin{equation}
\label{eq:graph-evol}
Z_s = \mathcal{F}(Z) := C_Z - \lambda A_Z Z_x.
\end{equation}
An error $F = Z_s - \mathcal{F}(Z)$ corresponds to a scalar residual $p F / (1 + Z_y)$ evaluated on the graph, and the transport equation holds identically on the constant gaps (including $\partial E$ by flatness).

For any label function $q$ supported on $E$, define the graph potential operator
\begin{equation}
\label{eq:TZ-def}
(T_Z q)(x,y) := \iint \widetilde{G}\left(\frac{x-x'}{\lambda},\, y - y' + Z(x,y) - Z(x',y');\, \frac{x'}{\lambda}\right) q(x',y')\,\frac{dx'}{\lambda}\,dy',
\end{equation}
where $\widetilde{G}(z_1, z_2; X')$ equals $G_\beta^{\mathrm{per}}(z_1,z_2)$ on $\mathbb{T}^2$, $G_{\beta,d}^{\mathrm{cut}}(z_1,z_2)$ for the cutoff kernel, and the renormalized planar kernel $G_\beta^{\mathrm{ren}}(z_1,z_2; X') := G_\beta(z_1,z_2) - G_\beta(X',0)\mathbf{1}_{|X'|\ge 1}$ for the full cylinder. Because $\beta \in (0,1)$, $|G_\beta^{\mathrm{ren}}(X-X', Y-Y'; X')| \le C_\beta(1 + |X| + |Y-Y'|)|X'|^{-(1+\beta)}$ for $|X'| \ge 2(1+|X|)$, so \eqref{eq:TZ-def} converges absolutely for every bounded $2\pi N$-periodic $q$ supported on $E$ and remains $2\pi N$-periodic in $x$ (indeed, shifting a symmetric cutoff $|X'| \le R$ by one horizontal period $P = 2\pi N/\lambda$ changes the subtracted term by $\int_{-R}^{-R+P} f(u)M(u)\,du - \int_R^{R+P} f(u)M(u)\,du$ with $f(u) = c_{2,\beta}|u|^{-\beta}\mathbf{1}_{|u|\ge 1}$ and $P$-periodic $M(u) = \int_E q(\lambda u, y')\,dy'$; since $\int_{-R}^{-R+P} M = \int_R^{R+P} M$, the leading $c_{2,\beta} R^{-\beta}\int_0^P M$ contributions cancel identically, leaving $O(P^2\|M\|_\infty R^{-1-\beta}) \to 0$ as $R \to \infty$). Moreover, the subtracted term $G_\beta(X',0)\mathbf{1}_{|X'|\ge 1}$ is independent of $(x,y)$ and therefore drops out identically from $\partial_x T_Z q$, from $(T_Z - T_0)q$, and from $T_Z q$ whenever $\int_E q(x',y')\,dy' = 0$; on horizontal Fourier modes $k \neq 0$, $T_0$ agrees with the multiplier \eqref{eq:cyl-multiplier} modulo a spatially constant ($k = 0$) shift, which vanishes under $\partial_x$ and whenever $\int_E q(x',y')\,dy' = 0$.

On the full cylinder, the velocity $\mathcal{V}(Z)$ is defined directly by the absolutely convergent Biot--Savart integral
\begin{equation}
\label{eq:V-biot}
\mathcal{V}(Z)(x,y) = \iint K_\beta\big(X - X',\, y + Z(x,y) - Y'\big)\,\theta_Z(\lambda X', Y')\,dX'\,dY' \qquad (X = x/\lambda),
\end{equation}
where $K_\beta(z) = J\nabla G_\beta(z) \sim |z|^{-(1+\beta)}$ is both locally integrable near $0$ and integrable along the horizontal strip $|z_2| \le 6$ at infinity (and identically with $K_{\beta,d}$ or $k_\beta$). Integrating by parts vertically (using $-\partial_Y \theta_Z = p/(1+Z_y)$, Jacobian $1 + Z_y$, and $\int_E p(y')\,dy' = 0$) yields $\mathcal{V}_1(Z) = T_Z p$ unconditionally, while for the vertical component, differentiating the renormalized streamfunction $P_Z$ below and integrating by parts horizontally gives
\begin{equation}
\label{eq:V-formula}
\mathcal{V}_1(Z) = T_Z p, \qquad \mathcal{V}_2(Z) = \lambda T_Z(p Z_x) + C(Z),
\end{equation}
where $C(Z) := \lim_{R\to\infty}\int_{-R}^R G_\beta(X',0)\mathbf{1}_{|X'|\ge 1}\frac{d}{dX'}\!\big(\int_E p(y') Z(\lambda X', y')\,dy'\big)\,dX'$ on the full cylinder (and $C(Z) \equiv 0$ on $\mathbb{T}^2$ or for the cutoff kernel). In particular, whenever $Z$ is centrally odd ($Z(-x,-y) = -Z(x,y)$), $\int_E p(y') Z(\lambda X', y')\,dy'$ is even in $X'$, so its $X'$-derivative is odd and $C(Z) = 0$ identically; all constructed graphs in this paper are centrally odd.

\begin{lemma}[Linearization of the graph equation]
\label{lem:lin_graph}
The Fr\'echet derivative of $\mathcal{F}$ at a smooth small graph $Z$ is
\begin{equation}
\label{eq:F-prime}
\mathcal{F}'(Z) f = \lambda \partial_x\big(-A_Z f + T_Z(pf)\big) + (\lambda \partial_x \Phi_1 + \partial_Y \Phi_2)(x, y + Z) f.
\end{equation}
In particular, for the full velocity operator with $\Phi = 0$ and $\widehat{B} = B$, the linearization at $Z = 0$ is
\begin{equation}
\label{eq:L-lambda-B}
L_{\lambda,B} f := \lambda \partial_x\big(-U_B f + T_0(pf)\big), \qquad U_B(y) := U(y) + B y, \qquad U := |D_y|^{-2+\beta} p.
\end{equation}
\end{lemma}

\begin{proof}
Let $P_Z(X,Y) := \iint \widetilde{G}(X-X', Y-Y'; X')\,\theta_Z(\lambda X',Y')\,dX'\,dY'$ be the (renormalized) streamfunction of $\theta_Z$ in $(X,Y) = (x/\lambda, Y)$, which converges absolutely, is $2\pi N$-periodic in $x$, and satisfies $J\nabla P_Z = \mathcal{V}(Z)$ since the subtracted term in $G_\beta^{\mathrm{ren}}$ is independent of $(X,Y)$. Hence $\mathcal{V}(Z) = (-\partial_Y P_Z, \partial_X P_Z)(x/\lambda, y + Z)$, and the self-induced contribution to $\mathcal{F}(Z)$ is
\[
\partial_X P_Z(x/\lambda, y + Z) + \lambda Z_x \partial_Y P_Z(x/\lambda, y + Z) = \lambda \partial_x\big[P_Z(x/\lambda, y + Z)\big].
\]
Varying $Z$ by $f$ affects $P_Z(x/\lambda, y+Z)$ in two ways: varying the evaluation point produces $f\,\partial_Y P_Z(x/\lambda, y+Z) = -\mathcal{V}_1(Z) f$, while varying $\theta_Z$ at a fixed spatial point $(X,Y)$ gives $\delta \theta_Z(x/\lambda, y+Z) = p(y) f(x,y) / (1 + Z_y)$, whose Jacobian $1 + Z_y$ cancels in the integral for $\delta P_Z$, yielding $T_Z(pf)$. Applying $\lambda\partial_x$ gives the self-induced terms. Varying the shear $(\widehat{B}(y+Z),0)$ and exterior field $\Phi(x, y+Z)$ in $C_Z - \lambda A_Z Z_x$ by the product rule yields $-\lambda \partial_x\big((\widehat{B}(y+Z) + \Phi_1(x,y+Z))f\big) + (\lambda\partial_x\Phi_1 + \partial_Y\Phi_2)(x,y+Z)f$. Finally, at $Z = 0$ the horizontal velocity is $U(y) = -\partial_y (-\partial_y^2)^{-1+\beta/2} b(y) = |D_y|^{-2+\beta} p(y)$.
\end{proof}

Multiplying \eqref{eq:F-prime} by the fixed weight $j\varphi$ yields a closed equation for $v := j\varphi f$, since $pf = \varphi v$; the nonlocal term becomes $\lambda j\varphi \partial_x T_Z(\varphi v)$, with no division by $\varphi$ needed near $\partial E$.

\subsection{Multilinear and kernel bounds for $0 < \beta < 1$}
\label{subsec:kernel-bounds}

We first record the exact $1\mathrm{D}$ kernel expansion of $G_\kappa^{(\beta)} := (\kappa^2 - \partial_y^2)^{-1+\beta/2}$, which governs both the flat potential $\partial_x T_0$ and the spectral analysis of Section~\ref{sec:spectral}.

\begin{lemma}[1D reduced kernel for $0 < \beta < 1$]
\label{lem:1d-kernel}
For every $\beta \in (0,1)$ and $\kappa > 0$, the integral kernel of $G_\kappa^{(\beta)} = (\kappa^2 - \partial_y^2)^{-1+\beta/2}$ on $\mathbb{R}$ is
\begin{equation}
\label{eq:G-heat}
G_\kappa^{(\beta)}(v) = \frac{1}{\Gamma(1-\beta/2)\sqrt{4\pi}} \int_0^\infty t^{-\frac{1+\beta}{2}} e^{-\kappa^2 t - \frac{v^2}{4t}}\,dt > 0 \qquad (\forall\, v \in \mathbb{R}).
\end{equation}
It satisfies $\|G_\kappa^{(\beta)}\|_{L^2(\mathbb{R})\to L^2(\mathbb{R})} = \kappa^{\beta - 2}$, and on any compact vertical set $E \subset [-3,3]$,
\begin{equation}
\label{eq:kG-strip}
\|\kappa G_\kappa^{(\beta)}\|_{L^2(E)\to L^2(E)} \le C_\beta \min(\kappa^\beta, \kappa^{\beta-1}) \le C_\beta \qquad (\forall\,\kappa > 0),
\end{equation}
\begin{equation}
\label{eq:dy-kG}
\begin{gathered}
\|\partial_y^i \kappa G_\kappa^{(\beta)} q\|_{L^2(\mathbb{R})} \le \kappa^\beta \|\partial_y^{i-1} q\|_{L^2(\mathbb{R})} \\
(\forall\, i \ge 1,\ \kappa > 0,\text{ and } q \in H^{i-1}(E) \text{ whose zero extension lies in } H^{i-1}(\mathbb{R})).
\end{gathered}
\end{equation}
Moreover, for $0 < \kappa |v| \le 3$,
\begin{equation}
\label{eq:G-expansion}
G_\kappa^{(\beta)}(v) = C_{0,\beta}\kappa^{\beta-1} - c_{1,\beta}|v|^{1-\beta} + R_\beta(\kappa,v),
\end{equation}
where
\begin{equation}
\label{eq:C0-c1}
C_{0,\beta} := \frac{\Gamma\big(\frac{1-\beta}{2}\big)}{2\sqrt{\pi}\,\Gamma\big(1-\frac{\beta}{2}\big)} > 0, \qquad c_{1,\beta} := \frac{1}{2\,\Gamma(2-\beta)\cos\big(\frac{\pi\beta}{2}\big)} = \frac{2^{\beta-1}\Gamma\big(\frac{1+\beta}{2}\big)}{(1-\beta)\sqrt{\pi}\,\Gamma\big(1-\frac{\beta}{2}\big)} > 0,
\end{equation}
and the remainder satisfies $R_\beta(\kappa,v) > 0$ together with
\begin{equation}
\label{eq:R-bound}
0 < R_\beta(\kappa,v) + |\kappa \partial_\kappa R_\beta(\kappa,v)| \le C_\beta \kappa^{1+\beta} v^2 \qquad (0 < \kappa|v| \le 3).
\end{equation}
\end{lemma}

\begin{proof}
Using the Gamma identity $(\kappa^2 + \xi^2)^{-(1-\beta/2)} = \Gamma(1-\beta/2)^{-1}\int_0^\infty t^{-\beta/2} e^{-(\kappa^2+\xi^2)t}\,dt$ and taking the inverse Fourier transform in $\xi$ gives \eqref{eq:G-heat} by Fubini's theorem (the integrand is absolutely integrable in $(t,\xi)$ because $\beta < 1$). Plancherel immediately yields $\|G_\kappa^{(\beta)}\|_{2\to 2} = \kappa^{\beta-2}$. For \eqref{eq:kG-strip}, when $\kappa \ge 1$ we have $\|\kappa G_\kappa^{(\beta)}\|_{2\to 2} = \kappa^{\beta-1}$; when $0 < \kappa < 1$, $0 < G_\kappa^{(\beta)}(v) \le G_\kappa^{(\beta)}(0) = C_{0,\beta}\kappa^{\beta-1}$, so Schur's test on $E \times E$ gives $\|\kappa G_\kappa^{(\beta)}\|_{L^2(E)\to L^2(E)} \le |E| C_{0,\beta} \kappa^\beta$. For \eqref{eq:dy-kG}, the Fourier multiplier of $\partial_y \kappa G_\kappa^{(\beta)}$ satisfies
\[
\sup_{\xi\in\mathbb{R}} \frac{\kappa |\xi|}{(\kappa^2+\xi^2)^{1-\beta/2}} = \kappa^\beta \sup_{u\in\mathbb{R}} \frac{|u|}{(1+u^2)^{1-\beta/2}} \le \kappa^\beta.
\]

Evaluating \eqref{eq:G-heat} at $v = 0$ with $s = \kappa^2 t$ gives $G_\kappa^{(\beta)}(0) = C_{0,\beta}\kappa^{\beta-1}$. Next write
\[
G_\kappa^{(\beta)}(0) - G_\kappa^{(\beta)}(v) = \frac{1}{\Gamma(1-\beta/2)\sqrt{4\pi}} \int_0^\infty t^{-\frac{1+\beta}{2}} e^{-\kappa^2 t}\big(1 - e^{-v^2/(4t)}\big)\,dt.
\]
Setting $\kappa = 0$ and substituting $u = v^2/(4t)$ yields
\[
\int_0^\infty t^{-\frac{1+\beta}{2}}\big(1 - e^{-v^2/(4t)}\big)\,dt = \left(\frac{|v|}{2}\right)^{1-\beta} \int_0^\infty u^{\frac{\beta-3}{2}}(1-e^{-u})\,du = \left(\frac{|v|}{2}\right)^{1-\beta} \frac{2}{1-\beta}\,\Gamma\!\left(\frac{1+\beta}{2}\right),
\]
where the last equality is integration by parts (both boundary terms vanish since $\beta \in (0,1)$). Dividing by $\Gamma(1-\beta/2)\sqrt{4\pi}$ gives the second expression for $c_{1,\beta}$ in \eqref{eq:C0-c1}; Legendre's duplication formula $\Gamma(1-\beta) = 2^{-\beta}\pi^{-1/2}\Gamma(\frac{1-\beta}{2})\Gamma(1-\frac{\beta}{2})$ and Euler's reflection formula $\Gamma(\frac{1+\beta}{2})\Gamma(\frac{1-\beta}{2}) = \pi/\cos(\frac{\pi\beta}{2})$ convert it to $\frac{1}{2\Gamma(2-\beta)\cos(\pi\beta/2)}$.

Hence \eqref{eq:G-expansion} holds with
\[
R_\beta(\kappa,v) = \frac{1}{\Gamma(1-\beta/2)\sqrt{4\pi}} \int_0^\infty t^{-\frac{1+\beta}{2}}(1 - e^{-\kappa^2 t})(1 - e^{-v^2/(4t)})\,dt > 0.
\]
For $0 < \kappa|v| \le 3$ (so $v^2/9 \le \kappa^{-2}$), split the integral at $t = v^2/9$ and $t = \kappa^{-2}$:
\begin{itemize}
\item on $(0, v^2/9]$: $1-e^{-\kappa^2 t} \le \kappa^2 t$ and $1-e^{-v^2/(4t)} \le 1$, giving $\le C_\beta \kappa^2 |v|^{3-\beta} \le 3 C_\beta \kappa^{1+\beta} v^2$;
\item on $(v^2/9, \kappa^{-2}]$: $1-e^{-\kappa^2 t} \le \kappa^2 t$ and $1-e^{-v^2/(4t)} \le v^2/(4t)$, giving $\le C_\beta \kappa^{1+\beta} v^2$;
\item on $(\kappa^{-2},\infty)$: $1-e^{-\kappa^2 t} \le 1$ and $1-e^{-v^2/(4t)} \le v^2/(4t)$, giving $\le C_\beta \kappa^{1+\beta} v^2$.
\end{itemize}
Applying $\kappa\partial_\kappa$ replaces $1-e^{-\kappa^2 t}$ by $2\kappa^2 t e^{-\kappa^2 t}$, which obeys the identical bounds $\le 2\kappa^2 t$ on $(0,\kappa^{-2}]$ and $\le 2e^{-1}$ on $(\kappa^{-2},\infty)$. This proves \eqref{eq:R-bound}.
\end{proof}

We now prove the multilinear bounds for $\mathcal{V}(Z)$ and $T_Z$. Because $0 < \beta < 1$, the differentiated kernels have singularity $|z|^{-(1+\beta)} \in L^1_{\mathrm{loc}}(\mathbb{R}^2)$, making the $L^2$ bounds follow directly by Young's inequality without Calderón--Zygmund cancellation.

For the next lemma, take $\lambda = 1$ in a horizontal variable of period $P$ bounded below by a fixed positive constant, and for the cutoff kernel assume $d$ is sufficiently large compared with the vertical extent of $E$. All constants are independent of $P$ and $d$.

\begin{lemma}[Multilinear and difference bounds]
\label{lem:kernel_est}
Let $m \ge 7$. For $Z$ sufficiently small in $C^{m+2}$ and $f$ small in $H^m$,
\begin{align}
\|\mathcal{V}(Z) - \mathcal{V}(0)\|_{C^{m+1}} &\le C_m \|Z\|_{C^{m+2}}, \label{eq:V-Cm}\\
\|\mathcal{V}(Z+f) - \mathcal{V}(Z)\|_{H^m} &\le C_m \|f\|_{H^m}, \label{eq:V-Hm}\\
\|\mathcal{V}(Z+f) - \mathcal{V}(Z) - \mathcal{V}'(Z)f\|_{H^m} &\le C_m \|f\|_{H^m}^2, \label{eq:V-quad}\\
\|\partial_x (T_Z - T_0) q\|_{H^m} &\le C_m \|Z\|_{C^{m+2}} \|q\|_{H^m}. \label{eq:TZ-diff}
\end{align}
In \eqref{eq:TZ-diff}, $q$ has zero extension in $H^m$; the same bound holds when restricted to derivatives of total order at most $m$ with at most $j$ vertical derivatives (for any $0 \le j \le m$), and in $H_x^i L_y^2$ ($0 \le i \le m$) with no boundary condition on $q$. Moreover, on the full cylinder space $L^2 = L^2((\mathbb{R}/P\mathbb{Z})\times E)$, $\|T_Z - T_0\|_{L^2\to L^2} \le C\|Z\|_{C^1}$ and $\|\partial_x T_0\|_{L^2\to L^2} \le C$.

Both $\mathcal{V}(Z)$ and $\partial_x T_Z q$ admit convergent expansions in homogeneous multilinear operators at $Z = 0$: at degree $n \ge 1$, the bounds hold with constants $C_m^{n+1}$ times the product of input norms ($C^{m+2}$ for smooth inputs, $H^m$ for the varying inputs in \eqref{eq:V-Hm}--\eqref{eq:V-quad}). Replacing the full kernel on the cylinder by $G_{\beta,d}^{\mathrm{cut}}$ changes every positive-degree term in $\mathcal{V}$ and $\partial_x T_Z$ (as well as the flat operator $\partial_x T_0$ on $H^m(E)$ for inputs with zero extension in $H^m$) by an operator with an extra factor $d^{-\beta}$, and changes $\mathcal{V}(0)$ by at most $C_m d^{-(1+\beta)}$ in $C^m$.
\end{lemma}

\begin{proof}
Write $a = (x,y)$, $z = (z_1,z_2)$, $\Delta_z f = f(a) - f(a-z)$, and recall $K_\beta = J\nabla G_\beta$. Since $G_\beta(z) = c_{2,\beta}(z_1^2 + z_2^2)^{-\beta/2}$ extends holomorphically to the complex polydisk of radius $|z|/4$ around $z \in \mathbb{R}^2 \setminus \{0\}$ with $|G_\beta| \le C_\beta |z|^{-\beta}$, Cauchy's estimates give
\begin{equation}
\label{eq:cauchy-kernel}
\frac{1}{n!} |\partial^\alpha G_\beta(z)| \le C_\beta^{n+1} |z|^{-\beta - |\alpha|} \qquad (|\alpha| \in \{n, n+1, n+2\}).
\end{equation}
To derive the multilinear expansion of $\mathcal{V}(Z) - \mathcal{V}(0)$ simultaneously for both components and all three kernels ($K_\beta$ on the cylinder, $K_{\beta,d}$, and $k_\beta$ on $\mathbb{T}^2$) without any symmetry restriction, shift the vertical variable $Y'' = Y' - Z(a)$ in \eqref{eq:V-biot} to write
\[
\mathcal{V}(Z)(a) - \mathcal{V}(0)(a) = \iint K_\beta(z_1, y - Y'')\big[\theta_Z(x - z_1, Y'' + Z(a)) - b(Y'')\big]\,dY''\,dz_1.
\]
For $\|Z\|_{C^1} < \frac{1}{8}$, define the orientation-preserving vertical homotopy $Y''(s, y') := y' - s\Delta_z Z$ ($s \in [0,1]$, where $\Delta_z Z := Z(a) - Z(x - z_1, y')$) and $\Theta_s(Y''(s,y')) := b(y')$, so that $\Theta_0 = b$ and $\Theta_1(Y'') = \theta_Z(x - z_1, Y'' + Z(a))$. Differentiating $\Theta_s(Y''(s,y')) = b(y')$ in $s$ and $y'$ gives $\partial_s \Theta_s(Y''(s,y'))\,\partial_{y'} Y''(s,y') = (\Delta_z Z)\,b'(y')$; integrating in $s \in [0,1]$, changing variables $Y'' = Y''(s,y')$, and setting $z_2 := y - y'$ yields the exact identity
\[
\mathcal{V}(Z)(a) - \mathcal{V}(0)(a) = \int_0^1 \iint K_\beta(z_1, z_2 + s\Delta_z Z)\,b'(y - z_2)\,\Delta_z Z\,dz\,ds.
\]
Since $|\Delta_z Z| \le \sqrt{2}\|Z\|_{C^1}|z| < |z|/4$ stays strictly inside the holomorphy polydisk around every $z \neq 0$, Taylor-expanding $K_\beta(z_1, z_2 + s\Delta_z Z)$ in $s\Delta_z Z$ and integrating $\int_0^1 s^{n-1}\,ds = \frac{1}{n}$ gives the polarized degree-$n$ ($n \ge 1$) homogeneous term of $\mathcal{V}$ as
\begin{equation}
\label{eq:V-multilin}
\frac{1}{n!} \int \partial_2^{n-1} K_\beta(z)\, b'(y - z_2) \prod_{i=1}^n \Delta_z f_i \, dz,
\end{equation}
valid unconditionally for arbitrary (not necessarily odd) perturbations $f_i$, without horizontal integration by parts or any renormalization constant. By \eqref{eq:cauchy-kernel}, the Taylor series converges absolutely for small $\|Z\|_{C^1}$.

In \eqref{eq:V-multilin}, the kernel $\frac{1}{n!}\partial_2^{n-1} K_\beta(z)$ is bounded by $C_\beta^{n+1}|z|^{-(n+\beta)}$. Differentiate in $a$ at fixed $z$.
\begin{itemize}
\item For \eqref{eq:V-Cm}, all inputs lie in $C^{m+2}$, so even after $m+1$ derivatives every factor $\Delta_z f_i$ supplies a factor $|z|$ on $|z| \le 1$, leaving $|z|^{-\beta} \in L^1(B_1)$. On $|z| \ge 1$, the vertical support of $b'(y-z_2)$ restricts $|z_2| \le 6$, and $|z|^{-(n+\beta)} \le (1+|z_1|)^{-(1+\beta)} \in L^1(\mathbb{R})$. Summing over $n \ge 1$ yields \eqref{eq:V-Cm}.
\item For \eqref{eq:V-Hm}--\eqref{eq:V-quad}, distribute at most $m$ derivatives across the factors and pick one $H^m$ input $f_{i_*}$ to estimate in $L^2$ (selecting the one carrying $> m-4$ derivatives if present; there is at most one since $2(m-3) > m$ for $m \ge 7$). Every other differentiated factor has at most $m-4$ derivatives, hence bounded $C^1$ norm by Sobolev embedding on rectangles of fixed size (uniformly in $P \ge c > 0$). Keep $\Delta_z f_{i_*}$ unexpanded and bound the remaining $n-1$ differences by $C|z|$ on $B_1$. The resulting kernel on $B_1$ is bounded by $C_m^{n+1} |z|^{-(1+\beta)} \in L^1(B_1)$ (since $1+\beta < 2$). On $|z| \ge 1$ with $|z_2| \le 6$, the horizontal tail is bounded by $C_m^{n+1}(1+|z_1|)^{-(1+\beta)} \in L^1(\mathbb{R})$. Applying Minkowski's inequality in $z$ directly proves \eqref{eq:V-Hm} and \eqref{eq:V-quad} with constants $C_m^{n+1}$, without requiring singular-integral cancellation. On the square torus $\mathbb{T}^2$, the smooth periodic remainder has the same bounds by summing \eqref{eq:cauchy-kernel} over nonzero lattice translates $m \in \mathbb{Z}^2 \setminus \{0\}$ (which converge absolutely in $2\mathrm{D}$ since $n+\beta \ge 2+\beta > 2$ for $n \ge 2$, and pairing $\pm m$ for $n=1$ gives $|K_\beta(z+2\pi m)+K_\beta(z-2\pi m)| \lesssim |z|\,|m|^{-(2+\beta)}$).
\end{itemize}
Density of smooth functions in $H^m$ identifies the summed multilinear expansion with $\mathcal{V}(Z)$ exactly as for any locally integrable Biot--Savart kernel.

For $T_Z - T_0$, the degree-$n$ kernel is $\frac{1}{n!}\partial_2^n G_\beta(z) \prod_{i=1}^n \Delta_z Z_i$, bounded by $C_\beta^{n+1}|z|^{-\beta}\prod \|Z_i\|_{C^1}$ on $B_1$ and $C_\beta^{n+1}(1+|z_1|)^{-(1+\beta)}$ on $|z|\ge 1, |z_2|\le 6$ (for $n=1$, $|\partial_2 G_\beta(z)| = \beta c_{2,\beta}|z_2|\,|z|^{-2-\beta} \le C_\beta (1+|z_1|)^{-2-\beta}$), proving $\|T_Z - T_0\|_{L^2\to L^2} \le C\|Z\|_{C^1}$. For $\partial_x (T_Z - T_0) q$, take the first $\partial_x$ holding $a - z$ fixed, which differentiates either $G_\beta$ (giving $\frac{1}{n!}\partial_1\partial_2^n G_\beta(z)$, bounded by $C_\beta^{n+1}|z|^{-(n+1+\beta)}$) or one $Z_i(a)$ (leaving $\frac{1}{n!}\partial_2^n G_\beta(z)$ times $n-1$ factors of $\Delta_z Z_j$). On $B_1$, the remaining differences supply $|z|^n$ in the first case and $|z|^{n-1}$ in the second, leaving $|z|^{-(1+\beta)} \in L^1(B_1)$ in both cases; on $|z| \ge 1, |z_2| \le 6$, the tail is $(1+|z_1|)^{-(2+\beta)} \in L^1(\mathbb{R})$ in both cases. Higher derivatives at fixed $z$ place no more vertical derivatives on $q$ than on the output, proving \eqref{eq:TZ-diff} and its anisotropic variants. The flat bound $\|\partial_x T_0\|_{L^2\to L^2} \le C$ follows immediately from \eqref{eq:kG-strip} by Plancherel in $x$.

Finally, replacing $G_\beta$ by $G_{\beta,d}^{\mathrm{cut}}$ leaves the kernel unchanged for $|z_1| \le d/2$ (since $|z_2| \le 6 < d/2$ on the strip). On $|z_1| \ge d/2$, the discarded tail of $|\partial_2^{n-1} K_\beta|$ and $|\partial_1\partial_2^n G_\beta|$ (including terms where $\partial_{z_1}$ hits $\varrho(z_1/d)$, which contribute $d^{-1}|z_1|^{-(n+\beta-1)} \mathbf{1}_{d/2\le|z_1|\le d}$) has horizontal $L^1$ integral bounded by
\[
C_m^{n+1} \left(\int_{d/2}^\infty r^{-(1+\beta)}\,dr + \frac{1}{d}\int_{d/2}^d r^{-\beta}\,dr\right) \le C_m^{n+1} d^{-\beta}.
\]
For the flat velocity $\mathcal{V}_1(0) = T_0 p$, the kernel is $-\partial_2 G_\beta(z) = \beta c_{2,\beta} z_2 |z|^{-2-\beta}$, whose integral over $|z_1| \ge d/2, |z_2| \le 6$ is $O(d^{-(1+\beta)})$.
\end{proof}

\begin{remark}[Dependence on $\lambda$ and nonlinear remainder]
\label{rem:lambda-dependence}
For period $P < 1$, repeating the period on a unit rectangle costs a fixed power of $1 + P^{-1}$ per input in Sobolev embedding. Thus for $\lambda \in [c, Q^{3000/\beta}]$, Lemma~\ref{lem:kernel_est} holds with constants $Q^{C_m/\beta}$ in a ball of radius $Q^{-C_m/\beta}$. For $\lambda$ in a fixed compact subset of $(0,\infty)$, the multilinear coefficients are Lipschitz in $\lambda$ with uniform bounds (differentiating $\lambda^{-1} G_\beta(z_1/\lambda, z_2)$ in $\lambda$ preserves degree and integrability).

As in any translation-invariant multilinear expansion, if $Z$ consists solely of harmonics $k = \pm 1$, every term of first order in $Z$ inside $\mathcal{F}'(Z) - \mathcal{F}'(0)$ for the self-induced velocity shifts horizontal frequencies by exactly $\pm 1$. Finally, separating the real transport term at a smooth reference graph $Z$,
\begin{equation}
\label{eq:F-split}
\mathcal{F}(Z+f) - \mathcal{F}(Z) = \mathcal{F}'(Z) f - \lambda (A_{Z+f} - A_Z) f_x + \mathcal{Q}_Z(f),
\end{equation}
we have, for $\lambda$ in a compact subset of $(0,\infty)$, $Z$ small in $C^{m+2}$, and $|\widehat{B}| + \|\Phi\|_{C^{m+2}}$ bounded,
\begin{equation}
\label{eq:Q-bounds}
\|\lambda(A_{Z+f} - A_Z)\|_{H^m} \le C_m \|f\|_{H^m}, \qquad \|\mathcal{Q}_Z(f)\|_{H^m} \le C_m \|f\|_{H^m}^2,
\end{equation}
and for $m \ge 8$ the corresponding difference bounds $C_m\|f-g\|_{H^{m-1}}$ and $C_m(\|f\|_{H^m}+\|g\|_{H^m})\|f-g\|_{H^{m-1}}$ (using uniform norms of $Z$ independently of $N$).
\end{remark}

For a time weight $\omega(s) > 0$ on an interval $I$ and spatial norm $X$, we write $\|F\|_{\omega,X;I} := \operatorname{ess\,sup}_{s\in I} \|F(s)\|_X / \omega(s)$.

\section{Spectral Analysis of the Linearized Shear Flow}
\label{sec:spectral}

In this section we use the full velocity operator. We first treat the strip $y \in \mathbb{R}$, then the first shear on the square torus $\mathbb{T}^2$.

\subsection{The smooth strip profile and quadratic forms}
\label{subsec:strip-profile}

Choose $\phi \in C_c^\infty(\mathbb{R})$ supported in $[0,1]$, positive on $(0,1)$, with $\int_0^1 \phi = 1$ and $\sqrt{\phi} \in C_c^\infty(\mathbb{R})$. Fix a sufficiently small $\varepsilon_0 \in (0, 1/4)$ (chosen below depending only on $\beta$) and set
\begin{equation}
\label{eq:strip-b}
p(y) := \varepsilon_0^{-1} \phi\big((y-1)/\varepsilon_0\big) \quad (y > 0), \qquad p(-y) := -p(y), \qquad b(y) := \int_y^\infty p(z)\,dz.
\end{equation}
Then $b = 1$ on $[-1,1]$, $b = 0$ outside $[-1-\varepsilon_0, 1+\varepsilon_0]$, and $E_+ = [1, 1+\varepsilon_0]$. By Lemma~\ref{lem:1d-kernel}, the 1D potential kernel of $|D_y|^{-2+\beta}$ acting on odd functions of zero integral is $-c_{1,\beta}|y - z|^{1-\beta}$, so the background horizontal shear velocity $U = |D_y|^{-2+\beta} p$ is odd and given by
\begin{equation}
\label{eq:U-formula}
U(y) = c_{1,\beta} \int_{E_+} \big(|y + z|^{1-\beta} - |y - z|^{1-\beta}\big) p(z)\,dz.
\end{equation}
In particular,
\begin{equation}
\label{eq:U-props}
U'(0) = 2 c_{1,\beta}(1-\beta) \int_{E_+} z^{-\beta} p(z)\,dz > 0, \qquad U(y) = c_{1,\beta} 2^{1-\beta} + O(\varepsilon_0^{1-\beta}) \quad (y \in E_+).
\end{equation}
For $\varepsilon_0$ sufficiently small, $U_B(y) = U(y) + By$ has the exact sign of $p(y)$ on $\operatorname{int}(E)$ for every $B \ge 0$, with $|U_B(y)| \asymp 1 + B$ uniformly on $E$.

On horizontal Fourier mode $k > 0$, write $\kappa := \lambda k > 0$ (negative modes follow by complex conjugation, and mode $k = 0$ is stationary under $L_{\lambda,B}$). Define the bounded self-adjoint operator on $L^2(E)$:
\[
\mathcal{B} := |U_B| - \varphi G_\kappa^{(\beta)} \varphi,
\]
where functions on $E$ are extended by zero before applying $G_\kappa^{(\beta)}$ and restricted back to $E$. On mode $k$, the graph equation and the weighted equation for $v = j\varphi Z$ take the form
\begin{equation}
\label{eq:mode-eq}
Z_s = -i\kappa\big(U_B Z - G_\kappa^{(\beta)}(pZ)\big), \qquad v_s = -i\kappa j \mathcal{B} v.
\end{equation}
Decomposing $v = e + j f$ with $e, f \in L^2_{\mathrm{even}}(E)$, let
\[
D := \mathcal{B}|_{\mathrm{even}}, \qquad K := (j\mathcal{B} j)|_{\mathrm{even}}.
\]
Both $D$ and $K$ are bounded self-adjoint operators on $L^2_{\mathrm{even}}(E)$, and \eqref{eq:mode-eq} becomes
\begin{equation}
\label{eq:ef-sys}
e_s = -i\kappa K f, \qquad f_s = -i\kappa D e,
\end{equation}
which conserves the quadratic form $\langle e, D e \rangle + \langle f, K f \rangle$ for frozen $(\kappa, B)$.

Set
\begin{equation}
\label{eq:spectral-not}
\ell_\kappa := \max(1, \kappa^{\beta - 1}), \qquad b := 1 + B, \qquad \vartheta := \min(1, B + \kappa^{1+\beta}), \qquad u := \frac{\varphi}{\|\varphi\|_2}, \qquad \Pi := u \otimes u.
\end{equation}
Notice that $\|\varphi\|_2^2 = \int_E |p| = 2$.

\begin{lemma}[Power-law spectral gap on $u^\perp$ and neutral crossing]
\label{lem:spec_perp}
For $\varepsilon_0 > 0$ sufficiently small (depending only on $\beta$), the following bounds hold uniformly for all $\kappa > 0$ and $B \ge 0$:
\begin{align}
D/b &= \mathcal{A} - m_* \Pi, \qquad m_* := \frac{2 C_{0,\beta}}{b} \kappa^{\beta - 1} \mathbf{1}_{\kappa \le 1}, \qquad \|\mathcal{A}\| \le C, \qquad \mathcal{A}|_{u^\perp} \ge c\,\mathrm{Id}, \label{eq:D-struct}\\
c(\vartheta \Pi + \mathrm{Id} - \Pi) &\le K/b \le C(\vartheta \Pi + \mathrm{Id} - \Pi), \qquad \|(\mathrm{Id}-\Pi) K u\| \le C b \vartheta. \label{eq:K-struct}
\end{align}
The spectral bottom $\Delta(\kappa, B) := \inf \operatorname{spec}(D/b)$ is a simple isolated eigenvalue whenever it lies below a fixed positive constant $c_0 > 0$. For each $B \ge 0$, $\Delta(\cdot, B)$ vanishes at a unique $\kappa_c(B) > 0$ with $\partial_\kappa \Delta(\kappa_c(B), B) > 0$, and $\Delta(\kappa, B) < 0$ for all $0 < \kappa < \kappa_c(B)$.
\end{lemma}

\begin{proof}
First establish the lower bound on $u^\perp$ for both $D$ and $K$ (working first with real-valued $F$, then extending to complex functions by polarization). Take $F \in L^2_{\mathrm{even}}(E)$ with $F \perp u$. Then $\int_{E_+} \varphi F = 0$, so both $\varphi F$ (even) and $j\varphi F$ (odd) have zero integral on each of $E_+$ and $E_-$. By monotonicity of $(\kappa^2+\xi^2)^{-1+\beta/2}$ in $\kappa$, the quadratic forms of $\varphi G_\kappa^{(\beta)} \varphi$ and $j\varphi G_\kappa^{(\beta)} \varphi j$ on $F$ are bounded above by their limits as $\kappa \to 0^+$. By \eqref{eq:G-expansion}, for any $g \in \{\varphi F, j\varphi F\}$,
\[
\lim_{\kappa\to 0^+} \langle g, G_\kappa^{(\beta)} g \rangle = -c_{1,\beta} \iint_{E \times E} |y - y'|^{1-\beta} g(y) g(y')\,dy\,dy',
\]
because the divergent constant $C_{0,\beta}\kappa^{\beta-1}$ integrates to zero against $g$. Split $E \times E$ into same-sign pairs ($E_+\times E_+$ and $E_-\times E_-$) and opposite-sign pairs ($E_+\times E_-$ and $E_-\times E_+$):
\begin{itemize}
\item On $E_+ \times E_+$, $|y - y'|^{1-\beta} \le \varepsilon_0^{1-\beta}$.
\item On $E_+ \times E_-$, $|y - y'| = y + (-y') = 2 + O(\varepsilon_0)$, so $|y - y'|^{1-\beta} = 2^{1-\beta} + O(\varepsilon_0)$; since $\int_{E_+} g = \int_{E_-} g = 0$, the constant $2^{1-\beta}$ integrates to zero.
\end{itemize}
Using $\int_E \varphi^2 = 2$, Cauchy--Schwarz yields
\[
\big|\langle g, G_\kappa^{(\beta)} g \rangle\big| \le C_\beta \varepsilon_0^{1-\beta} \|F\|_2^2 \qquad (\forall\, F \in u^\perp,\ \kappa > 0).
\]
Meanwhile, by \eqref{eq:U-props}, $|U_B(y)| \ge \frac{1}{2} c_{1,\beta} 2^{1-\beta} + B \ge c_\beta b$ on $E$ for $\varepsilon_0$ small enough. Choosing $\varepsilon_0$ small enough that $C_\beta \varepsilon_0^{1-\beta} \le \frac{1}{2} c_\beta$ gives both $D|_{u^\perp} \ge c b\,\mathrm{Id}$ and $K|_{u^\perp} \ge c b\,\mathrm{Id}$ uniformly for all $\kappa > 0, B \ge 0$. We now fix $\varepsilon_0$ once and for all.

For $D$ on all of $L^2_{\mathrm{even}}(E)$: when $\kappa > 1$, $\|G_\kappa^{(\beta)}\|_{2\to 2} = \kappa^{\beta-2} \le 1$, so $m_* = 0$ and $\|D/b\| \le C$. When $0 < \kappa \le 1$, \eqref{eq:G-expansion}--\eqref{eq:R-bound} separate out the rank-one term $-C_{0,\beta}\kappa^{\beta-1}(\varphi \otimes \varphi) = -b m_* \Pi$, leaving a uniformly bounded operator $\mathcal{A} = D/b + m_*\Pi$ whose restriction to $u^\perp$ equals $(D/b)|_{u^\perp} \ge c\,\mathrm{Id}$. This proves \eqref{eq:D-struct}.

For $K$: since $j\varphi$ is odd, the constant $C_{0,\beta}\kappa^{\beta-1}$ cancels identically in $j\varphi G_\kappa^{(\beta)} \varphi j$. At $\kappa = B = 0$, $G_0^{(\beta)} p = U$ on odd functions (since $U = |D_y|^{-2+\beta} p$ and $p = j\varphi^2 = \sqrt{2}\,j\varphi u$), so $K u = 0$. For $0 < \kappa \le 1$, \eqref{eq:R-bound} shows that the operator norm of $K(\kappa, B) - K(0,0)$ is $O(B + \kappa^{1+\beta})$. Moreover, by Plancherel, since $\hat{p}(\xi) = -i M_b \xi + O(|\xi|^3)$ as $\xi \to 0$ with $M_b := \int_{\mathbb{R}} b(y)\,dy > 0$,
\begin{equation}
\label{eq:uKu-asympt}
\langle u, K u \rangle = B \langle u, |y| u \rangle + \frac{1}{2} \int_{\mathbb{R}} |\hat{p}(\xi)|^2 \left(|\xi|^{\beta-2} - (\xi^2+\kappa^2)^{-1+\beta/2}\right) \frac{d\xi}{2\pi}.
\end{equation}
Rescaling $\xi = \kappa \zeta$ in the integral gives, as $\kappa \to 0^+$,
\begin{equation}
\label{eq:uKu-exact}
\begin{split}
&\int_{\mathbb{R}} |\hat{p}(\xi)|^2 \left(|\xi|^{\beta-2} - (\xi^2+\kappa^2)^{-1+\beta/2}\right) \frac{d\xi}{2\pi} \\
&\qquad = \kappa^{1+\beta} \left(\frac{M_b^2}{\pi} \int_0^\infty \zeta^2 \Big(\zeta^{\beta-2} - (1+\zeta^2)^{-1+\beta/2}\Big)\,d\zeta + o(1)\right) \asymp \kappa^{1+\beta},
\end{split}
\end{equation}
because $\zeta^2(\zeta^{\beta-2} - (1+\zeta^2)^{-1+\beta/2}) \sim (1-\frac{\beta}{2})\zeta^{\beta-2}$ as $\zeta \to \infty$, which is strictly integrable on $[1,\infty)$ for $\beta \in (0,1)$. The off-diagonal block $(\mathrm{Id}-\Pi) K u = (\mathrm{Id}-\Pi)(K(\kappa,B)-K(0,0)) u$ has norm $O(B + \kappa^{1+\beta})$, and its square is absorbed by the uniform lower bound $K|_{u^\perp} \ge c b\,\mathrm{Id}$ for small $(B,\kappa)$. Away from $(0,0)$, strict monotonicity of $\langle F, K F \rangle$ in $B$ and $\kappa$, compactness of $j\varphi G_\kappa^{(\beta)}\varphi j$, and $\|G_\kappa^{(\beta)}\|_{2\to 2} = \kappa^{\beta-2} \to 0$ as $\kappa \to \infty$ give \eqref{eq:K-struct} globally.

Finally, $D/b$ is a compact perturbation of multiplication by $|U_B|/b \ge c > 0$. By the gap $\mathcal{A}|_{u^\perp} \ge c\,\mathrm{Id}$ and min-max characterization, any spectrum below $c/2$ consists of a single simple isolated eigenvalue $\Delta(\kappa,B)$. As $\kappa \to 0^+$, $\langle u, (D/b) u\rangle = \langle u, \mathcal{A} u\rangle - m_* \to -\infty$; as $\kappa \to \infty$, $D/b \to |U_B|/b \ge c > 0$. Whenever $\Delta < c/2$, the Hellmann--Feynman formula gives
\[
\partial_\kappa \Delta(\kappa,B) = -\frac{1}{b}\langle \varphi v_0, (\partial_\kappa G_\kappa^{(\beta)}) \varphi v_0 \rangle = \frac{2-\beta}{b} \kappa \int_{\mathbb{R}} \frac{|\widehat{\varphi v_0}(\xi)|^2}{(\kappa^2+\xi^2)^{2-\beta/2}}\,\frac{d\xi}{2\pi} > 0,
\]
since $\varphi v_0 \not\equiv 0$. Thus $\Delta(\cdot, B)$ has a unique zero $\kappa_c(B) > 0$ with $\partial_\kappa \Delta > 0$ there.
\end{proof}

\subsection{Growing and decaying modes and frozen-parameter evolution}
\label{subsec:frozen-evol}

Set $H := K^{1/2} D K^{1/2}$. In the variables $(K^{-1/2} e, K^{1/2} f)$, the system \eqref{eq:ef-sys} for frozen parameters is $\partial_s (K^{-1/2}e, K^{1/2}f)^t = -i\kappa \binom{0 \ \mathrm{Id}}{H \ 0} (K^{-1/2}e, K^{1/2}f)^t$. When $\Delta < 0$, Sylvester's law of inertia implies $H$ has a unique simple negative eigenvalue $-z^2$ ($z > 0$); set $\sigma := \kappa z$, and set $\sigma := 0$ when $\Delta \ge 0$. For a real unit eigenvector $w$ of $H$ with $Hw = -z^2 w$, define
\[
q := K^{1/2} w / z, \qquad P := K^{-1/2} w,
\]
so that
\begin{equation}
\label{eq:qP-ident}
Dq = -z P, \qquad KP = z q, \qquad \langle q, Dq \rangle = -1, \qquad \langle P, KP \rangle = 1, \qquad \langle q, P \rangle = 1/z.
\end{equation}
The solutions $(q, \pm i P) e^{\pm \sigma s}$ grow and decay at rates $\pm \sigma$, while the invariant complementary subspace $\{e \perp P,\ f \perp q\}$ preserves the positive form $\langle e, De\rangle + \langle f, Kf\rangle$.

\begin{lemma}[Quantitative eigenvector bounds]
\label{lem:spec_smallk}
Throughout the unstable region $\Delta < 0$, let $(q, P)$ be the eigenvectors satisfying $Dq = -z P$ and $KP = z q$ with normalization $\langle q, Dq\rangle = -1$ and $\langle P, KP\rangle = 1$ (so $\langle q, P\rangle = 1/z$). Then
\begin{equation}
\label{eq:comp-forms}
\langle e, De \rangle \asymp b\|e\|_2^2 \quad (e \perp P), \qquad \langle f, Kf \rangle \asymp b\|f\|_2^2 \quad (f \perp q).
\end{equation}
When $m_*$ is bounded above by a fixed constant,
\begin{equation}
\label{eq:qP-moderate}
z \asymp b\sqrt{|\Delta|}, \qquad \|q\|_2 \asymp (b|\Delta|)^{-1/2}, \qquad \|P\|_2 \asymp b^{-1/2}.
\end{equation}
When $m_*$ is larger than a sufficiently large fixed constant,
\begin{equation}
\label{eq:qP-large}
z \asymp b\sqrt{m_* \vartheta}, \qquad \|q\|_2 \asymp (b m_*)^{-1/2}, \qquad \|P\|_2 \asymp (b\vartheta)^{-1/2}, \qquad \|(\mathrm{Id}-\Pi)P\|_2 \le C m_*^{-1}\|P\|_2.
\end{equation}
\end{lemma}

\begin{proof}
When $m_* \le C_1$, $\kappa$ is bounded below by $c(C_1, b)$ in the sense that if $\kappa$ is small then $b \ge c\kappa^{\beta-1}$, so $B \gtrsim 1$ and $\vartheta \asymp 1$; if $\kappa \ge c_1$ then $\vartheta \asymp 1$ as well. Thus $K/b$ and $(K/b)^{-1}$ are uniformly bounded, and congruence by $(K/b)^{1/2}$ yields \eqref{eq:comp-forms} and \eqref{eq:qP-moderate} immediately from the spectral gap of $D/b$ on $u^\perp$.

When $m_*$ is large, write $q = q_0 u + q_1$ with $q_1 \in u^\perp$. By \eqref{eq:K-struct} and the Schur complement formula on $\mathbb{R} u \oplus u^\perp$, $(K/b)^{-1}$ has upper-left entry $\asymp \vartheta^{-1}$, bounded off-diagonal blocks, and lower-right block bounded above and below by positive constants. Projecting $(D/b + (z/b)^2 (K/b)^{-1}) q = 0$ onto $u^\perp$ gives a coercive operator bounded below by $c(1+(z/b)^2)$ acting on $q_1$, with right-hand side bounded by $C(1+(z/b)^2)|q_0|$; hence $\|q_1\|_2 \le C|q_0|$. Together with \eqref{eq:K-struct}, this implies $\langle f, Kf \rangle \asymp b\|f\|_2^2$ for $f \perp q$ (as $f \perp q$ forces $|f_0| \le C\|f_1\|$). Now $-1 = \langle q, Dq\rangle = b(\langle q, \mathcal{A} q\rangle - m_* |q_0|^2)$ gives $|q_0| \asymp (b m_*)^{-1/2}$ and $\|q\|_2 \asymp (b m_*)^{-1/2}$. Next, $z^{-2} = \langle q, K^{-1} q\rangle \asymp b^{-1}(|q_0|^2/\vartheta + \|q_1\|_2^2) \asymp (b^2 m_* \vartheta)^{-1}$, giving $z \asymp b\sqrt{m_* \vartheta}$. Finally, $P = -Dq/z = (b/z)(m_* q_0 u - \mathcal{A} q)$ yields $\|P\|_2 \asymp (b/z) m_* |q_0| \asymp (b\vartheta)^{-1/2}$ and $\|(\mathrm{Id}-\Pi)P\|_2 \le C m_*^{-1}\|P\|_2$. Consequently, for $e \perp P$ we have $|\langle u, e\rangle| \le C m_*^{-1}\|e\|_2$, so $m_* |\langle u, e\rangle|^2 \le C m_*^{-1}\|e\|_2^2$ is absorbed by $\mathcal{A}|_{u^\perp} \ge c\,\mathrm{Id}$, yielding the first bound in \eqref{eq:comp-forms}.
\end{proof}

Let $\lambda_c := \kappa_c(0)$, and let $S_\kappa(t)$ denote the evolution group of \eqref{eq:ef-sys} at $B = 0$. For $\sigma > 0$, let $P_\pm$ be the spectral projections onto $(q, \pm i P)$ along the other mode and the complementary subspace $\{e \perp P, f \perp q\}$.

\begin{corollary}[Frozen-parameter evolution bounds for $0 < \beta < 1$]
\label{cor:semigroup}
Set $\lambda_c := \kappa_c(0)$ and $\sigma(\kappa, 0) := 0$ for $\kappa \ge \lambda_c$. At $B = 0$ and small $\kappa > 0$,
\begin{equation}
\label{eq:small-k-evol}
\sigma(\kappa, 0) \asymp \kappa^{1+\beta}, \qquad \|P_\pm\| \le C\kappa^{-1}, \qquad \|S_\kappa(t)\| \le C\big(1 + |t|\kappa^\beta\big) e^{|t|\sigma}.
\end{equation}
Near the upper neutral endpoint $\lambda_c$, on the unstable side $0 < \lambda_c - \kappa \ll 1$,
\begin{equation}
\label{eq:upper-evol}
\sigma(\kappa, 0) \asymp \sqrt{\lambda_c - \kappa}, \qquad \|P_\pm\| \le C (\lambda_c - \kappa)^{-1/2},
\end{equation}
and for $|\lambda_c - \kappa| \ll 1$ on both sides of (and at) $\lambda_c$,
\begin{equation}
\label{eq:near-crit-evol}
\|S_\kappa(t)\| \le C\Big(1 + \min\big(|t|,\, |\lambda_c - \kappa|^{-1/2}\big)\Big) e^{|t|\sigma}.
\end{equation}
Everywhere in the unstable region, the complementary evolution and the joint projection $P_+ + P_-$ are uniformly bounded; away from $\{0, \lambda_c\}$, $P_\pm$ are uniformly bounded on the unstable side and $S_\kappa(t)$ is uniformly bounded on the stable side.
\end{corollary}

\begin{proof}
In the unstable region, introduce scalar coordinates and complementary variables:
\begin{equation}
\label{eq:x1x2-coords}
x_1 := -\langle Dq, e \rangle = z\langle P, e \rangle, \qquad x_2 := \langle KP, f \rangle = z\langle q, f \rangle, \qquad e_c := e - x_1 q, \qquad f_c := f - x_2 P.
\end{equation}
By Lemma~\ref{lem:spec_smallk}, $z\|q\|_2\|P\|_2 \le C$, so $P_+ + P_-$ is uniformly bounded and $(e_c, f_c)$ preserves a norm uniformly equivalent to $L^2$. The scalar pair satisfies $(x_1)_s = -i\sigma x_2$, $(x_2)_s = i\sigma x_1$, whose off-diagonal evolution in the original norm costs at most $z(\|q\|_2^2 + \|P\|_2^2)|\sinh(\sigma t)|$. At $B = 0$ and small $\kappa$, $b = 1$, $m_* \asymp \kappa^{\beta-1}$, and $\vartheta \asymp \kappa^{1+\beta}$, so Lemma~\ref{lem:spec_smallk} gives $z \asymp \kappa^\beta$, $\sigma = \kappa z \asymp \kappa^{1+\beta}$, $\|P_\pm\| = \frac{z}{2}(\|q\|_2^2 + \|P\|_2^2) \asymp \kappa^\beta \kappa^{-(1+\beta)} = \kappa^{-1}$, and
\[
z(\|q\|_2^2 + \|P\|_2^2)|\sinh(\sigma t)| \le C \kappa^{-1} \cdot \min(1, \sigma |t|) e^{|t|\sigma} \le C |t|\kappa^\beta e^{|t|\sigma}.
\]
Near $\lambda_c$, $K$ and $K^{-1}$ are uniformly bounded and the simple eigenvalue of $H$ crosses $0$ with strictly positive $\kappa$-derivative by Lemma~\ref{lem:spec_perp}; \eqref{eq:upper-evol} follows from \eqref{eq:qP-moderate}, while \eqref{eq:near-crit-evol} follows identically on the stable side (with $\sin$ replacing $\sinh$) and at $\lambda_c$ (linear growth in $t$).
\end{proof}

Since $G_\kappa^{(\beta)}$ depends smoothly in operator norm on $\kappa > 0$ and $\partial_\kappa \Delta(\lambda_c, 0) > 0$, for every sufficiently small $\mu > 0$ there is a unique frequency $\lambda_f$ near $\lambda_c$ satisfying
\begin{equation}
\label{eq:lambda-f}
\lambda_f = \lambda_c - c_* \mu^2 + O(\mu^4), \qquad c_* > 0, \qquad z(\lambda_f, 0) = \mu,
\end{equation}
so that the mode $k = 1$ at $\lambda = \lambda_f$ has growth rate $h := \lambda_f \mu$.

\subsection{The first shear on the square torus}
\label{sec:first_shear}

For the first strip on $\mathbb{T}^2$, where the horizontal frequency $k \in \mathbb{Z}$ is discrete, we tune the shear profile instead of $\lambda$. Let $\chi_a \in C^\infty(\mathbb{T})$ be an even, $\pi$-periodic cutoff vanishing within distance $a$ of $\pi\mathbb{Z}$, positive elsewhere, and equal to $1$ at distance $\ge 2a$ from $\pi\mathbb{Z}$ (using a fixed rescaled profile near each endpoint). For small fixed $a > 0$ and small real parameter $\alpha$, set
\begin{equation}
\label{eq:torus-p}
p_\alpha(y) := \sin y\,\chi_a(y)^2(1 + \alpha \cos 2y), \qquad b_\alpha' = -p_\alpha, \qquad \int_{\mathbb{T}} b_\alpha = 0.
\end{equation}
On $\mathbb{T}$, the uncut velocity $U_{\alpha,0} := |D_y|^{-2+\beta}(\sin y(1 + \alpha \cos 2y))$ is explicitly
\begin{equation}
\label{eq:U-torus-uncut}
U_{\alpha,0}(y) = \sin y + \frac{\alpha}{2}\big(3^{\beta-2}\sin 3y - \sin y\big).
\end{equation}
The omitted piece $p_{\alpha,0} - p_\alpha$ has size $O(a)$ on support of length $O(a)$ near $0$ and $\pi$. Because the periodic 1D kernel of $|D_y|^{-2+\beta}$ is continuous on $\mathbb{T}$ with derivative $O(|y|^{-\beta})$ near $0$ (by splitting the differentiated Fourier series $\sum_{n\ge 1} n^{\beta-1}\sin(ny)$ at $n \sim |y|^{-1}$ and summing the tail by parts), the cutoff changes $U_\alpha$ by $O(a^2)$ uniformly in $y$ (also after $\partial_\alpha$), and changes $U_\alpha'(y)$ uniformly by $O\!\left(a\int_{\operatorname{dist}(z,\pi\mathbb{Z})\le 2a} \operatorname{dist}_{\mathbb{T}}(y,z)^{-\beta}\,dz\right) = O(a^{2-\beta})$. By oddness around $0$ and $\pi$, $(U_{\alpha,0} - U_\alpha)(y) = O(a^{2-\beta}\sin y)$ (also after $\partial_\alpha$), so for $a$ and $|\alpha|$ sufficiently small, $U_\alpha \asymp \sin y > 0$ on $E_+ = [a, \pi - a]$ and $U_\alpha'(0) \ge c > 0$.

On $\mathbb{T}$, let $G_k^{(\beta)} := (k^2 - \partial_y^2)^{-1+\beta/2}$ ($k \in \mathbb{Z}_{\ge 1}$). The operator $\mathcal{B} = |U_\alpha| - \varphi_\alpha G_k^{(\beta)} \varphi_\alpha$ on $E$ is congruent via $|U_\alpha|^{1/2}$ to $\mathrm{Id} - S_\alpha G_k^{(\beta)} S_\alpha$, where $S_\alpha := \sqrt{p_\alpha / U_\alpha}$ on $E$ and $0$ off $E$. At $a = 0, \alpha = 0$ we have $S_0 \equiv 1$, so for $k = 1$, $\mathrm{Id} - G_1^{(\beta)}$ has the simple kernel of constants and is $\ge (1 - 2^{-1+\beta/2})\,\mathrm{Id}$ on $1^\perp$, while for all $k \ge 2$, $\mathrm{Id} - G_k^{(\beta)} \ge (1 - 2^{\beta-2})\,\mathrm{Id} > 0$. Differentiating $S_{\alpha,0}^2 = p_{\alpha,0}/U_{\alpha,0}$ at $\alpha = 0$ using \eqref{eq:U-torus-uncut} gives
\begin{equation}
\label{eq:torus-deriv}
\left.\frac{\partial}{\partial\alpha} S_{\alpha,0}^2\right|_{\alpha=0} = \frac{\frac{1}{2}(\sin 3y - \sin y) - \frac{1}{2}(3^{\beta-2}\sin 3y - \sin y)}{\sin y} = \frac{1 - 3^{\beta-2}}{2}(1 + 2\cos 2y).
\end{equation}
Pairing with the normalized constant eigenfunction yields the strictly negative crossing derivative
\[
\left.\frac{d}{d\alpha} \lambda_{\min}\big(\mathrm{Id} - S_{\alpha,0} G_1^{(\beta)} S_{\alpha,0}\big)\right|_{\alpha=0} = -\frac{1 - 3^{\beta-2}}{2} < 0 \qquad (\forall\,\beta \in (0,1)).
\]
For small $a > 0$, $S_\alpha$ and $\partial_\alpha S_\alpha$ are uniformly bounded and converge pointwise a.e.\ to their uncut counterparts; since $G_1^{(\beta)}$ is compact on $L^2(\mathbb{T})$, $S_\alpha G_1^{(\beta)} S_\alpha$ and its $\alpha$-derivative converge in operator norm as $a \to 0$. Hence for fixed sufficiently small $a > 0$, there is a simple zero $\alpha_c = o(1)$ (as $a \to 0^+$) with strictly negative $\alpha$-derivative and uniform positive gap on the orthogonal complement and on all modes $k \ge 2$, and $K$ is uniformly positive. Choosing
\begin{equation}
\label{eq:torus-alpha}
\alpha = \alpha_c + c_{**}\mu^2 + O(\mu^4), \qquad c_{**} > 0,
\end{equation}
fixes the growth rate of $k = 1$ at $h = \mu$ (with $\lambda_f = 1$), and all modes $|k| \ge 2$ remain strictly stable with uniformly bounded evolution. We now fix $\gamma > 0$ sufficiently small that both profiles ($b$ on $\mathbb{R}$ and $b_\alpha$ on $\mathbb{T}$) are constant on $|y| \le 10\gamma$.

\section{A Slowly Growing Perturbation}
\label{sec:approx_wave}

In this section we take $B = 0$, $\lambda = \lambda_f$ (with $\lambda_f = 1$ and $\alpha$ as in \eqref{eq:torus-alpha} on $\mathbb{T}^2$), $N = 1$, and denote by $\mathcal{F}_f$ the right-hand side of \eqref{eq:graph-evol} with the full velocity operator and $\Phi = 0$.

\subsection{Positivity of the cross-gradient at the origin}
\label{subsec:sign-pert}

Let $q, P$ be the normalized eigenvectors \eqref{eq:qP-ident} for the mode $k = 1$ at $\lambda = \lambda_f, B = 0$, and define
\begin{equation}
\label{eq:Z1-def}
v_+ := \mu(q + i j P), \qquad F := \frac{G_{\lambda_f}^{(\beta)}(\varphi v_+)}{U - i\mu}, \qquad Z_1(x,y) := -\operatorname{Re}\big(e^{ix} F(y)\big).
\end{equation}
Direct substitution into \eqref{eq:mode-eq} shows $j\varphi F = v_+$ (without dividing by $\varphi$ at $\partial E$), $F(-y) = -\overline{F(y)}$, $Z_1(-x,-y) = -Z_1(x,y)$, and $L_{\lambda_f,0} Z_1 = h Z_1$. Since $|U| \ge c > 0$ on $E$ and $\|v_+\|_2 \asymp 1$ (by \eqref{eq:qP-moderate}), bootstrapping via \eqref{eq:dy-kG} (which gains $2 - \beta > 1$ derivatives in $y$, using $p F = \varphi v_+$) shows that $F$ is uniformly bounded in every fixed $C^m(E)$.

As $\mu \to 0^+$, $\mu q$ converges (up to sign) to a nonzero null vector $q_c$ of $D$ at $\lambda_c$, while $\mu P \to 0$. By \eqref{eq:G-heat} (and the identical periodized heat-kernel formula on $\mathbb{T}$), the kernel of $G_{\lambda_c}^{(\beta)}$ is strictly positive everywhere. Hence replacing $q_c$ by $|q_c|$ strictly lowers $\langle q_c, D q_c\rangle = 0$ if $q_c$ changes sign; choosing the sign so $q_c > 0$ on $\operatorname{int}(E)$, the integral equation $|U| q_c = \varphi G_{\lambda_c}^{(\beta)}(\varphi q_c)$ yields strict positivity on $\operatorname{int}(E)$. By continuity and evenness of $\varphi q_c$,
\begin{equation}
\label{eq:pos-origin}
G_{\lambda_f}^{(\beta)}(p F)(0) = G_{\lambda_f}^{(\beta)}(\varphi v_+)(0) \ge c_\beta > 0
\end{equation}
(the value is real because the imaginary part $j\varphi P$ is odd). Since $\theta_{r Z_1} = b - r\operatorname{Re}(e^{ix} p F) + O(r^2)$ and the vertical velocity is the $X$-derivative of the potential, evaluating the $2\times 2$ velocity gradient matrix $A = \binom{a_{11}\ a_{12}}{a_{21}\ -a_{11}}$ at the origin in $(X,Y)$ variables gives
\begin{equation}
\label{eq:A21-sign}
a_{21} = r \lambda_f^2 G_{\lambda_f}^{(\beta)}(p F)(0) + O(r^2), \qquad a_{12} = U'(0) + O(r), \qquad a_{11} = O(r),
\end{equation}
all justified by integrating away from $0$ since $\theta_{r Z_1}$ is constant on $|Y| \le 5\gamma$ (equal to $1$ on the strip and to $b_\alpha(0)$ on $\mathbb{T}^2$).

\subsection{High-order approximate solution}
\label{subsec:approx-sol}

Recall from \eqref{eq:beta_exps} and \eqref{eq:wave_scales} that
\begin{equation}
\label{eq:a-beta}
a_\beta = \left\lceil \frac{10(1+\beta)}{\beta} \right\rceil \ge 21, \qquad \mu = L^{-a_\beta}, \qquad r_0 = L^2 \mu^2 = L^{2 - 2 a_\beta}, \qquad r(s) = r_0 e^{hs}.
\end{equation}
Observe that $\sqrt{r_0}/\mu = L$ and $r_0 / \mu = L^{2 - a_\beta} \le L^{-18}$.

\begin{lemma}[Formal power-series approximate wave]
\label{lem:approx-solution}
For any fixed positive integers $m, A$, if $L$ is sufficiently large there exists a trigonometric polynomial in $x$,
\[
Z^a(s,x,y) = \sum_{j=1}^n r(s)^j Z_j(x,y) \qquad (s \le 0),
\]
real-valued and odd under $(x,y) \mapsto (-x,-y)$, with $Z_1$ as in \eqref{eq:Z1-def} and $n$ independent of $L$, such that
\begin{align}
\|Z^a - r Z_1\|_{C^m} &\le C_{m,A}(r^2 + r^3/\mu^2), \label{eq:Za-close}\\
\|\partial_s Z^a - \mathcal{F}_f(Z^a)\|_{H^m} &\le L^{-A} r(s). \label{eq:Za-err}
\end{align}
\end{lemma}

\begin{proof}
Matching coefficients of $r(s)^j$ ($j \ge 2$) in $\partial_s Z^a = \mathcal{F}_f(Z^a)$ yields the recursive linear equations
\begin{equation}
\label{eq:Zj-rec}
(j h - L_{\lambda_f,0}) Z_j = \sum_{\substack{i_1+\dots+i_d = j \\ d \ge 2,\ i_\ell \ge 1}} \mathcal{F}_{f,d}(Z_{i_1}, \dots, Z_{i_d}),
\end{equation}
where $\mathcal{F}_{f,d}$ is the polarized degree-$d$ homogeneous part of $\mathcal{F}_f$. By translation invariance, the right-hand side contains only harmonics $|k| \le j$ with $k \equiv j \pmod 2$, and its zero mode vanishes because $\mathcal{F}_f(Z)$ is a total horizontal derivative of a periodic potential; we set the mean of $Z_j$ to zero.

For fixed $j \ge 2$, let $g_k$ denote the $k$-th horizontal Fourier mode of the right-hand side of \eqref{eq:Zj-rec}. Inverting $j h - L_{\lambda_f,0}$ on mode $k > 0$ ($\kappa = k\lambda_f$) in weighted variables reduces to inverting $H + (jh/\kappa)^2\,\mathrm{Id}$. For $k \ge 2$, $D, K$ are uniformly positive so the inverse is bounded uniformly in $\mu$; for $k = 1$, the single small eigenvalue of $H + (j\mu)^2\,\mathrm{Id}$ is $(j^2 - 1)\mu^2$, so inversion costs at most $C_j \mu^{-2}$ in $L^2$. Passing back to the graph for $k > 0$ via $Z_{j,k} = (G_\kappa^{(\beta)}(\varphi v_k) + g_k/(i\kappa))/(U - i j h/\kappa)$ (which satisfies $j\varphi Z_{j,k} = v_k$), obtaining negative modes $k < 0$ by complex conjugation $Z_{j,-k} = \overline{Z_{j,k}}$, and bootstrapping vertical derivatives using \eqref{eq:dy-kG} preserves the same $\mu$-power in every fixed $C^i(E)$ norm while respecting reality and oddness.

We prove by induction on $j$ that $\|Z_j\|_{C^i} \le C_{i,j} \mu^{-2\lfloor (j-1)/2 \rfloor}$ for every fixed $i \ge 0$. The base $j = 1$ holds above. For $j \ge 2$, Lemma~\ref{lem:kernel_est} bounds each multilinear term on the right of \eqref{eq:Zj-rec} using $\sum_{\ell=1}^d \lfloor (i_\ell-1)/2\rfloor \le \lfloor (j-d)/2\rfloor$. If $j$ is even, no $k = \pm 1$ harmonic occurs, so no $\mu^{-2}$ loss arises and $\lfloor(j-d)/2\rfloor \le \lfloor(j-1)/2\rfloor$. If $j$ is odd, $\lfloor(j-d)/2\rfloor \le (j-3)/2$, leaving room for the $\mu^{-2}$ inversion on $k = \pm 1$. This closes the induction and proves \eqref{eq:Za-close} (since $r_0/\mu \le L^{-18}$). Finally, using the weaker bound $C_{i,j}\mu^{1-j}$ and the multilinear remainder estimate of Lemma~\ref{lem:kernel_est}, all unmatched terms of degree $\ge n+1$ sum to $O_{m,n}(r (r/\mu)^n) = O_{m,n}(L^{(2-a_\beta)n} r)$; choosing $n$ with $(a_\beta - 2)n > A$ gives \eqref{eq:Za-err}.
\end{proof}

\section{Passing Through the Endpoint of Instability}
\label{sec:crossing}

We now work on the interval $I = [s_0, s_e]$, where $\lambda(s)$ decreases from $Q^{3000/\beta}$ to $\lambda(s_e) = \lambda_f + O(L^C/Q)$ and $B(s)$ decreases to $O(L^C/Q)$. Recall from Section~\ref{sec:rescaling} that on $I$,
\begin{equation}
\label{eq:I-params}
-\frac{\lambda_s}{\lambda} = \eta \asymp \frac{\lambda^{\beta/2}}{Q l^{a_\beta - 1}}, \qquad -B_s \asymp \eta B, \qquad \int_I \eta\,ds = \log\frac{\lambda(s_0)}{\lambda(s_e)} \le \frac{3001}{\beta}\log Q,
\end{equation}
and hence
\begin{equation}
\label{eq:I-length}
|I| = |s_0| - S \le |s_0| = \int_{\lambda_f}^{Q^{3000/\beta}} \frac{d\lambda}{\lambda \eta(\lambda)} \asymp Q l^{a_\beta - 1} \int_{\lambda_f}^{Q^{3000/\beta}} \lambda^{-1-\beta/2}\,d\lambda \asymp Q l^{a_\beta - 1} \le Q^2,
\end{equation}
because $\beta > 0$ makes $\lambda^{-1-\beta/2}$ integrable at infinity.

Fix a small constant $\alpha_0 \in (0, c_1/4)$ (independent of $L$, where $c_1$ is the exterior-field decay rate in Section~\ref{sec:single_strip_props}) and define the nondecreasing time weight
\begin{equation}
\label{eq:weight-I}
\omega(s) := \exp\big(-\min(\alpha_0 L,\, h(s_e - s))\big), \qquad s_b := s_e - \alpha_0 L / h.
\end{equation}
The terminal subinterval $[s_b, s_e]$ has length $\alpha_0 L / h \asymp L^{a_\beta + 1}$, so on $[s_b, s_e]$ the parameters $(\lambda, B)$ stay within $L^C/Q$ of $(\lambda_f, 0)$.

Let $\sigma_f(k) := \sigma(|k|\lambda_f, 0)$ for $k \neq 0$ and $\sigma_f(0) := 0$. For any fixed symmetric set $A_+ \subset \{k \in N^{-1}\mathbb{Z} : \sigma_f(k) \ge h\}$, let $\mathcal{P}$ denote the spectral projection $P_+$ at the frozen parameters $(\lambda_f, 0)$ on modes $k \in A_+$ and zero on all other modes, acting on weighted functions $v = j\varphi Z$. Define the corresponding graph lift $\mathcal{Z}$ mode by mode for $k > 0$ in $A_+$ by
\begin{equation}
\label{eq:lift-def}
(\mathcal{Z} a)_k := \frac{G_{\lambda_f k}^{(\beta)}(\varphi a_k)}{U - i\sigma_f(k)/(\lambda_f k)},
\end{equation}
and by conjugation for $k < 0$, so that $j\varphi \mathcal{Z} a = a$. On $A_+$, Corollary~\ref{cor:semigroup} and \eqref{eq:lambda-f} give $|k| \ge c_\beta \mu^{\frac{1}{1+\beta}} = c_\beta L^{-\frac{a_\beta}{1+\beta}}$ and $1 - |k| \ge -C\mu^2$; hence Corollary~\ref{cor:semigroup}, \eqref{eq:kG-strip}, and the vertical bootstrap via \eqref{eq:dy-kG} (using the eigenvector relation on $\operatorname{Ran}\mathcal{P}$) yield
\begin{equation}
\label{eq:PZ-bounds}
\|\mathcal{P}\|_{L^2 \to L^2} + \|\mathcal{Z}\|_{\operatorname{Ran}\mathcal{P} \subset L^2 \to H^m} \le L^{C_m}.
\end{equation}

\begin{proposition}[Linear solver across the neutral crossing on $I$]
\label{prop:crossing}
For any admissible history $(\lambda, B)$ with $B \ge 0$, any fixed integer $m \ge 0$, any $a \in \operatorname{Ran}\mathcal{P}$, and any strongly measurable source $F \in L^\infty_\omega(I; H^m)$ (so $\|F\|_{\omega, H^m; I} < \infty$; equivalently $F \in L^\infty(I; H^m)$ at fixed $L$) restricted to horizontal frequencies $|k| \le 3/2$, there exists a linear choice of solution $Z \in L^\infty(I, H^m) \cap C(I, H^{\max(m-1,0)})$ (restricted to $|k| \le 3/2$) to
\begin{equation}
\label{eq:I-lin}
Z_s = L_{\lambda,B} Z + F, \qquad \mathcal{P}\big(j\varphi Z(s_e)\big) = a
\end{equation}
such that
\begin{align}
\|Z\|_{\omega, H^m; I} &\le Q^{C_m}\big(\|F\|_{\omega, H^m; I} + \|a\|_{L^2}\big), \label{eq:I-bound}\\
\|Z(s_e) - \mathcal{Z} a\|_{H^m} &\le Q^{C_m}\|F\|_{\omega, H^m; I} + \frac{L^{C_m}}{Q}\|a\|_{L^2}, \label{eq:I-trace}
\end{align}
with the same solution operator satisfying \eqref{eq:I-bound}--\eqref{eq:I-trace} at every lower order $0 \le i \le m$ whenever $F \in L^\infty_\omega(I; H^i)$.
The constants are independent of $N$ and $A_+$. On any compact set of admissible histories $(\lambda, B)$ at fixed $L, N$, the solution operator may be chosen to depend continuously on the history and data, simultaneously at any finite list of Sobolev orders.
\end{proposition}

We prove Proposition~\ref{prop:crossing} in seven steps, first building an unweighted mode-by-mode solver up to an arbitrary endpoint $s' \le s_e$, then incorporating the weight $\omega$ and the sharp trace bound \eqref{eq:I-trace}.

\subsection{The stable regime and form monotonicity}
\label{subsec:stable-I}

Fix $0 < k \le 3/2$ and set $\kappa(s) := k\lambda(s)$, so $-\kappa_s/\kappa = \eta \asymp (\kappa/k)^{\beta/2} / (Q l^{a_\beta - 1})$. Mode $k = 0$ is immediate by direct time integration since $L_{\lambda,B} = 0$ on $k = 0$. If $k < Q^{-2000/\beta}$, then by \eqref{eq:kG-strip} and \eqref{eq:I-params} the potential integral over $I$ satisfies
\[
\int_I \|\kappa G_\kappa^{(\beta)} p\|_{L^2(E)\to L^2(E)}\,ds \le C_\beta k^\beta \int_{\lambda_f}^{Q^{3000/\beta}} \frac{\lambda^{\beta-1}}{\eta(\lambda)}\,d\lambda \asymp_\beta k^\beta Q l^{a_\beta - 1} Q^{1500} \le C_\beta Q^{-499} l^{a_\beta - 1} \ll 1.
\]
Since multiplication by $-i\kappa U_B$ is skew-adjoint, forward integration of \eqref{eq:mode-eq} from zero initial data at $s_0$ gives an $O(1)$ bound in $L^2(E)$ (and polynomial in $Q$ in $H^m(E)$ via \eqref{eq:dy-kG} and $|U_B| \le C Q^{1500}$). Henceforth assume $k \ge Q^{-2000/\beta}$, so $\kappa, \kappa^{-1}, b, \ell_\kappa$ are bounded by fixed powers of $Q$ (depending only on $\beta$).

Differentiating $D = |U_B| - \varphi G_\kappa^{(\beta)} \varphi$ and $K = (j \mathcal{B} j)|_{\mathrm{even}}$ in $s$ gives two nonnegative self-adjoint operators
\[
B_e := -D_s = (-B_s)|y| + \varphi(\partial_s G_\kappa^{(\beta)})\varphi \ge 0, \qquad B_o := -K_s = (-B_s)|y| + j\varphi(\partial_s G_\kappa^{(\beta)})\varphi j \ge 0,
\]
because $B_s \le 0$ and $\partial_s G_\kappa^{(\beta)} = -\eta \kappa\partial_\kappa G_\kappa^{(\beta)}$ has strictly positive Fourier multiplier $\eta(2-\beta)\kappa^2(\kappa^2+\xi^2)^{-2+\beta/2} > 0$. By \eqref{eq:G-expansion}--\eqref{eq:R-bound},
\begin{equation}
\label{eq:BeBo-bounds}
0 \le B_e \le C_\beta \eta \big(b\,\mathrm{Id} + b m_* \Pi\big), \qquad 0 \le B_o \le C_\beta \eta K.
\end{equation}
Indeed, for $B_e$, $-\eta\kappa\partial_\kappa(C_{0,\beta}\kappa^{\beta-1}) = \eta(1-\beta)C_{0,\beta}\kappa^{\beta-1}$ contributes the rank-one term $O(\eta b m_*\Pi)$, while $-\eta\kappa\partial_\kappa R_\beta(\kappa,v)$ is $O(\eta \kappa^{1+\beta}) = O(\eta)$ for $\kappa \le 1$, and $\|\kappa\partial_\kappa G_\kappa^{(\beta)}\|_{2\to 2} \le (2-\beta)\kappa^{\beta-2} \le C$ for $\kappa > 1$. For $B_o$, the constant term cancels by oddness of $j\varphi$; on $u$, Plancherel and \eqref{eq:uKu-exact} give $\langle u, j\varphi(\partial_s G_\kappa^{(\beta)})\varphi j u\rangle \asymp \eta \kappa^{1+\beta} \lesssim \eta b\vartheta$ for $0 < \kappa \le 1$ (and bounded by $C_\beta \eta \kappa^{\beta-2} \le C_\beta \eta b\vartheta$ for $\kappa > 1$), and on $u^\perp$ it is $O(\eta) \le C\eta b$, so $B_o \le C_\beta \eta K$ follows from \eqref{eq:K-struct}.

At $s = s_0$, since $k \ge Q^{-2000/\beta}$ and $\lambda(s_0) = Q^{3000/\beta}$, we have $\kappa(s_0) = k\lambda(s_0) \ge Q^{1000/\beta} \gg 1$, so $\|G_{\kappa(s_0)}^{(\beta)}\|_{2\to 2} = \kappa(s_0)^{\beta-2} \ll 1$ and $m_*(\kappa(s_0)) = 0$; hence $\Delta(s_0) \ge c > 0$. Let $\delta_0 > 0$ be small enough that $D/b$ has a simple isolated eigenvalue whenever $\Delta \le \delta_0$. Throughout the region $|\Delta| \le \delta_0$, \eqref{eq:D-struct} forces $m_* \le C$ (and in fact $b \asymp \ell_\kappa$ whenever $\kappa \le 1$, while large $\kappa$ is ruled out by $\|G_\kappa^{(\beta)}\|_{2\to 2} = \kappa^{\beta-2} \to 0$, and $B \gg 1$ with $\kappa \gtrsim 1$ is ruled out by $D/b \ge c\,\mathrm{Id} - O(b^{-1})$). Hence on $|\Delta| \le \delta_0$,
\begin{equation}
\label{eq:crossing-region}
-\Delta_s \asymp \eta, \qquad b \asymp \ell_\kappa, \qquad K/b \asymp \mathrm{Id}, \qquad \kappa \le C, \qquad 0 \le B_e \le C_\beta \eta b\,\mathrm{Id}.
\end{equation}
To verify $-\Delta_s \asymp \eta$, differentiate $\Delta = \langle v_0, (D/b) v_0\rangle$ for the unit eigenvector $v_0$:
\[
-\Delta_s = \frac{-B_s}{b}\big(\langle v_0, |y| v_0\rangle - \Delta\big) + \frac{1}{b}\langle \varphi v_0, (\partial_s G_\kappa^{(\beta)})\varphi v_0\rangle.
\]
When $B \ge 1$, the first term is $\asymp \eta$ (for $\delta_0$ small) and the second is nonnegative; when $0 \le B \le 1$, $\kappa$ lies in a compact subset of $(0,\infty)$, so the second term is $\asymp \eta$. The upper bound follows from $B_e \le C\eta b\,\mathrm{Id}$ (valid throughout $\Delta \ge -\delta_0$ since $m_* \le C$ there). Thus $|\Delta| \le \delta_0$ is crossed at most once.

On the stable region $\Delta > 0$, the positive energy $E(e,f) := \langle e, De\rangle + \langle f, Kf\rangle$ satisfies $|E_s| \le C\eta(1 + \Delta^{-1}) E$ for homogeneous solutions by \eqref{eq:BeBo-bounds} (with $m_* \le C$). By \eqref{eq:crossing-region} and \eqref{eq:I-params}, $\int \eta(1+\Delta^{-1})\,ds \le C\log Q$ down to any fixed inverse power of $Q$, and $E$ is equivalent to $L^2$ up to powers of $Q$. Hence forward or backward evolution on $\Delta \ge Q^{-C}$ costs at most a power of $Q$.

\subsection{Crossing the turning point $|\Delta| \le \delta_0$}
\label{subsec:turning-pt}

If $\Delta$ reaches $\delta_0$ before $s'$, let $s_*$ denote the unique zero $\Delta(s_*) = 0$ (or $s_* := s'$ if $\Delta > 0$ on $[s_0, s']$), write $\kappa_* := \kappa(s_*)$ and $b(s_*) := 1 + B(s_*)$, and set
\begin{equation}
\label{eq:Tc-def}
T_c := Q l^{a_\beta - 1} k^{\beta/2} \kappa_*^{1 - \beta/2} b(s_*).
\end{equation}
By \eqref{eq:crossing-region} and $\eta \asymp (\kappa/k)^{\beta/2}/(Q l^{a_\beta - 1})$, we have $T_c \asymp \kappa b / \eta$ throughout $|\Delta| \le \delta_0$, and $\int_{|\Delta|\le\delta_0} \eta\,ds \le C$. If $T_c \le C_{\mathrm{cut}}$ (for a fixed sufficiently large constant $C_{\mathrm{cut}}$), we integrate \eqref{eq:mode-eq} directly forward from $\Delta = \delta_0$ to $s'$: multiplication by $-i\kappa U_B$ is skew, and by \eqref{eq:kG-strip} and $b(s_*) \ge c \kappa_*^{\beta - 1}$, the potential integral is bounded by
\begin{equation}
\label{eq:small-Tc-int}
C_\beta \int_{\kappa \le C\kappa_*} \kappa^\beta\,ds \le C_\beta \int_0^{C\kappa_*} \frac{\kappa^{\beta-1}}{\eta(\kappa)}\,d\kappa \asymp Q l^{a_\beta - 1} k^{\beta/2} \int_0^{C\kappa_*} \kappa^{\beta/2 - 1}\,d\kappa \asymp Q l^{a_\beta - 1} k^{\beta/2} \kappa_*^{\beta/2} \le C'_\beta T_c.
\end{equation}

Otherwise ($T_c > C_{\mathrm{cut}}$), set $\varepsilon := C_0 T_c^{-2/3}$ with a large fixed $C_0$ (choosing $C_{\mathrm{cut}}$ so $\varepsilon < \delta_0/4$). Use the stable bound down to $\Delta = \varepsilon$. On $|\Delta| \le \varepsilon$, define $K_0 := K/b$, $D_0 := D/b$, $H_0 := K_0^{1/2} D_0 K_0^{1/2}$, $a_0 := K_0^{-1/2} e$, $c_0 := K_0^{1/2} f$. Then
\[
(a_0)_s = -i\kappa b c_0 + O(\eta)(\|a_0\|+\|c_0\|), \qquad (c_0)_s = -i\kappa b H_0 a_0 + O(\eta)(\|a_0\|+\|c_0\|),
\]
using $K_0 \asymp \mathrm{Id}$ and $\|(K_0)_s\| + \|(D_0)_s\| \le C\eta$. The simple lowest eigenvalue $\delta$ of $H_0$ satisfies $|\delta| \le C\varepsilon$ with eigenprojection $\Pi_0$ obeying $\|(\Pi_0)_s\| + |\delta_s| \le C\eta$, and $H_0$ is uniformly positive on $(\operatorname{Ran}\Pi_0)^\perp$. Differentiating the positive modified energy $\|c_0\|^2 + \langle a_0, (H_0 + (\varepsilon - \delta)\Pi_0) a_0\rangle$ yields a logarithmic growth rate bounded by $C(\kappa b \sqrt{\varepsilon} + \eta/\varepsilon)$, whose integral over $|\Delta| \le \varepsilon$ is bounded by $C(T_c \varepsilon^{3/2} + 1) = O(1)$ (using $\int_{|\Delta|\le\varepsilon}\eta\,ds \le C\varepsilon$). Converting back to $(e,f)$ costs only a power of $Q$. If $\Delta$ never reaches $-\varepsilon$, we stop with the forward solution; otherwise let $s_-$ be the unique time with $\Delta(s_-) = -\varepsilon$.

\subsection{Moving coordinates in the unstable regime}
\label{subsec:moving-coords}

On $[s_-, s']$, fix the sign of $(q,P)$ by $\langle u, q\rangle > 0$ (which makes $q, P$ locally absolutely continuous since $\langle q, Dq\rangle = -1$ and $D|_{u^\perp} > 0$). Write
\[
b_e := \langle q, B_e q\rangle \ge 0, \qquad b_o := \langle P, B_o P\rangle \ge 0.
\]
Differentiating the normalizations \eqref{eq:qP-ident} gives
\begin{equation}
\label{eq:qP-derivs}
q_s = -\frac{b_e}{2} q + \tilde{q}, \qquad P_s = \frac{b_o}{2} P + \tilde{P}, \qquad \tilde{q} \perp P, \qquad \tilde{P} \perp q, \qquad (\log z)_s = \frac{b_e - b_o}{2}.
\end{equation}
We verify the exact bounds
\begin{equation}
\label{eq:bebo-bounds}
0 \le b_o \le C_\beta \eta, \qquad 0 \le b_e \le C_\beta \eta(1 + |\Delta|^{-1}), \qquad \int_{s_-}^{s'} (\eta + b_e + b_o)\,ds \le C_\beta \log Q.
\end{equation}
The bound on $b_o$ is immediate from $B_o \le C_\beta \eta K$ and $\langle P, KP\rangle = 1$. For $b_e$: when $m_*$ is bounded, $B_e \le C_\beta\eta b\,\mathrm{Id}$ and $\|q\|_2^2 \asymp (b|\Delta|)^{-1}$ give $b_e \le C_\beta \eta |\Delta|^{-1}$; when $m_*$ is large, \eqref{eq:BeBo-bounds} and $\|q\|_2^2 \asymp (b m_*)^{-1}$ (from \eqref{eq:qP-large}) give an exact cancellation:
\[
b_e = \langle q, B_e q\rangle \le C_\beta \eta b (1 + m_*)\|q\|_2^2 \le C_\beta \eta b m_* \cdot (b m_*)^{-1} = C_\beta \eta.
\]
The integral bound in \eqref{eq:bebo-bounds} then follows by integrating $(\log z)_s = (b_e - b_o)/2$ (since $z, z^{-1}$ are bounded by powers of $Q$ by Lemma~\ref{lem:spec_smallk}).

Moreover, differentiating $Dq = -zP$ and $KP = zq$ and substituting \eqref{eq:qP-derivs} gives the two symplectic identities
\begin{equation}
\label{eq:symp-ident}
D\tilde{q} + z\tilde{P} = B_e q - b_e z P, \qquad K\tilde{P} - z\tilde{q} = B_o P - b_o z q.
\end{equation}
Pairing with $\tilde{q}$ and $\tilde{P}$ (using $\tilde{q} \perp P$, $\tilde{P} \perp q$) and adding cancels the $\pm z\langle \tilde{q}, \tilde{P}\rangle$ cross terms, yielding
\[
\langle \tilde{q}, D\tilde{q}\rangle + \langle \tilde{P}, K\tilde{P}\rangle = \langle \tilde{q}, B_e q\rangle + \langle \tilde{P}, B_o P\rangle.
\]
Applying Cauchy--Schwarz to the nonnegative forms $B_e, B_o$, we bound $\langle \tilde{P}, B_o \tilde{P}\rangle \le C_\beta\eta \langle \tilde{P}, K\tilde{P}\rangle$ directly. For $\langle \tilde{q}, B_e \tilde{q}\rangle$ (and identically for $\langle e_c, B_e e_c\rangle$ whenever $e_c \perp P$), when $m_*$ is bounded $B_e \le C_\beta\eta b\,\mathrm{Id}$ gives $\le C_\beta\eta\langle\tilde{q}, D\tilde{q}\rangle$ by \eqref{eq:comp-forms}; when $m_*$ is large, $\tilde{q} \perp P$ and $\|(\mathrm{Id}-\Pi)P\|_2 \le C m_*^{-1}\|P\|_2$ from \eqref{eq:qP-large} imply $|\langle u, \tilde{q}\rangle| \le C m_*^{-1}\|\tilde{q}\|_2$, giving a second exact cancellation:
\[
\langle \tilde{q}, B_e \tilde{q}\rangle \le C_\beta \eta b \big(\|\tilde{q}\|_2^2 + m_* |\langle u, \tilde{q}\rangle|^2\big) \le C_\beta \eta b (1 + m_*^{-1})\|\tilde{q}\|_2^2 \le C_\beta \eta \langle \tilde{q}, D\tilde{q}\rangle.
\]
Absorbing the square root of the left-hand side gives
\begin{equation}
\label{eq:qtilde-bound}
\langle \tilde{q}, D\tilde{q}\rangle + \langle \tilde{P}, K\tilde{P}\rangle \le C_\beta \eta (b_e + b_o).
\end{equation}
In the coordinates \eqref{eq:x1x2-coords} with complementary energy $E_c := \langle e_c, D e_c\rangle + \langle f_c, K f_c\rangle$, differentiating \eqref{eq:ef-sys} produces the scalar-to-complement couplings $z\langle \tilde{P}, e_c\rangle$ and $z\langle \tilde{q}, f_c\rangle$ (together with $-\langle D e_c, \tilde{q}\rangle$ and $-\langle K f_c, \tilde{P}\rangle$ in $(E_c)_s$). Pairing \eqref{eq:symp-ident} with $e_c \perp P$ and $f_c \perp q$ eliminates $z$ completely:
\[
z\langle \tilde{P}, e_c\rangle = \langle B_e q - D\tilde{q}, e_c\rangle, \qquad z\langle \tilde{q}, f_c\rangle = \langle K\tilde{P} - B_o P, f_c\rangle,
\]
both bounded by $C_\beta\sqrt{\eta(b_e+b_o)}\,E_c^{1/2}$ via \eqref{eq:qtilde-bound} and $\langle e_c, B_e e_c\rangle + \langle f_c, B_o f_c\rangle \le C_\beta\eta E_c$. Hence all coordinate-change and form-derivative terms after removing the frozen evolution have logarithmic rate bounded by
\begin{equation}
\label{eq:E-rate}
\mathcal{E} := C_\beta (\eta + b_e + b_o).
\end{equation}

\subsection{Triangular decoupling and unweighted mode bound}
\label{subsec:triangular}

We choose $s_+ \in [s_-, s']$ so that
\begin{equation}
\label{eq:splus-prop}
\sigma \ge 100\,\mathcal{E} \quad \text{on } [s_-, s_+], \qquad \int_{s_+}^{s'} \sigma\,ds \le C_\beta.
\end{equation}
On $\varepsilon \le -\Delta \le \delta_0$, $\sigma/\eta \asymp T_c\sqrt{|\Delta|} \ge C_0^{3/2}$ by \eqref{eq:qP-moderate} and $\varepsilon = C_0 T_c^{-2/3}$, while $\mathcal{E}/\eta \le C|\Delta|^{-1}$, so $\sigma/\mathcal{E} \ge c T_c |\Delta|^{3/2} \ge c C_0^{3/2} \ge 100$ for $C_0$ large. On $-\Delta \ge \delta_0$, Lemma~\ref{lem:spec_smallk} gives $z \asymp \sqrt{b \kappa^{\beta-1}\vartheta}$ (since $b m_* \asymp \kappa^{\beta-1}$ for $\kappa \le 1$, and $b \asymp 1, \vartheta \asymp 1, m_* \le C$ for $\kappa \asymp 1$) and $\mathcal{E} \asymp \eta$, whence
\begin{equation}
\label{eq:T-ratio}
\frac{\sigma}{\eta} = \frac{\kappa z}{\eta} \asymp T(\kappa) := Q l^{a_\beta - 1} k^{\beta/2} \kappa^{1/2} \sqrt{b\vartheta}.
\end{equation}
Since $\kappa, b, \vartheta$ are all nondecreasing functions of $\kappa$ (hence nonincreasing in $s$), $T$ is nonincreasing in $s$ and satisfies the pure square-root ratio
\[
\frac{T(s_2)}{T(s_1)} \le C_\beta \left(\frac{\kappa(s_2)}{\kappa(s_1)}\right)^{1/2} \qquad (s_2 \ge s_1).
\]
Let $s_+$ be the first time in $[s_-, s']$ (inside $-\Delta \ge \delta_0$) at which $T$ drops to a sufficiently large fixed threshold $T_0$ (choosing $C_{\mathrm{cut}}$ large enough relative to $T_0/\sqrt{\delta_0}$ so $T > T_0$ when $-\Delta = \delta_0$, and setting $s_+ = s'$ if $T$ stays above $T_0$). Integrating $\sigma\,ds = (\sigma/\eta)\eta\,ds$ in $-\log\kappa$ on $[s_+, s']$ gives $\int_{s_+}^{s'}\sigma\,ds \le C_\beta T_0 \int_0^1 r^{1/2}\,dr/r = 2 C_\beta T_0 = O_\beta(1)$, proving \eqref{eq:splus-prop}. By \eqref{eq:bebo-bounds}, forward evolution on $[s_+, s']$ costs at most $Q^C$.

Write $(e,f) = u_+(q, iP) + u_-(q, -iP) + (e_c, f_c)$, and set $u := u_+$, $Y := (u_-, e_c, f_c)$ with $\|Y\|^2 := |u_-|^2 + E_c$. On $[s_-, s_+]$, the forced system has the form
\[
u' = (\sigma + \alpha_1) u + \beta_1 Y + F_+, \qquad Y' = \mathcal{L} Y + \zeta u + F_c,
\]
with $|\alpha_1| + \|\beta_1\| + \|\zeta\| \le \mathcal{E}$, $\frac{d}{ds}\|Y\| \le \mathcal{E}\|Y\| + \|\zeta u + F_c\|$, and source norms bounded by $Q^C \|F_k\|_{L^2(E)}$. Let $(u_{\mathrm{hom}}, Y_{\mathrm{hom}})$ solve the homogeneous system with $u_{\mathrm{hom}}(s_-) = 1, Y_{\mathrm{hom}}(s_-) = 0$; then $\Gamma := Y_{\mathrm{hom}}/u_{\mathrm{hom}}$ satisfies $\frac{d}{ds}\|\Gamma\| \le -\sigma\|\Gamma\| + \mathcal{E}(1+\|\Gamma\|)^2$, so \eqref{eq:splus-prop} keeps $\|\Gamma\| \le 1/10$ throughout $[s_-, s_+]$. Setting $\widetilde{Y} := Y - \Gamma u$ decouples the system into a forward equation for $\widetilde{Y}$ and a backward equation for $u$:
\begin{equation}
\label{eq:triangular}
\widetilde{Y}' = (\mathcal{L} - \Gamma\beta_1)\widetilde{Y} + F_c - \Gamma F_+, \quad \widetilde{Y}(s_-) = 0; \qquad u' = (\sigma + \alpha_1 + \beta_1\Gamma) u + \beta_1 \widetilde{Y} + F_+, \quad u(s_+) = \mathrm{b}.
\end{equation}
The forward propagator for $\widetilde{Y}$ is bounded by $\exp(2\int \mathcal{E}) \le Q^C$, and the backward propagator for $u$ from $v$ to $s \le v$ is bounded by
\begin{equation}
\label{eq:back-kernel}
Q^C \exp\!\left(-\int_s^v \sigma(w)\,dw\right).
\end{equation}
Continuing backwards from $s_-$ through the crossing and stable regime to $s_0$, and forwards from $s_+$ to $s'$, gives the unweighted bound
\begin{equation}
\label{eq:unweighted-v}
\sup_{s_0 \le s \le s'} \|v_k(s)\|_{L^2(E)} \le Q^C \left(|\mathrm{b}| + \int_{s_0}^{s'} \|F_k(u)\|_{L^2(E)}\,du\right),
\end{equation}
with $\mathrm{b} = 0$ whenever no component is prescribed (and purely forward integration from zero at $s_0$ in the non-crossing or small-$T_c$ cases).

\subsection{Graph recovery, time weight, and trace matching}
\label{subsec:weight-trace}

At $s_-$, lift the multiple of the growing vector to a graph via $G_{\kappa(s_-)}^{(\beta)}(\varphi v_k)/(U_{B(s_-)} - iz(s_-))$ (costing at most $Q^{C_m}$ in $H^m(E)$ via \eqref{eq:dy-kG}), and solve the unweighted graph equation \eqref{eq:mode-eq} forwards and backwards from $s_-$ (or purely forwards from zero in the direct cases). By \eqref{eq:kG-strip} and \eqref{eq:dy-kG}, $\|\kappa G_\kappa^{(\beta)}(p Z_k)\|_2 \le C_\beta \|\varphi v_k\|_2$ and $\|\partial_y^i \kappa G_\kappa^{(\beta)}(p Z_k)\|_2 \le \kappa^\beta \|\partial_y^{i-1}(p Z_k)\|_2$ ($i \ge 1$), while multiplying by $-i\kappa U_B$ is skew and differentiating $U_B$ costs at most $C_i b$ times lower derivatives; induction in $i$ yields \eqref{eq:unweighted-v} for $Z_k$ in $H^m(E)$ with $Q^{C_m}$.

Now incorporate the weight $\omega$ and prescribed data at $s_e$.
\begin{itemize}
\item \emph{Case 1: $\sigma_f(k) \ge h$.} By Corollary~\ref{cor:semigroup}, $\kappa_f = k\lambda_f$, $-\Delta(\kappa_f, 0)$, $\vartheta_f$, and $z_f$ are bounded below by inverse powers of $L$, and on $[s_b, s_e]$ all spectral quantities have first parameter derivatives bounded by powers of $L$, yielding $|\sigma - \sigma_f(k)| + \mathcal{E} \le L^C / Q$ and $\sigma \ge h - L^C/Q$ on $[s_b, s_e]$. Taking $s' = s_e$, we have $T_c \ge Q/L^C$ and $T \ge Q/L^C$ on $[s_b, s_e]$, so $[s_b, s_e] \subset [s_-, s_+]$ and $s_+ = s_e$. All forward bounds remain valid upon dividing by the nondecreasing weight $\omega$; in \eqref{eq:back-kernel}, $\omega(v)/\omega(s) \le e^{h(v-s)}$ on $[s_b, s_e]$ is absorbed by $\exp(-\int_s^v \sigma) \le \exp(-(h - L^C/Q)(v-s))$ up to $\exp((s_e - s_b)L^C/Q) \le 2$, while on $[s_0, s_b]$ $\omega$ is constant. For $F = 0$, on the second half of $[s_b, s_e]$ the differential inequality for $\Gamma$ gives $\|\Gamma(s)\| \le L^C/Q$ (the initial transient decays by $e^{-c\alpha_0 L}$) and $|u' - \sigma u| \le (L^C/Q)|u|$. Comparing $Z_k$ with $u Z_+$, where $Z_+(s)$ is the instantaneous graph lift of $v_+(s) := q + ijP$, the difference $R_k := Z_k - u Z_+$ satisfies the exact equation
\[
(R_k)_s + i\kappa U_B R_k = i\kappa G_\kappa^{(\beta)}\big(\varphi(v_k - u v_+)\big) - (u_s - \sigma u) Z_+ - u (Z_+)_s,
\]
with $\varphi(v_k - u v_+) = p R_k$, $\|v_k - u v_+\|_2 + |u_s - \sigma u| \le (L^C/Q)|u|$, and $\|(Z_+)_s\|_{H^m} \le L^{C_m}/Q$ on the second half $[s_m, s_e]$ of $[s_b, s_e]$ (length $O(L^{a_\beta+1})$). Starting from $\|R_k(s_m)\|_{H^m} \le Q^{C_m} e^{-\alpha_0 L/2}|\mathrm{b}| \ll Q^{-10}|\mathrm{b}|$ (by the weighted bound already established) and inducting in vertical derivatives via \eqref{eq:kG-strip}--\eqref{eq:dy-kG}—specifically $\|\partial_y^i \kappa G_\kappa^{(\beta)}(p R_k)\|_2 \le \kappa^\beta \|p R_k\|_{H^{i-1}}$ for $i \ge 1$, requiring no division by $\varphi$—yields
\[
\|Z_k(s_e) - \mathrm{b}\, Z_+(s_e)\|_{H^m(E)} \le \frac{L^{C_m}}{Q}|\mathrm{b}|.
\]
Hence the map $\mathrm{b} \mapsto P_+(j\varphi Z_k(s_e))$ differs from multiplication by $q_f + ijP_f$ by at most $L^C/Q$, so it is invertible at cost $L^C$. For nonzero $F$, first solve with $\mathrm{b} = 0$, subtract its outgoing projection from $a_k$, and add the homogeneous inverse, proving \eqref{eq:I-bound}--\eqref{eq:I-trace} on $A_+$ (and taking $\mathrm{b} = 0$ on modes with $\sigma_f(k) \ge h$ outside $A_+$).

\item \emph{Case 2: $\sigma_f(k) < h$.} Apply the unweighted construction with $\mathrm{b} = 0$ up to $s' = s_b$ (where $\omega$ is constant), then solve forwards on $[s_b, s_e]$. By Corollary~\ref{cor:semigroup}, the frozen evolution divided by $\omega$ has norm at most $L^C$ on $[0, s_e - s_b]$ (keeping both modes together via \eqref{eq:small-k-evol}--\eqref{eq:near-crit-evol}). The actual generator on $|k| \le 3/2$ differs from the frozen one by at most $L^C/Q$ in operator norm (by \eqref{eq:kG-strip} and the uniform logarithmic derivative bound $|\kappa\partial_\kappa(\kappa G_\kappa^{(\beta)})| \le C_\beta \kappa^\beta$), which Duhamel absorbs over length $O(L^{a_\beta+1})$. Recovering the graph forwards preserves the weighted bound.
\end{itemize}
Summing over $k$ in $\ell^2$ by Minkowski's integral inequality (replacing time integrals by $\sup_I$ at cost $|I| \le Q^2$) establishes \eqref{eq:I-bound}--\eqref{eq:I-trace}.

Finally, to obtain continuous dependence on a compact set of histories at fixed $L, N$: at any fixed history $(\lambda_*, B_*)$, freeze the right inverse just constructed on the finitely many modes $|k| \le 3/2$. On a small neighborhood, the operator difference tends to $0$ uniformly in time on $H^m$, so a Neumann series yields a continuous local right inverse with doubled constants and trace error within $2 L^{C_m}/Q$ times $\|a\|_{L^2}$. Gluing finitely many local right inverses via a time-independent partition of unity and averaging over complex conjugation and $(x,y) \mapsto (-x,-y)$ preserves reality and symmetry. This completes the proof of Proposition~\ref{prop:crossing}.

\section{Linear Estimates on the Full Interval $I$ and the Final Interval $J$}
\label{sec:last-interval}

Fix an integer $m \ge 8$. All linear estimates below hold simultaneously at orders $m$ and $m-1$ with the same choice of solution. Let $P_l$ and $P_H$ denote the horizontal Fourier projections onto $|k| \le 3/2$ and $|k| > 3/2$, respectively.

\subsection{High frequencies and perturbations on $I$}
\label{subsec:high-I}

\begin{lemma}[Full-frequency linear solver on $I$]
\label{lem:high_freq}
Fix an integer $m \ge 8$. Consider on $I = [s_0, s_e]$ the perturbed equation
\begin{equation}
\label{eq:I-full}
f_s = L_{\lambda,B} f - c \partial_x f + R f + F, \qquad \mathcal{P}\big(j\varphi f(s_e)\big) = a \in \operatorname{Ran}\mathcal{P},
\end{equation}
where $(\lambda, B)$ is admissible with $B \ge 0$, $c = c_{\mathrm{sm}} + c_r$ is real-valued, the coefficients are strongly measurable in $s$, and
\[
\operatorname{ess\,sup}_{s\in I}\Big(\|c_{\mathrm{sm}}\|_{C^{m+1}} + \|c_r\|_{H^m} + \|R\|_{H^i \to H^i}\Big) \le Q^{-P_m} \qquad (i = m-1, m)
\]
for a sufficiently large fixed $P_m$. Then for $L$ sufficiently large (depending on $m$ and $\beta$) and every strongly measurable source $F \in L^\infty_\omega(I; H^m)$ (so $\|F\|_{\omega, H^m; I} < \infty$; equivalently $F \in L^\infty(I; H^m)$ at fixed $L$), there is a linear choice of solution $f \in L^\infty(I, H^m) \cap C(I, H^{m-1})$ (with $P_H f(s_0) = 0$) satisfying \eqref{eq:I-bound} and \eqref{eq:I-trace} on all horizontal frequencies, with a possibly larger $C_m$ independent of $N$ and $A_+$; moreover, for every strongly measurable source $F \in L^\infty_\omega(I; H^{m-1})$, the same solution operator yields $f \in L^\infty(I, H^{m-1}) \cap C(I, H^{m-2})$ satisfying \eqref{eq:I-bound} and \eqref{eq:I-trace} at order $m - 1$.
\end{lemma}

\begin{proof}
First solve the high-frequency problem $f_{H,s} = L_{\lambda,B} f_H - P_H(c\partial_x f_H) + F_H$ with $f_H(s_0) = 0$. For $Y := \partial_x^i \partial_y^j f_H$ and $v := j\varphi Y$, define
\[
N(Y)^2 := \sum_{|k| > 3/2} \langle v_k, \mathcal{B}_k v_k \rangle + Q^{-10}\|Y\|_{L^2}^2,
\]
where $\mathcal{B}_k$ is the form of Section~\ref{sec:spectral} at $(|k|\lambda, B)$. Since $\frac{3}{2}\lambda \ge \frac{3}{2}\lambda_f > \lambda_c$ with a fixed margin and $B \ge 0$, $\mathcal{B}_k \asymp b\,\mathrm{Id}$ uniformly on $|k| > 3/2$, and $\partial_s \mathcal{B}_k \le 0$. Under $L_{\lambda,B}$, the first sum is nonincreasing; in the second term, $-i\lambda k U_B$ is skew and $\|\kappa G_\kappa^{(\beta)}(p Y_k)\|_2 \le C_\beta \|\varphi v_k\|_2$ by \eqref{eq:kG-strip}, contributing a logarithmic rate at most $C Q^{-5}$ to $N(Y)^2$.

For the transport $-P_H(c\partial_x f_H)$, integration by parts bounds the multiplication part of $\langle v_k, \mathcal{B}_k v_k\rangle$ by $C\|c_x\|_\infty N(Y)^2$. For the nonlocal part, write $\mathcal{G}_H := P_H T_0 P_H$, so that $\sum_{|k| > 3/2}\langle v_k, \mathcal{B}_k v_k\rangle = \langle v, |U_B| v\rangle - \langle \varphi v, \mathcal{G}_H(\varphi v)\rangle$ (as multiplication by $\varphi(y)$ commutes with $P_H$). Because both the left projection $P_H$ and $\partial_x$ annihilate the spatially constant ($k = 0$) renormalization shift in $T_0$, Plancherel in $x$ yields the uniform-in-$N$ operator bounds
\[
\begin{gathered}
\|\mathcal{G}_H\|_{L^2 \to L^2} = \|P_H T_0 P_H\|_{L^2 \to L^2} \le \left(\tfrac{3}{2}\lambda\right)^{\beta-2} \le C_\beta \lambda^{-1}, \\
\|\partial_x \mathcal{G}_H\|_{L^2 \to L^2} = \|\partial_x T_0 P_H\|_{L^2 \to L^2} \le \left(\tfrac{3}{2}\right)^{\beta-1}\lambda^{\beta-2} \le C_\beta \lambda^{-1}
\end{gathered}
\]
(using $|k|\cdot (\lambda|k|)^{\beta-2} = \lambda^{\beta-2}|k|^{\beta-1} \le (\frac{3}{2})^{\beta-1}\lambda^{\beta-2}$ for $|k| > 3/2$ and $\lambda \ge \lambda_f > 0$). Integrating horizontally by parts in the nonlocal transport pairing
\[
\big\langle \varphi \mathcal{G}_H(\varphi v),\, P_H(c\partial_x v)\big\rangle = \big\langle \mathcal{G}_H(\varphi v),\, \varphi c\partial_x v\big\rangle = -\big\langle (\partial_x \mathcal{G}_H)(\varphi v),\, \varphi c v\big\rangle - \big\langle \mathcal{G}_H(\varphi v),\, \varphi c_x v\big\rangle
\]
bounds this contribution by $C_\beta(\|c\|_\infty \|\partial_x\mathcal{G}_H\|_{2\to 2} + \|c_x\|_\infty \|\mathcal{G}_H\|_{2\to 2})\|v\|_2^2 \le C_\beta \|c\|_{C^1}\lambda^{-1}\|v\|_2^2$, giving a logarithmic rate at most $C_\beta \|c\|_{C^1} N(Y)^2$ uniformly in $N$. Flat commutators with $L_{\lambda,B}$ use at most $j-1$ vertical derivatives at the same total order (by \eqref{eq:dy-kG}, with constants polynomial in $Q$), while commutators with $c\partial_x$ are bounded by $C_m(\|c_{\mathrm{sm}}\|_{C^m} + \|c_r\|_{H^m})\|f_H\|_{H^m}$. Summing $Q^{-2Aj} N(\partial_x^i \partial_y^j f_H)^2$ over $i + j \le m$ with $A$ large enough to absorb flat commutators, and taking $P_m$ large enough to absorb all remaining commutators and weight conversions, produces an energy equivalent to $\|f_H\|_{H^m}^2$ up to powers of $Q$ whose logarithmic rate is at most $C_m Q^{-4}$. Since $|I| \le Q^2$ and $\omega$ is nondecreasing, this gives $\|f_H\|_{\omega, H^m; I} \le Q^{C_m}\|F_H\|_{\omega, H^m; I}$ (with existence by Galerkin truncation in $k$ and uniqueness at order $0$).

Combining this forward high-frequency inverse with Proposition~\ref{prop:crossing} on $P_l$, all remaining cross-terms $P_l(c\partial_x f)$, $c\partial_x P_l f$, and $R f$ have norm at most $C_m Q^{-P_m}$ in $H^i$ for both $i = m$ and $i = m - 1$ (writing $P_l(c\partial_x Y) = \partial_x P_l(cY) - P_l(c_x Y)$ at top order so $c_r$ never needs $m+1$ derivatives). Choosing $P_m$ sufficiently large closes the identical Neumann series simultaneously in $H^m$ and $H^{m-1}$, absorbing the $Q^{C_m - P_m}\|a\|_2$ trace perturbation into \eqref{eq:I-trace} at both orders.
\end{proof}

\subsection{Two-point boundary value problem on the final interval $J$}
\label{subsec:interval-J}

Let $J = [s_e, 0]$ with $s_e = -S = -(\log Q)^2 / h$ (and $s_e = -L^{a_\beta}$ on $\mathbb{T}^2$). Define
\[
\Omega(s) := e^{h(s - s_e)}, \qquad A_+ := \{k \in N^{-1}\mathbb{Z} : \sigma_f(k) > h\},
\]
with $\mathcal{P}, \mathcal{Z}$ as in Section~\ref{sec:crossing} for this strict set $A_+$ (so $k = \pm 1$ take initial data at $s_e$, and $\mathcal{P} = 0$ when $N = 1$). Recall $a_\beta = \lceil 10(1+\beta)/\beta \rceil \ge 21$, $\mu = L^{-a_\beta}$, and $r_0 = L^2\mu^2 = L^{2-2a_\beta}$.

Let $Z = Z^{(1)} + Z^{(2)}$ be a smooth reference graph on $J$ satisfying uniformly in $s \in J$:
\begin{equation}
\label{eq:ref-J}
\begin{gathered}
\operatorname{supp} \widehat{Z^{(1)}} \subset \{-1, 1\}, \qquad \|Z^{(1)}\|_{C^{m+2}} \le C_m r_0, \\
\|Z^{(2)}\|_{C^{m+2}} + |\lambda - \lambda_f| + |\widehat{B}| + \|\Phi\|_{C^{m+2}} \le L^{-(2a_\beta + 4)}.
\end{gathered}
\end{equation}
We allow either the full velocity or the cutoff velocity with $d^{-\beta} \le L^{-(2a_\beta + 4)}$ on the cylinder (and the full velocity on $\mathbb{T}^2$).

\begin{proposition}[Two-point linear solver on $J$ for $0 < \beta < 1$]
\label{prop:linear_J}
Fix an integer $m \ge 8$, and let $Z$ be a smooth reference graph on $J$ satisfying \eqref{eq:ref-J} (using either the full velocity, or the cutoff velocity with $d^{-\beta} \le L^{-(2a_\beta + 4)}$). Let $f_I \in H^m$ satisfy $\mathcal{P}(j\varphi f_I) = 0$, and let $c_r$ be real-valued and strongly measurable in $s$ with $\operatorname{ess\,sup}_J \|c_r\|_{H^m} \le L^{-P_m}$ for a sufficiently large fixed $P_m$. Then for $L$ sufficiently large (depending on $m$ and $\beta$) and every $F \in L^\infty(J, H^m)$, the linear boundary-value problem
\begin{equation}
\label{eq:J-bvp}
f_s = \mathcal{F}'(Z) f - c_r f_x + F, \qquad f(s_e) = f_I + \mathcal{Z} a, \quad a \in \operatorname{Ran}\mathcal{P}, \qquad \mathcal{P}\big(j\varphi f(0)\big) = 0
\end{equation}
has a unique solution $f \in L^\infty(J, H^m) \cap C(J, H^{m-1})$ (including the choice of $a$), satisfying
\begin{align}
\|j\varphi f\|_{\Omega, L^2; J} + \|a\|_{L^2} &\le C_\beta L^{2a_\beta + 1/2}\big(\|f_I\|_{L^2} + \|F\|_{\Omega, L^2; J}\big), \label{eq:J-L2}\\
\|f\|_{\Omega, H^m; J} &\le L^{C_m}\big(\|f_I\|_{H^m} + \|F\|_{\Omega, H^m; J}\big), \label{eq:J-Hm}
\end{align}
with all constants independent of $N \ge 1$. For every $f_I \in H^{m-1}$ with $\mathcal{P}(j\varphi f_I) = 0$ and every strongly measurable $F \in L^\infty(J, H^{m-1})$, the same solution operator yields $f \in L^\infty(J, H^{m-1}) \cap C(J, H^{m-2})$ satisfying the corresponding bounds at order $m-1$.
\end{proposition}

\begin{proof}
\emph{Step 1: Weighted $L^2$ problem.} By Lemma~\ref{lem:lin_graph}, $v := j\varphi f$ satisfies
\begin{equation}
\label{eq:J-v-eq}
v_s = L_f v - c \partial_x v + R v + j\varphi F, \qquad c := \lambda A_Z - \lambda_f U + c_r,
\end{equation}
where $L_f$ is the frozen operator \eqref{eq:mode-eq} at $(\lambda_f, 0)$ and $R$ combines multiplication by $-\lambda (A_Z)_x + (\lambda\partial_x \Phi_1 + \partial_Y \Phi_2)(x, y+Z)$ with $j\varphi(\lambda\partial_x T_Z - \lambda_f \partial_x T_{0,f})\varphi$. By Lemma~\ref{lem:kernel_est}, Remark~\ref{rem:lambda-dependence}, and \eqref{eq:ref-J},
\[
\|c - c_r\|_{C^{m+1}} + \|R\|_{H_x^i L_y^2 \to H_x^i L_y^2} \le C_m r_0 \qquad (0 \le i \le m),
\]
and expanding to first order in $Z^{(1)}$ splits both $c - c_r$ and $R$ into a piece shifting horizontal frequencies by exactly $\pm 1$ plus a remainder of norm at most $C_m L^{-(2a_\beta + 4)}$ (using $r_0^2 = L^{4 - 4a_\beta} \ll L^{-(2a_\beta + 4)}$ since $a_\beta \ge 21$).

\emph{Step 2: Frozen bounds on $\mathcal{T}$ and $\mathcal{O}$.} Partition the low frequencies $|k| \le 3/2$ into
\[
\mathcal{T} := \big\{k : \big||k| - 1\big| \le \mu\big\}, \qquad \mathcal{O} := \{|k| \le 3/2\} \setminus \mathcal{T}.
\]
For the frozen equation $v_s = L_f v + G$: on modes with $\sigma_f(k) > h$, integrate the growing component backwards from $0$ and the remaining components forwards from $s_e$; on modes with $\sigma_f(k) \le h$, integrate the entire mode forwards from $s_e$. Divide every kernel by $\Omega(s)/\Omega(u) = e^{h(s-u)}$.
\begin{itemize}
\item On $\mathcal{T}$: by \eqref{eq:upper-evol}--\eqref{eq:near-crit-evol} (and Section~\ref{sec:first_shear} on $\mathbb{T}^2$), each weighted integral kernel has norm at most $C(1 + S)$ (since $e^{(\sigma_f - h)(s-u)} \le 1$ in the chosen direction, with no division by $|\sigma_f - h|$). Integrating over $J$ of length $S = (\log Q)^2 / h \asymp L^{a_\beta}(\log L)^4$ gives a bound $C(1+S)^2 \le L^{2a_\beta + 1/2}$ for large $L$.
\item On $\mathcal{O}$: near $|k| = 1$, $||k|-1| > \mu$ gives $|\lambda_c - \kappa| \ge c\mu$ by \eqref{eq:lambda-f}, so \eqref{eq:upper-evol}--\eqref{eq:near-crit-evol} yield kernel norm $\le C\mu^{-1/2} = C L^{a_\beta/2}$ and time-integrated cost $\le C S \mu^{-1/2} \le L^{\frac{3}{2}a_\beta + 1/2}$. Near $k = 0$, by Corollary~\ref{cor:semigroup} ($\sigma(\kappa,0) \asymp \kappa^{1+\beta}$):
  \begin{itemize}
  \item if $\sigma_f(k) > h$, then $|k| \ge c_\beta \mu^{\frac{1}{1+\beta}}$, so $\|P_\pm\| \le C|k|^{-1} \le C_\beta L^{\frac{a_\beta}{1+\beta}}$ and time integration costs at most $C_\beta S L^{\frac{a_\beta}{1+\beta}} \le L^{b_\beta}$;
  \item if $\sigma_f(k) \le h$, then $|k| \le C_\beta \mu^{\frac{1}{1+\beta}}$, so \eqref{eq:small-k-evol} gives kernel norm $\le C_\beta(1 + S\kappa^\beta)$ and time integration costs at most
  \[
  C_\beta S\big(1 + S\mu^{\frac{\beta}{1+\beta}}\big) \le C_\beta S^2 L^{-\frac{\beta a_\beta}{1+\beta}} \le L^{2a_\beta - \frac{\beta a_\beta}{1+\beta} + 1/2} = L^{b_\beta},
  \]
  \end{itemize}
  where $b_\beta := a_\beta\big(1 + \frac{1}{1+\beta}\big) + \frac{1}{2}$ (since $1 + \frac{1}{1+\beta} > \frac{3}{2}$ for $0 < \beta < 1$, the $k \approx 0$ bound dominates).
\end{itemize}
Summarizing, the frozen solution operators on $\|\cdot\|_{\Omega, L^2; J}$ have norms bounded by
\begin{equation}
\label{eq:BT-BO}
B_{\mathcal{T}} := L^{2a_\beta + 1/2} \quad \text{on } \mathcal{T}, \qquad B_{\mathcal{O}} := L^{b_\beta} = L^{a_\beta\left(1+\frac{1}{1+\beta}\right) + \frac{1}{2}} \quad \text{on } \mathcal{O}.
\end{equation}

\emph{Step 3: High frequencies and $\mathcal{T}$--$\mathcal{O}$ contraction.} On $|k| > 3/2$, include $-P_H(c\partial_x P_H v)$ in the high-frequency operator using the frozen positive energy $\sum_{|k|>3/2}\langle v_k, \mathcal{B}_{f,k} v_k\rangle = \langle P_H v, |U| P_H v\rangle - \langle \varphi P_H v, \mathcal{G}_{H,f}(\varphi P_H v)\rangle \asymp \|P_H v\|_{L^2}^2$, where $\mathcal{G}_{H,f} := P_H T_{0,f} P_H$. As in Lemma~\ref{lem:high_freq} (via horizontal integration by parts on $\mathcal{G}_{H,f}$), the transport commutator costs logarithmic rate $C_\beta\|c\|_{C^1} \le C_\beta r_0 = o(h)$ uniformly in $N$, which is absorbed by $\Omega$, giving a weighted high-frequency bound $C/h \le B_{\mathcal{O}}$.

Let $T_1 := \|P_{\mathcal{T}} v\|_{\Omega, L^2; J}$, $T_2 := \|P_{\mathcal{O}} v\|_{\Omega, L^2; J} + \|P_H v\|_{\Omega, L^2; J}$, and $\mathcal{I} := \|j\varphi f_I\|_2 + \|j\varphi F\|_{\Omega, L^2; J}$. Because a frequency shift by $\pm 1$ cannot map $\mathcal{T}$ into itself, the coupled system reads
\begin{equation}
\label{eq:T1T2-sys}
T_1 \le C_\beta B_{\mathcal{T}}\Big(\mathcal{I} + L^{-(2a_\beta + 4)} T_1 + r_0 T_2\Big), \qquad T_2 \le C_\beta B_{\mathcal{O}}\Big(\mathcal{I} + r_0 T_1 + r_0 T_2\Big).
\end{equation}
Check the three contraction products using $a_\beta = \lceil 10(1+\beta)/\beta \rceil$ and $r_0 = L^{2-2a_\beta}$:
\begin{align*}
B_{\mathcal{O}} r_0 &= L^{a_\beta\left(1+\frac{1}{1+\beta}\right)+\frac{1}{2} + 2 - 2a_\beta} = L^{\frac{5}{2} - a_\beta\frac{\beta}{1+\beta}} \le L^{-7.5} \to 0,\\
B_{\mathcal{T}} B_{\mathcal{O}} r_0^2 &= L^{(2a_\beta + \frac{1}{2}) + \left(a_\beta\left(1+\frac{1}{1+\beta}\right)+\frac{1}{2}\right) + 4 - 4a_\beta} = L^{5 - a_\beta\frac{\beta}{1+\beta}} \le L^{-5} \to 0,\\
B_{\mathcal{T}} L^{-(2a_\beta + 4)} &= L^{-3.5} \to 0.
\end{align*}
Solving the second inequality for $T_2$ by contraction and substituting into the first yields a strict contraction for $T_1$, proving existence, uniqueness, and $T_1 + T_2 \le C_\beta L^{2a_\beta + 1/2}\mathcal{I}$. The missing initial data is $a = v(s_e) - j\varphi f_I \in \operatorname{Ran}\mathcal{P}$, which obeys the identical bound without applying $\mathcal{P}$, proving \eqref{eq:J-L2}.

\emph{Step 4: Graph recovery and $H^m$ bootstrap.} With the initial trace $f(s_e) = f_I + \mathcal{Z} a \in H^m$ fixed, forward solution of \eqref{eq:J-bvp} yields a unique $f \in L^\infty(J, H^m) \cap C(J, H^{m-1})$ with $j\varphi f = v$. Set $\mathcal{I}_m := \|f_I\|_{H^m} + \|F\|_{\Omega, H^m; J}$ and $X_m := \|f\|_{\Omega, H^m; J}$. On $P_l$, all horizontal derivatives of $v$ are bounded directly by \eqref{eq:J-L2}. Differentiating the high-frequency equation horizontally up to $m$ times and using the high-frequency energy (with $\|[\partial_x^i, c_r]\partial_x v\|_2 \le C_m\|c_r\|_{H^m}\|f\|_{H^m}$ and $r_0 = o(h)$) gives
\begin{equation}
\label{eq:v-Hxm}
\|v\|_{\Omega, H_x^m L_y^2; J} \le L^{C_m}\big(\mathcal{I}_m + L^{-P_m} X_m\big).
\end{equation}
Finally, write the unweighted equation \eqref{eq:J-bvp} as
\begin{equation}
\label{eq:unweighted-J}
f_s + (\lambda_f U + c) f_x = \lambda_f \partial_x T_{0,f}(\varphi v) + R_0 f + F,
\end{equation}
where $R_0$ has norm at most $C_m r_0$ on derivatives of total order $\le m$ with at most $j$ vertical derivatives (by Lemma~\ref{lem:kernel_est}). For $j = 0$ (horizontal derivatives only), $\lambda_f \partial_x T_{0,f}(\varphi v)$ is bounded by \eqref{eq:v-Hxm} and \eqref{eq:kG-strip}. For $j \ge 1$, applying \eqref{eq:dy-kG} mode by mode with $\kappa = \lambda_f|k|$ and $\kappa^\beta \le C_\beta(1 + |k|)$ gives
\[
\|\partial_y^j \partial_x^i \lambda_f \partial_x T_{0,f}(pf)\|_{L^2} \le C_\beta\Big(\|\partial_y^{j-1}\partial_x^{i+1}(pf)\|_{L^2} + \|\partial_y^{j-1}\partial_x^i(pf)\|_{L^2}\Big),
\]
using strictly fewer vertical derivatives at total order $\le i + j$. Commutators with $\lambda_f U$ also lower the vertical derivative count, commutators with $c - c_r$ cost $C_m r_0$ at vertical order $\le j$, and commutators with $c_r$ cost $C_m L^{-P_m} X_m$. Because $\|\partial_x c\|_\infty = o(h)$, the weighted transport estimate costs $C/h = O(L^{a_\beta})$. Inducting on $j = 0, 1, \dots, m$ (absorbing $C_m r_0 / h = O(L^{2 - a_\beta}) \ll 1$ at each step) gives $X_m \le L^{C_m}(\mathcal{I}_m + L^{-P_m} X_m)$. Taking $P_m$ sufficiently large proves \eqref{eq:J-Hm}.
\end{proof}

\section{Joining the two intervals and solving the nonlinear equation}\label{sec:nonlinear}

We apply the linear estimates of Sections~\ref{sec:crossing} and~\ref{sec:last-interval} twice: first on the short period $N = 1$ with the exact time-dependent shear and no exterior field (yielding $Z_p$ and also proving Proposition~\ref{prop:first_strip}), and then in Section~\ref{sec:return} on the long cylinder of period $2\pi N$ after subtracting the slowly varying solution of Section~\ref{sec:slow_part}. In this section $m \ge 8$ is fixed.

\subsection{Matching the trace at $s_e$}\label{subsec:join-IJ}

Take $A_+ = \{k \in N^{-1}\mathbb{Z} : \sigma_f(k) > h\}$ as in Section~\ref{subsec:interval-J}, with the associated projection $\mathcal{P}$ and graph lift $\mathcal{Z}$. On $I = [s_0, s_e]$ consider the linear equation \eqref{eq:I-full} under the hypotheses of Lemma~\ref{lem:high_freq}, and on $J = [s_e, 0]$ consider the evolution equation in \eqref{eq:J-bvp} under the hypotheses of Proposition~\ref{prop:linear_J}. Define the combined time weight on $[s_0, 0]$ by
\begin{equation}\label{eq:Wstar}
W_*(s) := \begin{cases}
\omega(s), & s \in I,\\
\Omega(s), & s \in J,
\end{cases}
\end{equation}
noting that $\omega(s_e) = \Omega(s_e) = 1$.

\begin{lemma}[Joined linear solver on $I \cup J$]\label{lem:join_IJ}
Fix an integer $m \ge 8$. Under the hypotheses of Lemma~\ref{lem:high_freq} on $I$ and Proposition~\ref{prop:linear_J} on $J$, for $L$ sufficiently large (depending on $m$ and $\beta$) and any source $F \in L^\infty([s_0,0]; H^m)$ there exists a linear choice of solution $f \in L^\infty([s_0,0]; H^m) \cap C([s_0,0]; H^{m-1})$, continuous across $s_e$, satisfying $\mathcal{P}(j\varphi f(0)) = 0$ and
\begin{equation}\label{eq:join_bound}
\|f\|_{W_*, H^m; [s_0,0]} \le Q^{C_m} \|F\|_{W_*, H^m; [s_0,0]},
\end{equation}
with constants independent of $N \ge 1$. The same choice of solution operator satisfies \eqref{eq:join_bound} at order $m - 1$.
\end{lemma}

\begin{proof}
For each $a \in \operatorname{Ran}\mathcal{P}$, solve \eqref{eq:I-full} on $I$ via Lemma~\ref{lem:high_freq} with trace datum $\mathcal{P}(j\varphi f(s_e)) = a$. Since $j\varphi \mathcal{Z} a = a$, the trace at $s_e$ decomposes as $f(s_e) = \mathcal{Z} a + f_I(a)$, where $\mathcal{P}(j\varphi f_I(a)) = 0$ and the trace estimate \eqref{eq:I-trace} of Lemma~\ref{lem:high_freq} yields
\[
\|f_I(0)\|_{H^m} \le Q^{C_m}\|F\|_{\omega, H^m; I}, \qquad
\|f_I(a) - f_I(0)\|_{H^m} \le \frac{L^{C_m}}{Q}\|a\|_{L^2}.
\]
Feed $f_I(a)$ as the prescribed part of the initial datum in Proposition~\ref{prop:linear_J} on $J$, and denote by $b(a) \in \operatorname{Ran}\mathcal{P}$ the unique missing component produced by Proposition~\ref{prop:linear_J}. By \eqref{eq:J-L2}, the affine map $a \mapsto b(a)$ on $\operatorname{Ran}\mathcal{P}$ has linear part of $L^2$-operator norm at most
\[
C_\beta L^{2 a_\beta + 1/2} \cdot \frac{L^{C_m}}{Q} \le \frac{1}{2}
\]
for $L$ sufficiently large (since $L^C = o(Q)$ by \eqref{eq:hierarchy}). Hence there is a unique fixed point $a = b(a)$ depending linearly on $F$, with $\|a\|_{L^2} \le Q^{C'_m}\|F\|_{W_*, H^m}$. For this $a$, the traces from $I$ and $J$ agree as graphs at $s_e$: both equal $\mathcal{Z} a + f_I(a)$. Applying \eqref{eq:I-bound} and \eqref{eq:J-Hm} gives \eqref{eq:join_bound}. Because both Lemma~\ref{lem:high_freq} and Proposition~\ref{prop:linear_J} use the same solution prescription at orders $m$ and $m - 1$, the fixed point $a$ is identical at order $m - 1$ and satisfies \eqref{eq:join_bound} there as well.
\end{proof}

\subsection{The nonlinear iteration}\label{subsec:iteration}

Fix a smooth reference graph $Z$ on an interval ($I$, $J$, or $I \cup J$), and set $F_Z := \mathcal{F}(Z) - Z_s$. To find a correction $f$ such that $Z + f$ solves \eqref{eq:graph-evol}, we separate the quasilinear transport term as in \eqref{eq:F-split} and iterate
\begin{equation}\label{eq:picard}
f_s = \mathcal{F}'(Z) f - c(u) f_x + F_Z + \mathcal{Q}_Z(u), \qquad c(u) := \lambda\big(A_{Z+u} - A_Z\big),
\end{equation}
solving linearly for $f$ given an approximation $u$. At a fixed point $f = u$, \eqref{eq:F-split} ensures that $(Z+f)_s = \mathcal{F}(Z+f)$, while the highest-order derivative in $f$ remains a real transport term handled inside the linear solver.

On $I$, we consider references and fields satisfying, for every fixed $P > 0$,
\begin{equation}\label{eq:I_ref_small}
\sup_I \Big(\|Z\|_{C^{m+2}} + \|\Phi\|_{C^{m+2}} + |\widehat{B} - B|\Big) \le C_{m,P} Q^{-P},
\end{equation}
and when the cutoff kernel $K_{\beta,d}$ is used we require $d^{-\beta} \le C_{m,P} Q^{-P}$ as well (which holds automatically by \eqref{eq:lengths} and \eqref{eq:hierarchy}). By Lemmas~\ref{lem:lin_graph} and~\ref{lem:kernel_est} and Remark~\ref{rem:lambda-dependence}, $\mathcal{F}'(Z) = L_{\lambda,B} - c_{\mathrm{sm}}\partial_x + R$ satisfies the hypotheses of Lemma~\ref{lem:high_freq}: we set $c_{\mathrm{sm}} := \lambda(A_Z - U_B)$ and collect multiplication by $-\lambda(A_Z)_x$, the divergence $(\lambda\partial_x\Phi_1 + \partial_Y\Phi_2)(x,y+Z)$, and the differentiated potential difference $\lambda\partial_x(T_Z - T_0)(p\,\cdot)$ into $R$, all bounded by $Q^{-P}$ for any fixed $P$ since $\lambda \le Q^{3000/\beta}$ and $|\widehat{B}| \le Q^{1500}$ cost only fixed powers of $Q$. The rough transport coefficient is $c_r = c(u)$. On $J$, we assume \eqref{eq:ref-J} (with $d^{-\beta} \le L^{-(2a_\beta + 4)}$ in the cutoff case) and set $c_r = c(u)$ in Proposition~\ref{prop:linear_J}. By Remark~\ref{rem:lambda-dependence}, \eqref{eq:Q-bounds} holds with constants $Q^{C_m}$ on $I$ and $C_m$ on $J$.

We summarize the contraction in a unified form covering $I$, $J$, and $I \cup J$. Let $\omega_0$ be the time weight of the relevant linear estimate ($\omega$, $\Omega$ or a constant multiple of $\Omega$, or $W_*$), set $M_0 := \max \omega_0$, and write $X_i(g) := \|g\|_{\omega_0, H^i}$. Let $K_m \ge 1$ be a common upper bound for the linear solution constants at orders $m, m - 1$ and the nonlinear constants in \eqref{eq:Q-bounds}; thus $K_m \le Q^{C_m}$ whenever $I$ is involved and $K_m \le L^{C_m}$ on $J$ alone. Let $d_0$ bound $X_m(F_Z)$ plus the norm of any prescribed trace datum divided by $\omega_0$ at its endpoint.

Choose $b > 0$ so small that $M_0 b$ lies inside the convergence radius of the multilinear expansions of Section~\ref{subsec:kernel-bounds} (an inverse power of $Q$ when $I$ is used, and a fixed constant on $J$ alone). On the ball $X_m(u) \le b$, \eqref{eq:Q-bounds} gives
\[
\sup_s \|c(u)\|_{H^m} \le K_m M_0 b, \qquad X_m\big(\mathcal{Q}_Z(u)\big) \le K_m M_0 b^2.
\]
Require $K_m M_0 b$ to lie below the smallness threshold for $c_r$ in Lemma~\ref{lem:high_freq} (on $I$) and Proposition~\ref{prop:linear_J} (on $J$). Then \eqref{eq:picard} maps the ball $\{X_m(u) \le b\}$ into itself whenever $K_m d_0 \le b/2$ and $K_m^2 M_0 b \le 1/2$. Given two inputs $u, \tilde{u}$ in the ball producing $f, \tilde{f}$, subtracting their equations yields the same linear operator with coefficient $c(u)$ and extra source
\[
\mathcal{Q}_Z(u) - \mathcal{Q}_Z(\tilde{u}) - \big(c(u) - c(\tilde{u})\big)\tilde{f}_x.
\]
By Remark~\ref{rem:lambda-dependence} and the Sobolev product estimate at order $m - 1$ (using only $m$ derivatives of $\tilde{f}$), this source has $X_{m-1}$-norm at most $C_m K_m M_0 b\, X_{m-1}(u - \tilde{u})$.

To verify that the same linear solution operator applies to differences: on the low modes of $I$, Lemma~\ref{lem:high_freq} applies the fixed right inverse of Proposition~\ref{prop:crossing} to the sum of the sources and prescribed projection, so subtracting two linear identities produces the same choice for the difference; on the high modes of $I$ and on all of $J$, the linear solution is unique, and in Lemma~\ref{lem:join_IJ} the difference traces satisfy the same matching condition $a = b(a)$. Hence the linear bound at order $m - 1$ applies to $f - \tilde{f}$ and gives
\[
X_{m-1}(f - \tilde{f}) \le C_m K_m^2 M_0 b\, X_{m-1}(u - \tilde{u}) \le \frac{1}{2} X_{m-1}(u - \tilde{u})
\]
for $K_m^2 M_0 b$ sufficiently small. Starting from $u^{(0)} = 0$, the iterates $u^{(k)}$ remain in $\{X_m \le b\}$ and converge strongly in $C(H^{m-1})$ (since $\omega_0$ is bounded above and below by positive constants at fixed $L$). By weak compactness of balls in $H^m$ at each time $s$, the limit $f$ satisfies $X_m(f) \le b$ (including at endpoints), solves \eqref{eq:graph-evol} for $Z + f$ (strongly in $H^{m-2}$), and inherits the boundary/trace conditions by strong convergence in $H^{m-1}$.

\subsection{Continuous dependence on histories}\label{subsec:cont-dep}

To apply Schauder's fixed-point theorem in Section~\ref{sec:fixed_point}, we verify that each application of \eqref{eq:picard} depends continuously on the given histories at fixed $L$ and $N$ on any compact set of admissible inputs (constants in this subsection may depend on $L, N$). Rescaling each time interval affinely to $[0,1]$ multiplies the generator and source by the interval length, which varies continuously.

Suppose the reference graphs $Z$, exterior fields $\Phi$, coefficients $(\lambda, B, \widehat{B})$, and residuals $F_Z$ converge in the smooth/uniform norms (uniformly in time, with $F_Z$ converging in $L^\infty(H^{m-1})$), and let $u$ vary in a family uniformly bounded in $X_m$ and converging in $C(H^{m-1})$. By Remark~\ref{rem:lambda-dependence} (since $\lambda$ stays in a compact subinterval of $(0,\infty)$ at fixed $L$), $c(u)$ converges uniformly in $H^{m-1}$, and the zero-order operators in $\mathcal{F}'(Z)$ converge in operator norm on $H^{m-1}$ (for the differentiated flat potential $\lambda\partial_x T_0$ at fixed period $2\pi N$, the logarithmic $\lambda$-derivative of $i\lambda k (\lambda^2 k^2 + \xi^2)^{-1+\beta/2}$ is bounded uniformly on $L^2(E)$; for $\partial_x(T_Z - T_0)$, differentiate the convergent multilinear expansion of Lemma~\ref{lem:kernel_est} in $\lambda$).
\begin{itemize}
\item On $J$, subtracting two instances of \eqref{eq:J-bvp} puts the difference of coefficients acting on a solution uniformly bounded in $H^m$ into the source in $H^{m-1}$; Proposition~\ref{prop:linear_J} at order $m - 1$ immediately yields convergence of the solution and its missing component in $C(H^{m-1})$ and $L^2$.
\item On $I$, recall the Neumann series proof of Lemma~\ref{lem:high_freq}: the low-frequency inverse of Proposition~\ref{prop:crossing} is continuous by construction, the forward high-frequency equation satisfies the same difference bound in $H^{m-1}$ as on $J$, and each finite partial sum of the uniformly convergent Neumann series is bounded in $H^m$ and continuous in $H^{m-1}$. The matching contraction $a = b(a)$ in Lemma~\ref{lem:join_IJ} is likewise uniform and preserves continuity.
\end{itemize}
By induction on the iteration index $k$ starting from $u^{(0)} = 0$, every iterate $u^{(k)}$ is uniformly bounded in $X_m$ and depends continuously on the histories in $C(H^{m-1})$. Since the convergence $u^{(k)} \to f$ is uniform in $C(H^{m-1})$ across the compact family of histories, the fixed point $f$ depends continuously on the histories in $C(H^{m-1})$ (and hence in any fixed $C^i$ norm, together with $f_s$ via \eqref{eq:graph-evol}, upon choosing $m$ sufficiently large).

\subsection{The short-period growing wave $Z_p$}\label{subsec:short-period}

We now construct the exact periodic wave $Z_p$ on the short cylinder $N = 1$, using the full velocity operator, $\Phi = 0$, and the exact functions $\lambda(s), \widehat{B}(s)$ on $[s_0, 0]$. For every fixed $m \ge 8$, taking $L$ sufficiently large yields a real-valued odd solution $Z_p$ of \eqref{eq:graph-evol} on $[s_0, 0]$ satisfying
\begin{align}
\|Z_p\|_{\omega, H^m; I} &\le Q^{C_m} r_e, \qquad r_e := r(s_e) = L^{2 - 2 a_\beta} e^{-(\log Q)^2}, \label{eq:Zp_I}\\
\|Z_p(s) - r(s) Z_1\|_{H^m} &\le L^{-10} r(s) \qquad (s \in J), \label{eq:Zp_J}
\end{align}
depending continuously on the admissible histories $(\lambda, B, \widehat{B})$.

On $I$, take $Z \equiv 0$ in \eqref{eq:picard} and $A_+ = \{-1, 1\}$ in Lemma~\ref{lem:high_freq}, prescribing the growing trace projection $\mathcal{P}(j\varphi Z_p(s_e)) = r_e\, j\varphi Z_1$ (valid since $\sigma_f(\pm 1) = h$, and its lift is $\mathcal{Z}(r_e j\varphi Z_1) = r_e Z_1$). We have $F_Z = 0$, $|\widehat{B} - B| \le e^{-l^{1/10}/2} \ll Q^{-P}$ for every fixed $P$, and $r_e \ll Q^{-P}$ by \eqref{eq:hierarchy}. Running the iteration of Section~\ref{subsec:iteration} with $\omega_0 = \omega$, $M_0 = 1$, $d_0 = C r_e$, and $b = Q^{C_m} r_e$ (preserving reality and oddness since every linear step commutes with them) proves \eqref{eq:Zp_I}. Moreover, the trace estimate \eqref{eq:I-trace} of Lemma~\ref{lem:high_freq} gives
\begin{equation}\label{eq:Zp_trace}
\|Z_p(s_e) - r_e Z_1\|_{H^m} \le \frac{L^{C_m}}{Q} r_e + Q^{C_m} r_e^2.
\end{equation}

On $J$, take $Z = Z^a$ from Lemma~\ref{lem:approx-solution} with accuracy exponent $A$ to be chosen. By \eqref{eq:Za-close}, $\|Z^a - r Z_1\|_{C^{m+2}} \le C_{m,A}(r_0^2 + r_0^3/\mu^2) \le C_{m,A} L^{6 - 4a_\beta} \ll L^{-(2a_\beta + 4)}$ (since $a_\beta \ge 21$), so $Z^a$ satisfies \eqref{eq:ref-J} with $Z^{(1)} = r Z_1$ and constants independent of $A$. Replacing $(\lambda_f, 0)$ in Lemma~\ref{lem:approx-solution} by the actual $(\lambda(s), \widehat{B}(s))$ adds a residual of at most $(L^{C_m}/Q) r(s)$ by \eqref{eq:terminal_J} and Remark~\ref{rem:lambda-dependence} (the flat shear has zero graph velocity for both parameter sets, supplying the factor $r(s)$). At $s = s_e$, \eqref{eq:Zp_trace} and \eqref{eq:Za-close} yield $\|Z_p(s_e) - Z^a(s_e)\|_{H^m} \le L^{-A} r_e$ for any fixed $A$ and large $L$ (as $r_e/\mu \ll Q^{-P}$). Run the iteration of Section~\ref{subsec:iteration} on $J$ with weight $\omega_0(s) = e^{h s} = e^{-(\log Q)^2}\Omega(s)$ ($M_0 = 1$, $\omega_0(s_e) = e^{-(\log Q)^2} = r_e/r_0$), initial datum $f_I = Z_p(s_e) - Z^a(s_e)$ (note $A_+ = \emptyset$ when $N = 1$, so there is no missing component), and $d_0 \le C L^{-A} r_0$. Since the linear constant $K_m \le L^{C_m}$ depends only on $m$ and $\beta$ (not on $A$), choosing $A > 4\max(C_m, P_m) + 24$ (accommodating the rough-transport threshold $P_m$ of Proposition~\ref{prop:linear_J}) and ball radius $b := L^{-A/2} r_0$ ensures $K_m d_0 \le b/2$, $K_m^2 M_0 b \le L^{2 C_m - A/2} r_0 \ll 1$, and $\|c(u)\|_{H^m} \ll L^{-P_m}$ for every fixed $m$, yielding a correction $f$ with $\|f(s)\|_{H^m} \le L^{-A/2} r(s) \le L^{-12} r(s)$ on $J$. Setting $Z_p := Z^a + f$ on $J$ agrees continuously with $Z_p$ at $s_e$ and satisfies \eqref{eq:Zp_J}.

\subsection{Proof of Proposition~\ref{prop:first_strip}}\label{subsec:proof-first-strip}

Take the square-torus shear profile $b = b_\alpha$ of Section~\ref{sec:first_shear} with $L = L_1$, $\lambda_f = 1$, $T = L_1^{a_\beta}$, and $s = t - T \in [-L_1^{a_\beta}, 0]$. Let $Z^a$ be the approximate wave of Lemma~\ref{lem:approx-solution} on $[-L_1^{a_\beta}, 0]$ with a large fixed accuracy exponent $A$, and define the fixed initial amplitude and scalar
\[
a_1 := \max b_\alpha - \min b_\alpha \asymp 1, \qquad
q_1^0 := \frac{\theta_{Z^a}(-L_1^{a_\beta}) - \min b_\alpha}{a_1}.
\]
Because $p$ is flat at $\partial E$, $q_1^0 : \mathbb{T}^2 \to [0,1]$ is smooth, centrally even, and equals $1$ on $|z_2| \le 4\gamma$ (by Section~\ref{sec:first_shear}, $b_\alpha$ is constant on $|y| \le 10\gamma$ and $\|Z^a\|_\infty \le C r_0 \ll \gamma$).

Given any continuous-in-time odd field $V$ with $\|V(t)\|_{C^i(\mathbb{T}^2)} \le C_i e^{-c_1 L_1}$, insert $\Phi = V$ into \eqref{eq:graph-evol}. This adds a residual $O_m(e^{-c_1 L_1})$ in $H^m$. Because $e^{hs} \in [e^{-1}, 1]$ on $[-L_1^{a_\beta}, 0]$ and $A_+ = \emptyset$ on $\mathbb{T}^2$ with $N = 1$, the iteration of Section~\ref{subsec:short-period} on $J = [-L_1^{a_\beta}, 0]$ with zero initial correction ($f(-L_1^{a_\beta}) = 0$) and $A > 4\max(C_m, P_m) + 24$, $b = L_1^{-A/2} r_0$ produces a unique real odd solution $Z$ of \eqref{eq:graph-evol} satisfying $\|Z(s) - r(s) Z_1\|_{H^m} \le L_1^{-10} r(s)$ for every required fixed order $m$, depending continuously on $V$.

Set $W_1(t,z) := (\theta_{Z(t-T)}(z) - \min b_\alpha)/a_1$. Since $U_\beta$ annihilates constants, $U_\beta \theta_Z = a_1 U_\beta W_1$, so dividing the transport equation for $\theta_Z$ by $a_1$ shows that $W_1$ solves \eqref{eq:first_strip} with $W_1(0) = q_1^0$, uniformly bounded gradient, and $W_1 = 1$ on $|z_2| \le 4\gamma$. Moreover, because $q_1^0 \in C^\infty(\mathbb{T}^2)$, $V \in C([0,T]; C^\infty(\mathbb{T}^2))$, and $\nabla W_1$ is uniformly bounded on $[0,T]$, the identical Gr\"onwall commutator estimate of Lemma~\ref{lem:lwp} applied to \eqref{eq:first_strip} propagates $H^k(\mathbb{T}^2)$ regularity for every integer $k \ge 4$, so $W_1 \in C([0,T]; C^\infty(\mathbb{T}^2))$ (and hence $W_1 \in C^1([0,T]; C^\infty(\mathbb{T}^2))$ directly from \eqref{eq:first_strip}). On $|z_2| \le 3\gamma$, the flat shear has zero vertical velocity and $\theta_Z - b_\alpha$ is supported at vertical distance $\ge 4\gamma$ from $|z_2| \le 3\gamma$, so $|(a_1 U_\beta W_1 + V)_2| \le C_\beta (r(s) + e^{-c_1 L_1})$; integrating over $t \in [0, L_1^{a_\beta}]$ yields $O_\beta(L_1^{a_\beta} r_0) = O_\beta(L_1^{2 - a_\beta}) \ll \gamma/4$. By \eqref{eq:A21-sign} and the separation of $\operatorname{supp}(\theta_Z - b_\alpha)$ from the origin, $A_1(t) = a_1 D U_\beta W_1(t,0) = D U_\beta \theta_Z(t,0)$ satisfies
\[
\begin{gathered}
(A_1)_{12} = U_\alpha'(0) + O_\beta(r(s)), \qquad
(A_1)_{11} = O_\beta(r(s)), \\
(A_1)_{21} = r(s) G_1^{(\beta)}(p F)(0) + O_\beta\big(r(s) L_1^{-10} + r(s)^2\big),
\end{gathered}
\]
which implies \eqref{eq:A_bounds} via \eqref{eq:pos-origin} and Section~\ref{sec:first_shear}. Finally, \eqref{eq:graph-evol} gives $\|Z_s\|_{C^1} \le C_\beta r_0 = C_\beta L_1^{2 - 2a_\beta}$; differentiating the separated integral $\int_{\mathbb{T}^2} (D k_\beta)(-z)(\theta_Z - b_\alpha)\,dz$ in $t$ (no time derivative of $V$ enters) gives $|\partial_t A_1| \le C_\beta L_1^{2 - 2a_\beta}$, and continuous dependence on $V$ follows from Section~\ref{subsec:cont-dep}. This completes the proof of Proposition~\ref{prop:first_strip}. \qed

\section{The slowly varying part of the solution}\label{sec:slow_part}

We now incorporate the exterior fields $V_0, V_1$ of \eqref{eq:V_bounds}. While $V_1$ is exponentially small in $L$ (hence smaller even than $\omega(s_0) = e^{-\alpha_0 L}$), the field $V_0$ has size $D^{-\frac{9}{10}\beta}$, which is much larger than $\omega(s_0)$, yet varies slowly on the scale $d$ of the cutoff kernel. We therefore construct an approximate slowly varying solution driven by $V_0$ alone (with no growing wave) and subtract it before invoking the weighted linear solver on $I \cup J$.

Throughout Sections~\ref{sec:slow_part} and~\ref{sec:return} we use the compactly supported strip profile $b$ of Section~\ref{subsec:strip-profile} and the cutoff velocity operator $K_{\beta,d}$, and all $C^m$ norms of time-dependent graphs and vector fields denote spatial $C^m$ norms taken uniformly in time. Set
\begin{equation}\label{eq:Mprime_N}
\mathsf{M}' := Q^{10001}, \qquad N := \left\lceil Q^{\lceil 3000/\beta \rceil + 2000} D \right\rceil.
\end{equation}
Since $\lambda(t) \le \lambda(t_0) = Q^{3000/\beta}$ for all $t \in [t_0, T]$, the physical horizontal period $2\pi N / \lambda(t)$ is at least $2\pi Q^{1000} R_b \gg R_b$ on $[t_0, T]$, while by \eqref{eq:hierarchy} we have $N \le D^{1.01}$ and hence $\sqrt{N} \le D^{0.51}$.

\begin{lemma}[Slowly varying cutoff-cylinder solution]\label{lem:cutoff_cyl}
Fix any integer $m \ge 8$, and let $\mathsf{M}' = Q^{10001}$ and $N = \lceil Q^{\lceil 3000/\beta\rceil + 2000} D\rceil$ as in \eqref{eq:Mprime_N} (so $2\pi N / \lambda(t) \gg R_b$ on $[t_0, T]$). For $L$ sufficiently large (depending on $m$ and $\beta$), there exist an odd vector field $V^e(t,X,Y)$ on $\mathbb{R}^2$ for $0 \le t \le T$ (applied on $[0, t_0]$ and periodized to $\Phi$ on $[t_0, T]$), and an odd vector field $\Phi(s,x,Y)$ of period $2\pi N$ in $x$ for $s_0 \le s \le 0$, such that on $|X|, |Y| \le R_b/2$,
\begin{align}
V^e(t,X,Y) &= V_0(t,X,Y) + O(e^{-\mathsf{M}'}), \label{eq:Ve_match}\\
\nu(t)\,\Phi\big(s(t), \lambda(t) X, Y\big) &= V_0(t,X,Y) + O(e^{-\mathsf{M}'}), \label{eq:Phi_match}
\end{align}
with all spatial derivatives up to order $m$. Globally,
\begin{equation}\label{eq:Ve_Phi_bounds}
\|V^e\|_{C^m} + \|\Phi\|_{C^m} \le Q^{C_m/\beta} D^{-\frac{9}{10}\beta}, \qquad
\|\nabla_{X,Y} V^e\|_{C^m} + \|\nabla_{x,Y} \Phi\|_{C^m} \le Q^{C_m/\beta} D^{-1 - \frac{9}{10}\beta}.
\end{equation}
Furthermore, there exists a centrally even scalar $W_e(t,X,Y)$ on $\mathbb{R}^2$ for $0 \le t \le t_0$ with $W_e(0,X,Y) = b(Y)$, given by an odd graph $Z_e(t,X,y)$ via \eqref{eq:theta-Z}, such that
\begin{equation}\label{eq:We_eq}
\big(\mathcal{L}_M + (\nu K_{\beta,d} W_e + V^e) \cdot \nabla_{X,Y}\big) W_e = E_e, \qquad \|E_e\|_{C^m} \le e^{-\mathsf{M}'},
\end{equation}
and on $s_0 \le s \le 0$ there exists an odd graph $Z_b(s,x,y)$ of period $2\pi N$ in $x$ solving the cutoff graph equation \eqref{eq:graph-evol} (with prescribed field $\Phi$, shear $\widehat{B}$, and cutoff kernel $K_{\beta,d}$) up to
\begin{equation}\label{eq:Zb_bounds}
\|(Z_b)_s - \mathcal{F}(Z_b)\|_{C^m} \le e^{-\mathsf{M}'}, \qquad
\|Z_e\|_{C^m} + \|Z_b\|_{C^m} \le Q^{C_m/\beta} D^{-\frac{9}{10}\beta},
\end{equation}
and obeying the sharpened derivative and vertical-variation estimates
\begin{equation}\label{eq:Zb_grad_bounds}
\|\partial_x Z_b\|_{C^m} + \|\partial_y Z_b\|_{C^m}
+ \sup_{y_1, y_2 \in E} \big\|Z_b(\cdot,\cdot,y_1) - Z_b(\cdot,\cdot,y_2)\big\|_{C^m}
\le Q^{C_m/\beta} D^{-1 - \frac{9}{10}\beta}.
\end{equation}
At the joining time $t_0$, on $|X| \le R_b/2$,
\begin{equation}\label{eq:Zb_Ze_match}
Z_b\big(s_0, \lambda(t_0) X, y\big) = Z_e(t_0, X, y) + O(e^{-\mathsf{M}'}) \qquad \text{in } C^m.
\end{equation}
All objects depend continuously on the admissible histories $(M, b_0, V_0, V_1)$ on compact sets.
\end{lemma}

\begin{proof}
All Fourier cutoffs below are symmetric and therefore preserve reality and reflection symmetries.

\emph{Step 1: Gevrey Fourier truncation of $V_0$.}
Set $\widetilde{V}(t,X,Y) := V_0(t,X,Y)\,\varrho(X/(2 R_b))\,\varrho(Y/(2 R_b))$, extended by zero to $\mathbb{R}^2$. Since $R_b = D Q^{1000} > d$, \eqref{eq:varrho} and \eqref{eq:V_bounds} give $|\partial^\alpha \widetilde{V}| \le C^{n+1}(n!)^2 D^{-\frac{9}{10}\beta} d^{-n}$ for all $n = |\alpha| \ge 0$. Integrating by parts $n$ times in the variable with larger frequency and choosing $n \asymp \sqrt{d(|\xi| + |\eta|)}$ yields
\begin{equation}\label{eq:Vtilde_fourier}
\big|\widehat{\widetilde{V}}(t,\xi,\eta)\big| \le C D^{-\frac{9}{10}\beta} R_b^2 \exp\!\Big(-c\sqrt{d(|\xi|+|\eta|)}\Big),
\end{equation}
and applying the same integration by parts to $\partial_{X,Y} \widetilde{V}$ gains an extra factor $d^{-1}$:
\begin{equation}\label{eq:dVtilde_fourier}
(|\xi| + |\eta|)\big|\widehat{\widetilde{V}}(t,\xi,\eta)\big| \le C D^{-\frac{9}{10}\beta} d^{-1} R_b^2 \exp\!\Big(-c\sqrt{d(|\xi|+|\eta|)}\Big).
\end{equation}
Define $V^e$ as the Fourier restriction of $\widetilde{V}$ to $|\xi|, |\eta| \le \Lambda_0 := Q^{40000}/D$. Since $\sqrt{d \Lambda_0} = Q^{15000}/10 \gg 10 \mathsf{M}'$, the discarded Fourier tail has norm at most $e^{-10 \mathsf{M}'}$ in every fixed number of derivatives, establishing \eqref{eq:Ve_match}. Integrating \eqref{eq:Vtilde_fourier}--\eqref{eq:dVtilde_fourier} gives Fourier $L^1$ norms bounded by $C D^{-\frac{9}{10}\beta} (R_b/d)^2 \le Q^C D^{-\frac{9}{10}\beta}$ for $V^e$, and by $Q^C D^{-1 - \frac{9}{10}\beta}$ for $\nabla_{X,Y} V^e$.

\emph{Step 2: Analytic-strip norm and cutoff potential expansion.}
For functions of $(X, y) \in \mathbb{R} \times E$ (or $2\pi N$-periodic functions of $x$, using Fourier series sums), define for $\rho \ge 0$ and integer $i \ge 2$ the algebra norm
\[
|Z|_{\rho, i} := \int_{\mathbb{R}} e^{\rho |\xi|} \|\widehat{Z}(\xi, \cdot)\|_{C^i(E)}\,\frac{d\xi}{2\pi}.
\]
Products satisfy $|Z_1 Z_2|_{\rho, i} \le C_i |Z_1|_{\rho, i} |Z_2|_{\rho, i}$, and convolution of Fourier transforms against a finite measure with finite $\rho$-exponential moment satisfies the same bound.

Let $\mathcal{D}_d(Z)(X,y)$ denote the streamfunction of $\theta_Z$ evaluated at $(X, y + Z(X,y))$, minus that of $b$ at $y$, computed with $G_{\beta,d}^{\mathrm{cut}}$ in $(X,Y)$. The self-induced right-hand side of the graph equation in $(X,Y)$ is $\partial_X \mathcal{D}_d(Z)$. Changing variables $Y' = y' + Z(X-r, y')$, integrating by parts vertically, and expanding in Taylor series gives the polarized degree-$n$ ($n \ge 1$) homogeneous term of $\mathcal{D}_d$:
\begin{equation}\label{eq:Dd_pol}
\frac{1}{n!} \iint b'(y')\,\partial_2^{n-1} G_{\beta,d}^{\mathrm{cut}}(r, y - y') \prod_{j=1}^n \big(Z_j(X,y) - Z_j(X-r, y')\big)\,dr\,dy'.
\end{equation}
Because $|y - y'|$ and the graph displacements stay bounded by $5 < d/2$, the vertical cutoff $\varrho((y-y')/d)$ equals $1$ identically throughout \eqref{eq:Dd_pol}, and the horizontal cutoff $\varrho(r/d)$ is never differentiated. We claim that whenever each $Z_j$ has horizontal frequencies $|\xi| \le 1$, \eqref{eq:Dd_pol} satisfies, for every $\rho \ge 0$,
\begin{equation}\label{eq:Dd_bound}
\big|\mathcal{D}_d^{(n)}(Z_1,\dots,Z_n)\big|_{\rho, i} \le C_i^{n+1} d^{1-\beta} \prod_{j=1}^n |Z_j|_{\rho, i}.
\end{equation}
Indeed, test on single horizontal frequencies $|\xi_j| \le 1$ and differentiate up to $i$ times in $y$ holding $y - y'$ fixed (using the bounded vertical extension of Section~\ref{subsec:graph-eq}). On $|(r, y-y')| \le 1$, each difference except possibly one has a spare vertical derivative and supplies a factor $C|(r, y-y')|$ (using $|1 - e^{-i\xi_j r}| \le |r|$), while $\frac{1}{n!}|\partial_2^{n-1} G_{\beta,d}^{\mathrm{cut}}| \le C_\beta^{n+1} |(r, y-y')|^{-n+1-\beta}$, leaving an integrable singularity $|(r,y-y')|^{-\beta}$ (or $|(r,y-y')|^{1-\beta}$). On $|r| \ge 1$, $|r| \le d$, the normalized kernel $\frac{1}{n!}\partial_2^{n-1} G_{\beta,d}^{\mathrm{cut}}$ decays at least as $C_\beta^{n+1} |r|^{-\beta}$ (for $n = 1$, $\int_1^d r^{-\beta}\,dr \le C_\beta d^{1-\beta}$; for $n \ge 2$, $\frac{1}{n!}|\partial_2^{n-1} G_{\beta,d}^{\mathrm{cut}}| \le C_\beta^{n+1} |r|^{-1-\beta}$ integrates to $O_\beta(1)$ uniformly in $d$). Summing or integrating the frequency convolution (with output frequency $\sum \xi_j$) establishes \eqref{eq:Dd_bound} for all $\rho \ge 0$. In the angle $x = \lambda X$, \eqref{eq:Dd_bound} holds whenever physical frequencies satisfy $\lambda |k| \le 1$, using the weight $e^{\rho|k|}$.

Moreover, for vertical variations and $\partial_y$-derivatives of $\partial_X \mathcal{D}_d(Z)$, the factor $d^{1-\beta}$ disappears completely: whenever $Z$ has horizontal frequencies $|\xi| \le 1$ and $|Z|_{\rho, i}$ is sufficiently small, we have uniformly in $d$,
\begin{equation}\label{eq:Dd_vert_unif}
\sup_{y_1, y_2 \in E} \big|\partial_X \mathcal{D}_d(Z)(\cdot, y_1) - \partial_X \mathcal{D}_d(Z)(\cdot, y_2)\big|_{\rho, 0}
+ \big|\partial_y \partial_X \mathcal{D}_d(Z)\big|_{\rho, i-1}
\le C_{\beta,i} |\partial_X Z|_{\rho, i}.
\end{equation}
Indeed, for $n \ge 2$ we already noted $|\partial_2^{n-1} G_{\beta,d}^{\mathrm{cut}}(r,v)| \le C_\beta^{n+1}(n-1)!\,|r|^{-2-\beta}$ on $|r| \ge 1$ (since $|\partial_2 G_\beta(r,v)| \le C_\beta |r|^{-2-\beta}$ for $|v| \le 6$), so \eqref{eq:Dd_pol} differentiated in $X$ has $O_\beta(1)$ kernel integral uniformly in $d$. For $n = 1$, because $\int_E b'(y')\,dy' = 0$ by compact support of $b$, we rewrite
\[
\begin{aligned}
\partial_X \mathcal{D}_d^{(1)}(Z)(X,y)
&= \partial_X Z(X,y) \iint b'(y')\big(G_{\beta,d}^{\mathrm{cut}}(r,y-y') - G_{\beta,d}^{\mathrm{cut}}(r,0)\big)\,dr\,dy' \\
&\qquad - \iint b'(y') G_{\beta,d}^{\mathrm{cut}}(r,y-y')\,\partial_X Z(X-r,y')\,dr\,dy'.
\end{aligned}
\]
In the first term, $|G_{\beta,d}^{\mathrm{cut}}(r,y-y') - G_{\beta,d}^{\mathrm{cut}}(r,0)| \le C_\beta |r|^{-2-\beta}$ on $|r| \ge 1$ integrates to $O_\beta(1)$ uniformly in $d$. In the second term, applying $\partial_y$ (or taking the difference between $y_1, y_2 \in E$) hits only $G_{\beta,d}^{\mathrm{cut}}(r, y-y')$: on $|r| \ge 1$, $|\partial_2 G_{\beta,d}^{\mathrm{cut}}(r,v)| \le C_\beta |r|^{-2-\beta}$ integrates to $O_\beta(1)$ uniformly in $d$, while on $|r| \le 1$, using $\partial_y G_{\beta,d}^{\mathrm{cut}}(r,y-y') = -\partial_{y'} G_{\beta,d}^{\mathrm{cut}}(r,y-y')$ and integrating by parts in $y'$ (with no boundary terms since $b'$ is flat at $\partial E$) leaves $G_{\beta,d}^{\mathrm{cut}} \in L^1(B_1)$. This proves \eqref{eq:Dd_vert_unif} (and its $x = \lambda X$ version for $\lambda\partial_x \mathcal{D}_d(Z)$ when $\lambda |k| \le 1$).

\emph{Step 3: Solving before $t_0$.}
In $(t,X,y)$ variables, the graph equation driven by $V^e$ is
\begin{equation}\label{eq:Ze_pde}
(\partial_t + 2\chi X \partial_X) Z = \mathcal{G}_t(Z) := -b_*(y + Z)\partial_X Z + \nu \partial_X \mathcal{D}_d(Z) + V_2^e(t,X,y+Z) - V_1^e(t,X,y+Z)\partial_X Z.
\end{equation}
Put $\Lambda_1 := Q^{60000}/D$ and $\rho(t) := D Q^{-42000} g(t)^2 / \max_{u \le t} g(u)^2$. Let $P_{\Lambda_1}$ project onto $|\xi| \le \Lambda_1$, and let $\mathcal{S}(t,u)$ be the dilation propagator for $\partial_t + 2\chi X\partial_X$, which sends frequency $\xi$ to $\xi g(u)^2/g(t)^2$ and preserves the Fourier $L^1$ norm. By \eqref{eq:M_hyp1}, $\rho(t) g(u)^2/g(t)^2 \le \rho(u)$ for $u \le t$, and $D Q^{-42000}/L^2 \le \rho(t) \le D Q^{-42000}$. Solve the projected integral equation
\begin{equation}\label{eq:Ze_int}
Z_e(t) = \int_0^t \mathcal{S}(t,u) P_{\Lambda_1} \mathcal{G}_u\big(Z_e(u)\big)\,du
\end{equation}
on the subspace of functions supported in horizontal frequencies $|\xi| \le L^2 \Lambda_1$ with norm $\sup_{[0,t_0]} |\cdot|_{\rho(t), i}$.

An input $\partial_X$ costs at most $L^2 \Lambda_1 \ll 1$, and a projected output $\partial_X$ costs at most $\Lambda_1$. By \eqref{eq:Dd_bound}, $\nu \partial_X \mathcal{D}_d$ has Lipschitz constant on a small fixed ball bounded by $C_i \nu \Lambda_1 d^{1-\beta} \le C_i Q^{60000} D^{-\beta} = o(1)$. For the composed fields $V^e(t,X,y+Z)$, expand $e^{i\eta Z}$ by its exponential series; since $\rho(t)\Lambda_0 \le Q^{-2000} \le 1$ and $|\eta| \le \Lambda_0 < 1$, Step~1 and the algebra property bound both the norm and Lipschitz constant of $V^e(\cdot, \cdot, y+Z)$ by $Q^{C_i} D^{-\frac{9}{10}\beta}$. Hence the time integral at $Z = 0$ has norm at most $Q^{C_i} D^{-\frac{9}{10}\beta}$, and the Lipschitz constant of \eqref{eq:Ze_int} is at most $Q^{C_i}(L^2 \Lambda_1 + \Lambda_1 d^{1-\beta} + D^{-\frac{9}{10}\beta}) = o(1)$. Banach's fixed-point theorem yields a unique solution $Z_e$ with $\sup_{[0,t_0]} |Z_e(t)|_{\rho(t), i} \le Q^{C_i} D^{-\frac{9}{10}\beta}$. Since $\mathcal{S}(t,u)$ is strongly continuous in Fourier $L^1(C^i(E))$ at fixed $L$, $Z_e$ satisfies $(\partial_t + 2\chi X\partial_X) Z_e = P_{\Lambda_1} \mathcal{G}_t(Z_e)$ pointwise.

Using half of the weight $\rho(t)$ to absorb any fixed number of horizontal derivatives (including $\partial_X$ in $\partial_X \mathcal{D}_d$, at cost $\rho(t)^{-1} d^{1-\beta} \le L^2 Q^{42000} D^{-\beta} = o(1)$), the remaining half on $|\xi| > \Lambda_1$ supplies $\exp(-\rho(t)\Lambda_1/2) \le \exp(-Q^{18000}/(2L^2)) \ll e^{-10 \mathsf{M}'}$, proving \eqref{eq:We_eq} for $W_e = \theta_{Z_e}$ upon taking $i$ sufficiently large. Moreover, absorbing one horizontal derivative into $\frac{1}{2}\rho(t)$ immediately gives
\begin{equation}\label{eq:dX_Ze}
|\partial_X Z_e(t)|_{\frac{1}{2}\rho(t), i} \le \frac{2}{\rho(t)} |Z_e(t)|_{\rho(t), i} \le Q^{C'_i} D^{-1 - \frac{9}{10}\beta}.
\end{equation}
Subtracting \eqref{eq:Ze_int} at any two labels $y_1, y_2 \in E$ (or differentiating \eqref{eq:Ze_int} in $y$), every term in $\mathcal{G}_u(Z_e)$ contributes at most $Q^{C'_i} D^{-1 - \frac{9}{10}\beta}$: the shear and $V_1^e \partial_X Z_e$ terms carry $\partial_X Z_e$ (bounded by \eqref{eq:dX_Ze}), the self-induced term $\nu\partial_X \mathcal{D}_d(Z_e)$ is bounded uniformly in $d$ by \eqref{eq:Dd_vert_unif} and \eqref{eq:dX_Ze}, and $V_2^e(X, y + Z_e)$ carries a vertical frequency factor $\eta$ (bounded by \eqref{eq:dVtilde_fourier}). Integrating in $u \in [0, t_0]$ yields
\begin{equation}\label{eq:Delta_Ze}
\sup_{y_1, y_2 \in E} \big|Z_e(t,\cdot,y_1) - Z_e(t,\cdot,y_2)\big|_{\frac{1}{2}\rho(t), 0}
+ |\partial_y Z_e(t)|_{\frac{1}{2}\rho(t), i-1}
\le Q^{C'_i} D^{-1 - \frac{9}{10}\beta}.
\end{equation}

\emph{Step 4: Periodization at $t_0$ and solving on $[s_0, 0]$.}
Multiply $Z_e(t_0, X, y)$ and $\nu(t)^{-1} V^e(t, X, Y)$ ($t \ge t_0$) by $\varrho(X/R_b)$, change variables to $x = \lambda(t) X$, extend $2\pi N$-periodically in $x$ (which fits well inside one period by \eqref{eq:Mprime_N}), and retain only horizontal frequencies $k \in N^{-1}\mathbb{Z}$ with $|k| \le \Lambda_2 := Q^{70000}/D$. Call the results $Z_i$ and $\Phi$, respectively. Since $\nu(t)^{-1} \le Q^{1500}$ on $[t_0, T]$, each single input frequency $\xi$ contributes to mode $k$ at most $C(\lambda R_b / N)\exp(-c\sqrt{R_b|\lambda k - \xi|})$ times its amplitude. On discarded modes $|k| > \Lambda_2$, we have $|\lambda k - \xi| \ge \frac{1}{2}\lambda |k|$ (since $|\xi| \le L^2 \Lambda_1$ and $\lambda \ge c > 0$) and $\sqrt{R_b \lambda \Lambda_2} \ge c Q^{35000} \gg 10 \mathsf{M}'$, so the tail is $O(e^{-10 \mathsf{M}'})$ in every fixed derivative, proving \eqref{eq:Phi_match} and matching $Z_i$ to $Z_e(t_0)$ on $|X| \le R_b/2$ up to $O(e^{-10 \mathsf{M}'})$. On retained modes, summing the prefactor costs at most $C \lambda R_b(\Lambda_2 + 1/N) \le Q^{C/\beta}$, giving Fourier-$L^1$ norms bounded by $Q^{C_i/\beta} D^{-\frac{9}{10}\beta}$ for $Z_i$ and $\Phi$, and by $Q^{C_i/\beta} D^{-1 - \frac{9}{10}\beta}$ for $\nabla_{x,Y}\Phi$ and $\sup_{y_1, y_2 \in E} |Z_i(\cdot, y_1) - Z_i(\cdot, y_2)|$ (using \eqref{eq:dVtilde_fourier} and \eqref{eq:Delta_Ze}). This completes \eqref{eq:Ve_Phi_bounds}.

Finally, on $[s_0, 0]$ solve the projected integral equation for $(Z_b)_s = P_{\Lambda_3} \mathcal{F}(Z_b)$, $Z_b(s_0) = Z_i$, with $\Lambda_3 := Q^{90000}/D$ and constant analytic weight $\rho_{\mathrm{late}} := D Q^{-72000}$ in the $x$-Fourier series. Here $\rho_{\mathrm{late}} \Lambda_2 \le Q^{-2000} \le 1$, and every retained physical frequency satisfies $\lambda |k| \le \lambda(t_0) \Lambda_3 = Q^{90000 + 3000/\beta}/D \ll 1$, so \eqref{eq:Dd_bound} applies with $\lambda \Lambda_3 d^{1-\beta} \le Q^{90000 + 3000/\beta} D^{-\beta} = o(1)$. Because $|s_0| \le Q^2$ and $\widehat{B} \le Q^{1500}$, the same contraction yields a unique solution $Z_b$ with $\sup_{[s_0, 0]} |Z_b(s)|_{\rho_{\mathrm{late}}, i} \le Q^{C_i/\beta} D^{-\frac{9}{10}\beta}$. The projection error costs $\exp(-\rho_{\mathrm{late}}\Lambda_3/2) = \exp(-Q^{18000}/2) \ll e^{-10 \mathsf{M}'}$, proving \eqref{eq:Zb_bounds} and \eqref{eq:Zb_Ze_match}. Exactly as in \eqref{eq:dX_Ze}--\eqref{eq:Delta_Ze}, absorbing $\partial_x$ into $\frac{1}{2}\rho_{\mathrm{late}}$ gives $|\partial_x Z_b|_{\frac{1}{2}\rho_{\mathrm{late}}, i} \le Q^{C'_i/\beta} D^{-1 - \frac{9}{10}\beta}$, and subtracting the $[s_0,0]$ integral equation at $y_1, y_2 \in E$ (and differentiating in $y$) using \eqref{eq:Ve_Phi_bounds}, \eqref{eq:Dd_vert_unif}, and the inherited bound on $Z_i$ from \eqref{eq:Delta_Ze} proves \eqref{eq:Zb_grad_bounds}.

Continuous dependence on compact sets of histories follows by iterating \eqref{eq:Ze_int} and its $[s_0,0]$ counterpart from zero: at fixed $L$, all frequency supports are bounded and dilations converge strongly in Fourier $L^1$, so the iterates converge uniformly on compact sets of inputs.
\end{proof}

\section{The solution in the strip and proof of Proposition~\ref{prop:strip}}\label{sec:return}

We now assemble the full strip solution $W$ of Proposition~\ref{prop:strip} across $[t_0, T]$ and $[0, t_0]$.

\subsection{Slow phase modulation and exact solution on the long cylinder}\label{subsec:long-cyl}

Let $N, Z_b, \Phi$ be as in Lemma~\ref{lem:cutoff_cyl}, and let $Z_p$ be the $2\pi$-periodic short-period solution of Section~\ref{subsec:short-period} (repeated $N$ times to obtain a $2\pi N$-periodic function of $x$). Multiply $V_1$ by $\varrho(X/R_b)\,\varrho(Y/R_b)$, divide by $\nu$, express in $x = \lambda X$, and extend $2\pi N$-periodically to obtain an odd field $\Psi$ satisfying, by \eqref{eq:V_bounds} and \eqref{eq:s_bounds},
\begin{equation}\label{eq:Psi_bound}
\|\Psi\|_{C^m} \le Q^{C_m} e^{-c_1 L}.
\end{equation}
Throughout this subsection, $\mathcal{F}$ denotes the graph right-hand side \eqref{eq:graph-evol} on the long cylinder of period $2\pi N$ with the cutoff kernel $K_{\beta,d}$, exact shear $\widehat{B}$, and prescribed field $\Phi + \Psi$. Write $\mathcal{F}_{\mathrm{self},d}(Z)$ and $\mathcal{F}_{\mathrm{self},\infty}(Z)$ for the self-induced part of \eqref{eq:graph-evol} with the cutoff kernel $K_{\beta,d}$ and the full planar kernel $K_\beta$, respectively.

A direct ansatz $Z_b + Z_p$ would leave an $O(D^{-\frac{9}{10}\beta})$ residual in $C^m$ from the shear cross term $-\lambda \widehat{B} Z_b (Z_p)_x$, the drift $-\lambda \Phi_1 (Z_p)_x$, and the $n = 1$ tail of $(\mathcal{F}_{\mathrm{self},d} - \mathcal{F}_{\mathrm{self},\infty})(Z_p)$, which after multiplication by $\sqrt{N} = D^{\frac{1}{2}+o(1)}$ ($\le D^{0.51}$) would cause the crude $C^m$-to-$H^m$ upper bound to fail to be small when $\beta \le \frac{5}{9}$. We eliminate every $O(D^{-\frac{9}{10}\beta})$ residual uniformly for all $\beta \in (0,1)$ by combining two exact properties: (i) $2\pi$-periodicity of $Z_p$ sharpens its kernel tail from $d^{-\beta}$ to $d^{-1-\beta}$, and (ii) because $Z_b$ and $\Phi_1$ are independent of $y$ up to $O(D^{-1-\frac{9}{10}\beta})$ by \eqref{eq:Ve_Phi_bounds} and \eqref{eq:Zb_grad_bounds}, their leading effect on $Z_p$ is a pure Galilean horizontal phase shift.

First, we prove the sharpened tail estimate on $Z_p$: for every fixed $m \ge 8$,
\begin{equation}\label{eq:Zp_sharp_tail}
\big\|(\mathcal{F}_{\mathrm{self},d} - \mathcal{F}_{\mathrm{self},\infty})(Z_p)\big\|_{C^m}
\le Q^{C_m/\beta} d^{-1-\beta} \|Z_p\|_{C^{m+2}}.
\end{equation}
Indeed, expand $(\mathcal{V}_d - \mathcal{V}_{\mathrm{full}})(Z_p)$ via the polarized multilinear formula \eqref{eq:V-multilin} in physical horizontal variable $X = x/\lambda$. On the flat term ($n = 0$), Lemma~\ref{lem:kernel_est} already gives $O(d^{-1-\beta})$. For $n \ge 1$, the kernel difference $K_\beta - K_{\beta,d}$ vanishes on $|z_1| \le d/2$ (as $|z_2| \le 6 < d/2$):
\begin{itemize}
\item For the horizontal component $\mathcal{V}_1 = -\partial_2 G_\beta$, $|\partial_2^n((1-\varrho(z_1/d))G_\beta(z_1, z_2))| \le C_\beta^{n+1} n! |z_1|^{-2-\beta}$ for every $n \ge 1$ (for $n = 1$, $|\partial_2 G_\beta| = \beta c_{2,\beta}|z_2|\,|z|^{-2-\beta} \le C_\beta |z_1|^{-2-\beta}$), which integrates over $|z_1| \ge d/2$ to $O(d^{-1-\beta})$.
\item For the vertical component $\mathcal{V}_2 = \partial_1 G_\beta$ at degree $n \ge 2$, $|\partial_2^{n-1}\partial_1((1-\varrho(z_1/d))G_\beta)| \le C_\beta^{n+1} n!(|z_1|^{-n-\beta} + d^{-1}|z_1|^{-2-\beta}\mathbf{1}_{|z_1|\le d})$ (using $|\partial_2 G_\beta| \lesssim |z_1|^{-2-\beta}$ when $n = 2$), which also integrates over $|z_1| \ge d/2$ to $O(d^{-1-\beta})$.
\item For the sole remaining term ($\mathcal{V}_2$ at $n = 1$), the kernel $\partial_1((1-\varrho(z_1/d))G_\beta(z_1, z_2))$ is odd in $z_1$, so its horizontal integral vanishes identically against $Z_p(X, y)$ and against the $x$-mean $\overline{Z}_{p,0}(y')$ of $Z_p(X - z_1, y')$. Letting $P_p(X', y')$ be the unique mean-zero $2\pi/\lambda$-periodic horizontal antiderivative of $Z_p - \overline{Z}_{p,0}$ ($\|P_p\|_{C^m} \le C \lambda^{-1}\|Z_p\|_{C^m}$) and integrating once by parts in $z_1$ replaces $\partial_1((1-\varrho(z_1/d))G_\beta)$ by $\partial_1^2((1-\varrho(z_1/d))G_\beta)$, whose $L^1(|z_1|\ge d/2)$ norm is $O_\beta(d^{-1-\beta})$.
\end{itemize}
Returning to $x = \lambda X$ (at cost $Q^{C_m/\beta}$) proves \eqref{eq:Zp_sharp_tail}.

Second, fix a label $y_0 \in E_+$ (say the left endpoint $y_0 = 1$) and define the $y$-independent horizontal profiles
\[
\bar{Z}_b(s,x) := \frac{1}{2}\big(Z_b(s,x,y_0) + Z_b(s,x,-y_0)\big), \qquad
\bar{\Phi}_1(s,x) := \frac{1}{2}\big(\Phi_1(s,x,y_0) + \Phi_1(s,x,-y_0)\big).
\]
Because $Z_b(s,-x,-y) = -Z_b(s,x,y)$ and $\Phi_1(s,-x,-Y) = -\Phi_1(s,x,Y)$, both $\bar{Z}_b$ and $\bar{\Phi}_1$ are real-valued, $2\pi N$-periodic, and \emph{odd} in $x$. Write $\widetilde{Z}_b(s,x,y) := Z_b(s,x,y) - \bar{Z}_b(s,x)$. By \eqref{eq:Ve_Phi_bounds} and \eqref{eq:Zb_grad_bounds},
\begin{equation}\label{eq:Zbar_bounds}
\|\widetilde{Z}_b\|_{C^m} + \|\partial_x \bar{Z}_b\|_{C^m} + \|\Phi_1(\cdot,\cdot,y+Z_b) - \bar{\Phi}_1\|_{C^m} + \|\partial_x \bar{\Phi}_1\|_{C^m}
\le Q^{C_m/\beta} D^{-1 - \frac{9}{10}\beta}.
\end{equation}
Define the slow horizontal phase shift
\begin{equation}\label{eq:phib_def}
\varphi_b(s,x) := -\int_s^0 \lambda(u)\Big(\widehat{B}(u)\bar{Z}_b(u,x) + \bar{\Phi}_1(u,x)\Big)\,du \qquad (s \in [s_0, 0]).
\end{equation}
Then $\varphi_b$ is real-valued, $2\pi N$-periodic and odd in $x$, vanishes at $s = 0$, satisfies $\partial_s \varphi_b = \lambda(\widehat{B}\bar{Z}_b + \bar{\Phi}_1)$, and by \eqref{eq:s0_size}, \eqref{eq:Ve_Phi_bounds}, \eqref{eq:Zb_bounds}, and \eqref{eq:Zbar_bounds} obeys
\begin{equation}\label{eq:phib_bounds}
\|\varphi_b\|_{C^m} \le Q^{C_m/\beta} D^{-\frac{9}{10}\beta}, \qquad
\|\partial_x \varphi_b\|_{C^m} \le Q^{C_m/\beta} D^{-1 - \frac{9}{10}\beta}.
\end{equation}
Define the phase-modulated wave and composite reference graph on the long cylinder by
\begin{equation}\label{eq:Z_ansatz}
\widetilde{Z}_p(s,x,y) := Z_p\big(s,\, x - \varphi_b(s,x),\, y\big), \qquad Z := Z_b + \widetilde{Z}_p.
\end{equation}
Since $\varphi_b(s,-x) = -\varphi_b(s,x)$ and $Z_p$ is odd under $(x,y)\mapsto(-x,-y)$, $\widetilde{Z}_p$ and $Z$ are real-valued, $2\pi N$-periodic in $x$, and odd under $(x,y) \mapsto (-x,-y)$.

We claim that, taking sufficiently many fixed derivatives in $Z_b$ and $Z_p$,
\begin{equation}\label{eq:long_cyl_res}
\|\mathcal{F}(Z) - Z_s\|_{W_*, H^m; [s_0,0]} \le D^{-1/3}
\end{equation}
(using $\omega$ on $I$, and even the stronger unweighted norm on $J$). To prove \eqref{eq:long_cyl_res}, compute
\[
\partial_s \widetilde{Z}_p(s,x,y)
= (\partial_s Z_p)(s, x-\varphi_b, y) - \lambda\big(\widehat{B}\bar{Z}_b + \bar{\Phi}_1\big)(\partial_x Z_p)(s, x-\varphi_b, y)
\]
and subtract the equation for $Z_b$ (with $\Phi$ and $K_{\beta,d}$) and the equation for $Z_p$ evaluated at $(s, x-\varphi_b(s,x), y)$ (with full kernel $K_\beta$ and $\Phi = 0$). We bound each resulting term:
\begin{enumerate}
\item[(a)] {\emergencystretch=5em The residual of $Z_b$ in \eqref{eq:Zb_bounds} and all $\Psi$-terms from \eqref{eq:Psi_bound} contribute at most $Q^{C_m}\sqrt{N} e^{\alpha_0 L}(e^{-\mathsf{M}'} + e^{-c_1 L}) \ll D^{-1}$ in the $W_*$-weighted $H^m$ norm (since $\alpha_0 < c_1/4$ and $\exp(c_1 L) \gg D^2$ by \eqref{eq:hierarchy}).\par}
\item[(b)] In the shear and $\Phi$-drift cross terms, the leading term $-\lambda(\widehat{B}\bar{Z}_b + \bar{\Phi}_1)(\partial_x Z_p)(x-\varphi_b)$ cancels identically against $-\partial_s \varphi_b \cdot (\partial_x Z_p)(x-\varphi_b)$. The remaining cross terms all contain a factor of $\widetilde{Z}_b$, $\partial_x Z_b$, $\partial_x \varphi_b$, $\Phi_1(y+Z_b) - \bar{\Phi}_1$, or $\partial_Y \Phi$ multiplied by $\widetilde{Z}_p$ or $\partial_x \widetilde{Z}_p$; by \eqref{eq:Ve_Phi_bounds}, \eqref{eq:Zbar_bounds}, and \eqref{eq:phib_bounds}, their $C^m$ norm is bounded by $Q^{C_m/\beta} D^{-1-\frac{9}{10}\beta} \|Z_p\|_{C^{m+2}}$.
\item[(c)] For the phase-shift commutator $\mathcal{F}_{\mathrm{self},\infty}(\widetilde{Z}_p)(x,y) - \mathcal{F}_{\mathrm{self},\infty}(Z_p)(x-\varphi_b, y)$, note first that $\partial_x\widetilde{Z}_p = (1 - \partial_x\varphi_b)(\partial_x Z_p)(x - \varphi_b)$ contributes an extra drift term $\lambda \mathcal{V}_1(\widetilde{Z}_p)(\partial_x\varphi_b)(\partial_x Z_p)(x-\varphi_b)$ of size $Q^{C_m/\beta} D^{-1-\frac{9}{10}\beta}\|Z_p\|_{C^{m+2}}$. In the integral \eqref{eq:V-multilin}, change the integration variable to $u' := x' - \varphi_b(s,x')$ (with $u := x - \varphi_b(s,x)$). Then $\widetilde{Z}_p(x,y) - \widetilde{Z}_p(x',y') = Z_p(u,y) - Z_p(u',y')$ identically, the Jacobian satisfies $dx'/du' - 1 = O_{C^m}(\|\partial_x\varphi_b\|_{C^m})$, and the horizontal kernel displacement satisfies $x - x' = (u - u')(1 + \Psi_b(s,u,u'))$ with $\|\Psi_b\|_{C^m} \le C_m\|\partial_x\varphi_b\|_{C^m}$ uniformly in $(u,u')$ (by the fundamental theorem of calculus applied to the inverse diffeomorphism $u \mapsto x$). Since $z_1\partial_1 \partial_2^{n-1} K_\beta(z)$ obeys the same homogeneous bound $C_\beta^{n+1} n! |z|^{-n-\beta}$ as $\partial_2^{n-1} K_\beta(z)$, the commutator is bounded in $C^m$ by $Q^{C_m/\beta} \|\partial_x\varphi_b\|_{C^{m+2}} \|Z_p\|_{C^{m+2}} \le Q^{C'_m/\beta} D^{-1-\frac{9}{10}\beta}\|Z_p\|_{C^{m+2}}$.
\item[(d)] For the kernel tail $(\mathcal{F}_{\mathrm{self},d} - \mathcal{F}_{\mathrm{self},\infty})(\widetilde{Z}_p)$, combining \eqref{eq:Zp_sharp_tail} with the same $u' = x' - \varphi_b(x')$ comparison on the discarded cutoff kernel (where the phase commutator contributes at most $Q^{C_m/\beta}\|\partial_x\varphi_b\|_{C^{m+2}} d^{-\beta}\|Z_p\|_{C^{m+2}} \le Q^{C'_m/\beta} D^{-1-\frac{9}{10}\beta} d^{-\beta}\|Z_p\|_{C^{m+2}} \le Q^{C''_m/\beta} d^{-1-\beta}\|Z_p\|_{C^{m+2}}$) yields $Q^{C_m/\beta} d^{-1-\beta} \|Z_p\|_{C^{m+2}}$.
\item[(e)] Split the self-induced cross term $\mathcal{F}_{\mathrm{self},d}(Z_b + \widetilde{Z}_p) - \mathcal{F}_{\mathrm{self},d}(Z_b) - \mathcal{F}_{\mathrm{self},d}(\widetilde{Z}_p)$ into its vertical-velocity part $\mathcal{V}_2(Z_b + \widetilde{Z}_p) - \mathcal{V}_2(Z_b) - \mathcal{V}_2(\widetilde{Z}_p)$ and its horizontal-transport part $-\lambda \mathcal{V}_1(Z_b + \widetilde{Z}_p)\partial_x(Z_b + \widetilde{Z}_p) + \lambda \mathcal{V}_1(Z_b)\partial_x Z_b + \lambda \mathcal{V}_1(\widetilde{Z}_p)\partial_x \widetilde{Z}_p$ (both with cutoff kernel $K_{\beta,d}$). In the vertical-velocity part, both degree $0$ ($\mathcal{V}_2(0) = 0$) and degree $1$ cancel identically, so every remaining multilinear term has degree $n \ge 2$ and contains at least one factor of $Z_b = \bar{Z}_b + \widetilde{Z}_b$ and at least one factor of $\widetilde{Z}_p$. Terms containing $\widetilde{Z}_b$ are bounded by $Q^{C_m/\beta} D^{-1-\frac{9}{10}\beta}\|Z_p\|_{C^{m+2}}$ via Lemma~\ref{lem:kernel_est} and \eqref{eq:Zbar_bounds}. Terms containing $\bar{Z}_b$ have $\Delta_z \bar{Z}_b = \bar{Z}_b(x) - \bar{Z}_b(x - \lambda z_1)$, bounded by $\lambda |z_1|\,\|\partial_x \bar{Z}_b\|_\infty$: on $|z| \le 1$, the $n$ differences cancel $|z|^{-n-\beta}$ to $|z|^{-\beta} \in L^1(B_1)$; on $|z| \ge 1$ ($|z_2| \le 6$), bounding one $\Delta_z \bar{Z}_b$ by $\lambda|z_1|\|\partial_x\bar{Z}_b\|_\infty$ and the remaining $n - 1$ differences by $2\|f_i\|_\infty$ leaves $|z_1|^{-(n-1)-\beta} \le |z_1|^{-1-\beta} \in L^1(|z_1|\ge 1)$ uniformly in $d$ (for every $n \ge 2$). Summing over $n \ge 2$ yields $Q^{C_m/\beta} D^{-1-\frac{9}{10}\beta}\|Z_p\|_{C^{m+2}}$. For the remaining quasilinear horizontal-transport interaction, define the genuine mixed difference
\[
\mathcal{C}_1(Z_b, \widetilde{Z}_p) := \mathcal{V}_1(Z_b + \widetilde{Z}_p) - \mathcal{V}_1(Z_b) - \mathcal{V}_1(\widetilde{Z}_p) + \mathcal{V}_1(0),
\]
which consists solely of multilinear terms of degree $n \ge 2$ containing both $Z_b$ and $\widetilde{Z}_p$ (the flat velocity $\mathcal{V}_1(0)$ cancels identically), and observe the exact algebraic identity
\begin{align*}
&-\lambda \mathcal{V}_1(Z_b + \widetilde{Z}_p)\partial_x(Z_b + \widetilde{Z}_p) + \lambda \mathcal{V}_1(Z_b)\partial_x Z_b + \lambda \mathcal{V}_1(\widetilde{Z}_p)\partial_x \widetilde{Z}_p\\
&\qquad = -\lambda \mathcal{C}_1(Z_b, \widetilde{Z}_p)\partial_x(Z_b + \widetilde{Z}_p) - \lambda\big(\mathcal{V}_1(\widetilde{Z}_p) - \mathcal{V}_1(0)\big)\partial_x Z_b - \lambda\big(\mathcal{V}_1(Z_b) - \mathcal{V}_1(0)\big)\partial_x \widetilde{Z}_p.
\end{align*}
The first term obeys the identical $Q^{C_m/\beta} D^{-1-\frac{9}{10}\beta}\|Z_p\|_{C^{m+2}}$ bound just established for the multilinear cross terms, the second term directly carries $\partial_x Z_b$, and in the third term every degree $n \ge 1$ of $\mathcal{V}_1(Z_b) - \mathcal{V}_1(0)$ has kernel $|\partial_2^n G_{\beta,d}^{\mathrm{cut}}| \le C_\beta^{n+1} n!\,|z_1|^{-2-\beta}$ on $|z_1| \ge 1$; splitting $Z_b = \bar{Z}_b + \widetilde{Z}_b$ and bounding $\Delta_z\bar{Z}_b$ by $\lambda|z_1|\|\partial_x\bar{Z}_b\|_\infty$ again leaves $|z_1|^{-1-\beta} \in L^1(|z_1|\ge 1)$ uniformly in $d$, yielding $\|\mathcal{V}_1(Z_b) - \mathcal{V}_1(0)\|_{C^m} \le Q^{C_m/\beta} D^{-1-\frac{9}{10}\beta}$ and hence the same bound $Q^{C_m/\beta} D^{-1-\frac{9}{10}\beta}\|Z_p\|_{C^{m+2}}$.
\end{enumerate}
Since $d^{-1-\beta} = (100\mathsf{M})^{1+\beta} D^{-1-\beta} \le Q^{C/\beta} D^{-1-\frac{9}{10}\beta}$, collecting (b)--(e) gives a pointwise $C^m$ bound $Q^{C_m/\beta} D^{-1-\frac{9}{10}\beta} \|Z_p\|_{C^{m+2}}$. By \eqref{eq:Zp_I}--\eqref{eq:Zp_J}, $\|Z_p\|_{C^{m+2}}$ carries the factor $\omega(s)$ on $I$ and $C r(s)$ on $J$. Converting $C^m$ to $H^m$ on the cylinder of period $2\pi N$ multiplies by $C_m \sqrt{N} \le C_m D^{0.51}$, producing
\[
Q^{C_m/\beta} \sqrt{N} D^{-1-\frac{9}{10}\beta}
\le Q^{C'_m/\beta} D^{0.51 - 1 - \frac{9}{10}\beta}
= Q^{C'_m/\beta} D^{-0.49 - \frac{9}{10}\beta}
\le D^{-1/3}
\]
for every $\beta \in (0,1)$, proving \eqref{eq:long_cyl_res}.

We now verify the reference hypotheses for Lemma~\ref{lem:join_IJ} and Section~\ref{subsec:iteration}: on $I$, \eqref{eq:I_ref_small} holds by \eqref{eq:Zb_bounds}, \eqref{eq:Zp_I}, \eqref{eq:phib_bounds}, and \eqref{eq:Psi_bound}; on $J$, write $Z = r Z_1 + (Z - r Z_1)$, where by \eqref{eq:Zb_bounds}, \eqref{eq:Zp_J}, and \eqref{eq:phib_bounds},
\[
\begin{aligned}
\|Z - r Z_1\|_{C^{m+2}} &\le \|Z_b\|_{C^{m+2}} + \|\widetilde{Z}_p - Z_p\|_{C^{m+2}} + \|Z_p - r Z_1\|_{C^{m+2}} \\
&\le Q^{C_m/\beta} D^{-\frac{9}{10}\beta} + C_m L^{-10} r_0 \ll L^{-(2 a_\beta + 4)},
\end{aligned}
\]
verifying \eqref{eq:ref-J} (with $d^{-\beta} \ll L^{-(2a_\beta + 4)}$). Apply Lemma~\ref{lem:join_IJ} and the nonlinear iteration \eqref{eq:picard} with weight $\omega_0 = W_*$, $M_0 = \max W_* = e^{(\log Q)^2} = D^{o(1)}$, $K_m \le Q^{C_m}$, $d_0 \le D^{-1/3}$, and ball radius $b := D^{-1/4}$. By \eqref{eq:hierarchy}, $K_m d_0 \ll b$ and $K_m^2 M_0 b \ll 1$, so we obtain an exact real odd solution of \eqref{eq:graph-evol} on the long cylinder:
\begin{equation}\label{eq:Zplus}
Z_+ := Z_b + \widetilde{Z}_p + f, \qquad \|f\|_{W_*, H^m; [s_0,0]} \le D^{-1/4}.
\end{equation}
Since Sobolev embedding on the cylinder is uniform in $N \ge 1$, \eqref{eq:Zp_I}, \eqref{eq:Zp_J}, \eqref{eq:phib_bounds}, and \eqref{eq:Zplus} imply, at every fixed order $i$,
\begin{align}
\|Z_+(s) - Z_b(s)\|_{C^i} &\le \omega(s)\big(Q^{C_i} r_e + C_i D^{-1/4}\big) && (s \in I), \label{eq:Zplus_I}\\
\|Z_+(s) - r(s) Z_1\|_{C^i} &\le C_i L^{-10} r(s) + D^{-\beta/5} && (s \in J). \label{eq:Zplus_J}
\end{align}
Define $W_+(t,X,Y)$ for $t \in [t_0, T]$ from $Z_+(s(t), \lambda(t) X, y)$ via \eqref{eq:theta-Z}. Then $0 \le W_+ \le 1$, $W_+ = 1$ for $|Y| \le 3/4$, $W_+ = 0$ for $|Y| \ge 2$, and \eqref{eq:W_res} holds on $\Omega_{3D}$ for $t \in [t_0, T]$ by \eqref{eq:Phi_match} and the definition of $\Psi$. At $t = t_0$, using \eqref{eq:Zb_Ze_match}, \eqref{eq:Zplus_I}, and $\omega(s_0) = e^{-\alpha_0 L}$ (with $1 + (Z_+)_y \ge 1/2$ and a factor $Q^{C_i/\beta}$ from returning to physical derivatives in $X$), we obtain
\begin{equation}\label{eq:Wplus_t0}
\|W_+(t_0) - W_e(t_0)\|_{C^i(\{|X| \le R_b/3\})} \le e^{-\alpha_0 L / 2}.
\end{equation}

\subsection{Returning to time zero}\label{subsec:return-zero}

We now work on the whole plane $\mathbb{R}^2$ in $(X,Y)$ variables on the early interval $[0, t_0]$. Let $W_e$ be as in Lemma~\ref{lem:cutoff_cyl}, and set $V^1(t,X,Y) := V_1(t,X,Y)\,\varrho(X/R_b)\,\varrho(Y/R_b)$, which satisfies $\|V^1\|_{C^m} \le C_m e^{-c_1 L}$ and $\|V^1\|_{H^m(\mathbb{R}^2)} \le e^{-c_1 L + C_m l}$ (since $R_b \le e^{Cl}$). Prescribe the terminal correction
\[
u(t_0, X, Y) := \varrho(4X/R_b)\big(W_+(t_0, X, Y) - W_e(t_0, X, Y)\big),
\]
so that $W_e(t_0) + u(t_0)$ is a convex combination of $W_+(t_0)$ and $W_e(t_0)$ agreeing with $W_+(t_0)$ on $|X| \le R_b/8$, supported in $\{|Y| \le 2\}$, and satisfying $\|u(t_0)\|_{H^m(\mathbb{R}^2)} \le e^{-\alpha_0 L/2 + C_m l}$ by \eqref{eq:Wplus_t0}. We solve backwards on $[0, t_0]$ the nonlinear transport problem
\begin{equation}\label{eq:back_u}
\mathcal{T} u = -(V^1 + \nu K_{\beta,d} u) \cdot \nabla W_e, \qquad
\mathcal{T} := \mathcal{L}_M + \big(V^e + V^1 + \nu K_{\beta,d}(W_e + u)\big) \cdot \nabla,
\end{equation}
where all spatial derivatives in Sections~\ref{subsec:return-zero}--\ref{subsec:exact-range} are in $(X,Y)$.

\begin{lemma}[Backward transport on ${[0,t_0]}$ with strip-support Schur bound]\label{lem:return_zero}
For every fixed integer $m \ge 6$, if $L$ is sufficiently large (depending on $m$ and $\beta$), \eqref{eq:back_u} admits a unique solution $u \in C([0,t_0]; H^m(\mathbb{R}^2))$ supported in $\{|Y| \le 3\}$ and satisfying
\begin{equation}\label{eq:u_early_bound}
\sup_{0 \le t \le t_0} \|u(t)\|_{H^m(\mathbb{R}^2)} \le e^{-c_3 L},
\end{equation}
with $c_3 := \alpha_0 / 8 > 0$ independent of $m$.
\end{lemma}

\begin{proof}
At fixed $L$ (hence fixed $d$), Lemma~\ref{lem:op_bounds}(4) gives $\|k_{\beta,d}\|_{L^1(\mathbb{R}^2)} \le C_\beta d^{1-\beta} < \infty$, so $K_{\beta,d}$ is bounded on $H^m(\mathbb{R}^2)$ uniformly on compact time intervals after conjugating out the linear flow of $\mathcal{L}_M$. Standard Picard iteration for transport equations therefore yields local well-posedness backwards from $t_0$ in $H^m(\mathbb{R}^2)$ with continuation as long as $\|u(t)\|_{H^m(\mathbb{R}^2)}$ remains bounded.

To establish a uniform-in-$L$ bound independent of $d^{1-\beta}$, set
\begin{equation}\label{eq:early_weights}
G_* := \max_{[0,t_0]} g, \qquad
\mathcal{A}(t) := \frac{g(t)^2}{G_*^2}, \qquad
C_0(t) := Q^{-610} \max_{0 \le t' \le t} \mathcal{A}(t'), \qquad
D_{ij} := \mathcal{A}^i C_0^j \partial_X^i \partial_Y^j,
\end{equation}
and define the weighted Sobolev norm
\[
N(t) := g(t)^{-1}\left(\sum_{i+j \le m} \|D_{ij} u(t)\|_{L^2(\mathbb{R}^2)}^2\right)^{1/2}.
\]
Both $\mathcal{A}$ and $C_0$ lie in $[e^{-Cl}, 1]$ and satisfy $C_0/\mathcal{A} \le Q^{-610} L^2$, $\mathcal{A}/C_0 \le Q^{610}$, $\mathcal{A}'/\mathcal{A} = 2\chi$, and $C_0' \ge 0$ a.e.\ (as a running maximum).

Consider the bootstrap hypotheses on an interval $[t_*, t_0]$:
\begin{equation}\label{eq:early_boot}
\sup_{t \in [t_*, t_0]} N(t) \le e^{-\alpha_0 L / 4}, \qquad
\operatorname{supp}\big(u(t)\big) \subset \{|Y| \le 3\} \quad (\forall\, t \in [t_*, t_0]).
\end{equation}
Both hold at $t = t_0$ since $N(t_0) \le e^{-\alpha_0 L/2 + C_m l}$ and $\operatorname{supp}(u(t_0)) \subset \{|Y| \le 2\}$.

Because $W_e(t, X, Y)$ vanishes for $|Y| \ge 2$ (Lemma~\ref{lem:cutoff_cyl}), and $u(t)$ is supported in $\{|Y| \le 3\}$ under \eqref{eq:early_boot}, the uniform-in-$d$ horizontal-strip Schur bound \eqref{eq:strip_schur} gives, with constants $C_{\beta,m}$ completely independent of $d$:
\begin{align}
\|K_{\beta,d} W_e\|_{C^m(\mathbb{R}^2)} &\le C_{\beta,m} \|W_e\|_{C^m(\mathbb{R}^2)} \le C_{\beta,m}, \label{eq:Kd_We_unif}\\
\|D_{ij}(K_{\beta,d} u)\|_{L^2(\{|Y|\le 3\})} &\le C_\beta \|D_{ij} u\|_{L^2(\mathbb{R}^2)}, \label{eq:Kd_u_L2}\\
\|K_{\beta,d} u\|_{L^\infty(\mathbb{R}^2)} &\le C_\beta \|u\|_{L^\infty(\mathbb{R}^2)} \le C_\beta \|u\|_{H^2(\mathbb{R}^2)} \le C_\beta e^{C l} N(t), \label{eq:Kd_u_Linf}
\end{align}
where \eqref{eq:Kd_We_unif} and \eqref{eq:Kd_u_Linf} hold on all of $\mathbb{R}^2$ because $\sup_{Y \in \mathbb{R}} \int_{|Y'|\le 3} |Y - Y'|^{-\beta}\,dY' = \frac{2\cdot 3^{1-\beta}}{1-\beta} = O_\beta(1)$, and \eqref{eq:Kd_u_L2} uses the fact that $D_{ij}$ commutes with convolution by $K_{\beta,d}$ and preserves support in $\{|Y| \le 3\}$.

First, we verify the support confinement in \eqref{eq:early_boot} with strict margin. Since $\mathcal{L}_M$ has zero $\partial_Y$-component, the vertical speed of every trajectory of $\mathcal{T}$ on $[t_*, t_0]$ is bounded by
\[
\|V^e\|_\infty + \|V^1\|_\infty + \nu\big(\|K_{\beta,d} W_e\|_\infty + \|K_{\beta,d} u\|_\infty\big)
\le C_\beta \Big(Q^{C/\beta} D^{-\frac{9}{10}\beta} + e^{-c_1 L} + Q^{-1496}\Big)
\]
by \eqref{eq:nu_early}, \eqref{eq:Ve_Phi_bounds}, \eqref{eq:early_boot}, \eqref{eq:Kd_We_unif}, and \eqref{eq:Kd_u_Linf}. Integrating over $[t_*, t_0]$ ($T \le Q^2$) bounds the total vertical displacement along every trajectory by $o(1) < \frac{1}{2}$. Because both the terminal datum $u(t_0)$ and the source $-(V^1 + \nu K_{\beta,d} u)\cdot\nabla W_e$ are supported in $\{|Y| \le 2\}$, the transport equation \eqref{eq:back_u} implies $\operatorname{supp}(u(t)) \subset \{|Y| \le 5/2\}$ for all $t \in [t_*, t_0]$.

Second, we compute the backward energy differential inequality for $N(t)$ on $[t_*, t_0]$. Commuting $\mathcal{L}_M$ through $D_{ij}$ produces $-2i\chi D_{ij} u$ (which cancels $\partial_t \mathcal{A}^i$), $j(C_0'/C_0) D_{ij} u$ (which has the favorable sign when integrating backwards since $C_0' \ge 0$), and $-j b_*(C_0/\mathcal{A}) D_{i+1, j-1} u$; the divergence $2\chi$ of $\mathcal{L}_M$ cancels the derivative of $g(t)^{-2}$ in $N(t)^2$. For any bounded smooth velocity field $V \in \{V^e, V^1, \nu K_{\beta,d} W_e\}$, commuting $D_{ij}$ through $V\cdot\nabla u$ costs at most $C_m(1 + \mathcal{A}/C_0 + C_0/\mathcal{A})\|V\|_{C^m}$ in logarithmic rate (each derivative on $V$ receives at least one weight and $\nabla u$ loses one). On the source $-\nu K_{\beta,d} u \cdot \nabla W_e$, because $\operatorname{supp}(\nabla W_e) \subset \{|Y| \le 2\}$, \eqref{eq:Kd_u_L2} gives a contribution of at most $C_{\beta,m} \nu N(t)$ uniformly in $d$. In the quadratic term $\nu(K_{\beta,d} u)\cdot\nabla u$, the undifferentiated transport vanishes by $\operatorname{div}(K_{\beta,d} u) = 0$, while for every commutator term $\partial^{\gamma_1}(K_{\beta,d} u)\cdot\nabla\partial^{\gamma_2} u$ (supported in $\{|Y|\le 3\}$), applying \eqref{eq:Kd_u_L2}--\eqref{eq:Kd_u_Linf} and converting between $H^m$ and $N$ (at cost $e^{C_m l}$) bounds the contribution by $\nu e^{C_m l} N(t)^2$. Together with the inhomogeneous source $V^1\cdot\nabla W_e$, we obtain
\begin{equation}\label{eq:N_ode}
-N'(t) \le a_m(t)\,N(t) + \nu e^{C_m l} N(t)^2 + e^{-c_1 L + C_m l},
\end{equation}
where, uniformly in $d$ (with neither $\log d$ nor $d^{1-\beta}$),
\[
a_m(t) := C_{\beta,m}\Big(|b_*|\frac{C_0}{\mathcal{A}} + Q^{610}\big(\nu + \|V^e\|_{C^m} + \|V^1\|_{C^m}\big)\Big).
\]
By \eqref{eq:M_hyp1}, \eqref{eq:nu_early}, and \eqref{eq:Ve_Phi_bounds}, $\int_0^{t_0} a_m(t)\,dt \le C_{\beta,m} T(Q^{-607} L^2 + Q^{-886} + Q^{610 + C_m/\beta} D^{-\frac{9}{10}\beta}) = o(1)$. Since $N(t_0) \le e^{-\alpha_0 L/2 + C_m l}$, $c_1 > 4\alpha_0$, and $l = o(L)$, integrating \eqref{eq:N_ode} backwards on $[t_*, t_0]$ yields $N(t) \le e^{-\alpha_0 L/3} \ll e^{-\alpha_0 L/4}$, closing the bootstrap \eqref{eq:early_boot} all the way to $t = 0$. Converting back to $\|u(t)\|_{H^m(\mathbb{R}^2)} \le e^{C_m l} N(t)$ proves \eqref{eq:u_early_bound} with $c_3 = \alpha_0 / 8$.
\end{proof}

\subsection{Exact range $[0,1]$ and gluing at $t_0$}\label{subsec:exact-range}

By \eqref{eq:We_eq} and \eqref{eq:back_u}, $\mathcal{T}(W_e + u) = E_e$. To preserve the exact pointwise bounds $0 \le W \le 1$ required in Section~\ref{sec:comparison}, solve the linear transport equation on $[0, t_0]$ with the now-known velocity in $\mathcal{T}$:
\[
\mathcal{T} W = 0, \qquad W(t_0) = W_e(t_0) + u(t_0).
\]
Since $0 \le W(t_0) \le 1$, we have $0 \le W(t,X,Y) \le 1$ everywhere on $[0, t_0] \times \mathbb{R}^2$. Moreover, as shown in the proof of Lemma~\ref{lem:return_zero}, the total vertical displacement along $\mathcal{T}$ on $[0, t_0]$ is $o(1)$, so $W = 0$ for $|Y| \ge 5/2$ and $W = 1$ for $|Y| \le 1/2$ (hence on $|Y| \le 4\gamma$, since $10\gamma \le 1$).

The difference $e := W_e + u - W$ solves $\mathcal{T} e = E_e$ with $e(t_0) = 0$ and is supported in $\{|Y| \le 3\}$ (as $W_e, u, W$ all vanish for $|Y| \ge 3$). Estimating $D_{ij} e$ in $L^\infty$ along trajectories of $\mathcal{T}$ (using the same cancellation of $\mathcal{A}'$, favorable backward sign of $C_0'$, and the uniform-in-$d$ strip bound \eqref{eq:Kd_u_Linf} for $\nu K_{\beta,d} u$ at order $i + 2$ from Lemma~\ref{lem:return_zero}) yields, at every required fixed order $i$,
\begin{equation}\label{eq:e_bound}
\sup_{0 \le t \le t_0} \|e(t)\|_{C^i(\mathbb{R}^2)} \le e^{-\mathsf{M}'/2},
\end{equation}
since $e^{C_i l} e^{-\mathsf{M}'} \ll e^{-\mathsf{M}'/2}$. Because $\operatorname{supp}(e) \subset \{|Y| \le 3\}$, \eqref{eq:strip_schur} gives $\|K_{\beta,d} e\|_{L^\infty} \le C_\beta \|e\|_{L^\infty} \le C_\beta e^{-\mathsf{M}'/2}$ uniformly in $d$, so replacing $K_{\beta,d}(W_e + u)$ by $K_{\beta,d} W$ in $\mathcal{T} W = 0$ (and replacing $V^e, V^1$ by $V_0, V_1$ on $\Omega_{3D}$ via \eqref{eq:Ve_match}) produces a residual bounded by $C_\beta \nu e^{-\mathsf{M}'/2}\|\nabla W\|_\infty + e^{-\mathsf{M}'}\|\nabla W\|_\infty \le e^{-2\mathsf{M}}$, verifying \eqref{eq:W_res} on $[0, t_0]$.

For $t \in [t_0, T]$, set $W(t,X,Y) := W_+(t,X,Y)$. At $t = t_0$, the two definitions coincide identically on $|X| \le R_b/8$, which contains $|X|, |Y| < R_b/10$ and $\Omega_{3D}$ with ample room for the cutoff convolution $K_{\beta,d}$. Restricting to $|X|, |Y| < R_b/10$ gives a centrally even scalar $W$ continuous on $[0,T]$, with $|\nabla_{X,Y} W| \le Q^{100}$ on $\Omega_{3D}$ (by \eqref{eq:Zplus_I}--\eqref{eq:Zplus_J} on $[t_0, T]$ and Lemmas~\ref{lem:cutoff_cyl}, \ref{lem:return_zero}, and \eqref{eq:e_bound} on $[0,t_0]$), satisfying \eqref{eq:W_res} away from the joining times.

\subsection{Estimates in the gap, outer strip, and matrix $A(t)$}\label{subsec:gap-est}

For the compact strip profile $b$, put $a_{12}^0 := U'(0) > 0$. Whenever $|Y| \le 3\gamma$ or $4 \le |Y| \le 5$, every point $(X,Y)$ lies at vertical distance at least $c > 0$ from $\operatorname{supp}(\theta_Z - b) \subset \{\frac{1}{2} \le |Y'| \le \frac{5}{2}\}$. Since $|k_{\beta,d}(X', Y')| + |\nabla k_{\beta,d}(X', Y')| \le C_\beta (1 + |X'|)^{-1-\beta}$ is integrable in $X' \in \mathbb{R}$ uniformly in $d$, any small graph $Z$ (and similarly any scalar difference $W - b$ supported in $\{|Y'| \in [\frac{1}{2}, \frac{5}{2}]\}$) satisfies
\begin{equation}\label{eq:gap_est}
\|K_{\beta,d}(\theta_Z - b)\|_{C^1(\{|Y| \le 3\gamma\} \cup \{4 \le |Y| \le 5\})} \le C_\beta \|Z\|_\infty.
\end{equation}
The flat shear $b$ has zero vertical velocity $(K_{\beta,d} b)_2 \equiv 0$, and by Lemma~\ref{lem:kernel_est} its horizontal velocity and derivative differ from those of $U_\beta b$ by $O_\beta(d^{-1-\beta})$.
\begin{itemize}
\item On $[0, t_0]$, $\|W - b\|_\infty \le Q^{C/\beta} D^{-\frac{9}{10}\beta} + C e^{-c_3 L}$; on $I$, $\|Z_+ - Z_b\|_\infty \le \omega(s)(Q^C r_e + D^{-1/4})$ and $\|Z_b\|_\infty \le Q^{C/\beta} D^{-\frac{9}{10}\beta}$ by \eqref{eq:Zb_bounds} and \eqref{eq:Zplus_I}. Thus $A(t) = D_{X,Y}(K_{\beta,d} W)(t,0)$ differs from $\binom{0\ a_{12}^0}{0\ 0}$ by at most $C_n Q^{-n}$ for every fixed $n$ on $s \le s_e$.
\item On $J = [s_e, 0]$, \eqref{eq:Zplus_J} gives $\|Z_+(s) - r(s) Z_1\|_{C^i} \le C_i L^{-10} r(s) + D^{-\beta/5}$. Combining \eqref{eq:A21-sign}, \eqref{eq:terminal_J}, \eqref{eq:gap_est}, and $D^{-\beta/5} + L^C/Q \ll L^{-10 a_\beta}$ yields
\[
a_{21} = r(s)\lambda_f^2 G_{\lambda_f}^{(\beta)}(p F)(0) + O_\beta\!\big(r(s)^2 + L^{-10} r(s) + D^{-\beta/5} + L^C/Q\big),
\]
$a_{12} = a_{12}^0 + O_\beta(r(s) + L^{-10 a_\beta})$, and $a_{11} = O_\beta(r(s) + L^{-10 a_\beta})$, which proves \eqref{eq:A_bounds} via \eqref{eq:pos-origin}.
\item On $-2\tau L^{a_\beta} \le s \le 0$, \eqref{eq:graph-evol}, \eqref{eq:terminal_J}, and \eqref{eq:Zplus_J} imply $\|(Z_+)_s\|_{C^1} \le C_\beta r_0 = C_\beta L^{2 - 2 a_\beta}$. Writing $A(t) = D_{X,Y} K_{\beta,d}(b)(0) + D_{X,Y} K_{\beta,d}(\theta_{Z_+} - b)(0)$ and changing variables $X = x/\lambda(s)$ in the separated integral, differentiating in $s$ hits either $Z_+$ (costing $O(r_0)$) or $\lambda(s)$ (where $|\lambda_s| \le L^C/Q \ll r_0$ and the differentiated kernel with factor $X$ remains integrable on the strip of bounded height). Hence $|\partial_s A| \le C_\beta L^{2 - 2 a_\beta}$ without differentiating $V_0$ or $V_1$ in time.
\item For the vertical displacement bounds \eqref{eq:W_vert} and \eqref{eq:W_vert_outer}, the fields $V_0, V_1$ contribute $o(1)$ over $[0,T]$ by \eqref{eq:V_bounds}. For $\nu(K_{\beta,d} W)_2 = \nu(K_{\beta,d}(W - b))_2$, on $[0, t_0]$ we already have $\int_0^{t_0} \nu\|K_{\beta,d} W\|_\infty\,dt \le C_\beta Q^{-1494} \ll 1$; on $I$ and $J$, changing to $ds = \nu\,dt$ and applying \eqref{eq:gap_est}, \eqref{eq:Zb_bounds}, and \eqref{eq:Zplus_I}--\eqref{eq:Zplus_J} gives
\[
\begin{aligned}
&\int_{I \cup J} \sup_{\Omega_{3D} \cap (\{|Y|\le 3\gamma\}\cup\{4\le|Y|\le 5\})} |(K_{\beta,d} W)_2|\,ds \\
&\qquad \le C_\beta |I|\big(Q^{C/\beta} D^{-\frac{9}{10}\beta} + Q^C r_e + D^{-1/4}\big) + C_\beta \int_J \big(r(s) + D^{-\beta/5}\big)\,ds.
\end{aligned}
\]
Since $|I| \le Q^2$, $|I| Q^C r_e \le Q^{C+2} L^{2-2a_\beta} e^{-(\log Q)^2} \to 0$, and $\int_J r(s)\,ds \le r_0/h = \lambda_f^{-1} L^{2 - a_\beta} \le C L^{-18}$, both \eqref{eq:W_vert} and \eqref{eq:W_vert_outer} hold for sufficiently large $L$.
\end{itemize}

\subsection{Initial datum $q^0$ and continuous dependence}\label{subsec:init-cont}

At $t = 0$, Lemmas~\ref{lem:cutoff_cyl} and~\ref{lem:return_zero} together with \eqref{eq:e_bound} show that $\|W(0,\cdot) - b\|_{C^m(\mathbb{R}^2)} \le e^{-c_3 L/2}$ for any prescribed fixed order $m$ and sufficiently large $L$. Multiply $W(0,X,Y)$ by $\varrho(4X/R_b)$, convolve with a fixed nonnegative even smooth mollifier of unit integral and radius $e^{-4\mathsf{M}}$ in $(X,Y)$, return to $z = w(X,Y)^t$, and extend by zero to $\mathbb{T}^2$. This produces a smooth even function $q^0 : \mathbb{T}^2 \to [0,1]$ supported in $|z| < R_b w$, vanishing for $|z_2| \ge 3w$, and equal to $1$ on $|z| \le 3\gamma w$. On $\Omega_{2D}(0)$ the cutoff equals $1$, so the uniform Lipschitz bound on $W(0)$ gives $|q^0(z) - W(0, z_1/w, z_2/w)| \le e^{-2\mathsf{M}}$. Because $\|W(0) - b\|_{C^m} \to 0$ as $L \to \infty$, the constants $C_i$ in \eqref{eq:q0_Cm} depend only on the fixed profile $b$ and cutoff $\varrho$ (through any fixed order $m$, for $L$ sufficiently large depending on $m$ and $\beta$), while mollification yields bounds at every higher order depending on $i, \beta, L$.

Finally, we verify continuous dependence of $q^0$ in $C^\infty$ and $A$ in $C([0,T])$ on compact sets of histories at fixed $L$. Continuity of $Z_p, Z_e, Z_b, \varphi_b, Z_+$, and hence $W_+$ on $[t_0, T]$ was established in Sections~\ref{subsec:cont-dep} and~\ref{sec:slow_part}. For \eqref{eq:back_u} on $[0, t_0]$, conjugate out the linear flow of $\mathcal{L}_M$ at fixed $L$; the conjugated cutoff convolution operators $K_{\beta,d}$ are uniformly bounded on $H^i(\mathbb{R}^2)$ (as $k_{\beta,d} \in L^1(\mathbb{R}^2)$) and converge strongly on $H^i(\mathbb{R}^2)$ under uniform convergence of the linear changes of variables, by Plancherel and continuity of the Fourier multiplier $\widehat{k_{\beta,d}}$ (including at the origin, where it vanishes by oddness). Subtracting two instances of \eqref{eq:back_u} in the conjugated variables, placing the limiting solution (uniformly bounded in $H^m$) on every factor multiplying a coefficient difference, and applying dominated convergence (note $V^1$ and $u(t_0)$ have uniformly bounded support at fixed $L$) shows that the forcing differences vanish in $L^1([0,t_0]; H^{m-1})$, whence the transport energy estimate yields convergence of $u$ in $C([0,t_0]; H^{m-1})$. The linear transport $\mathcal{T} W = 0$ then depends continuously in $C^i_{\mathrm{loc}}$ via the ODE for its trajectories, the joining time $t_0$ varies continuously with matching definitions near $\Omega_{3D}$, and the fixed-radius mollification at $t = 0$ gives continuity of $q^0$ in $C^\infty(\mathbb{T}^2)$ and of $A$ in $C([0,T])$.

Note that all parameter exponents in Section~\ref{sec:params} and the definition of $t_0$ are independent of the differentiation order $m$; at any finite list of orders, we first fix the orders, then the degree in Lemma~\ref{lem:approx-solution}, and finally the lower bound on $L$. This permits the choice $m_j \to \infty$ in Section~\ref{sec:compact_set} and completes the proof of Proposition~\ref{prop:strip}. \qed

\appendix
\section*{Summary of Notation}
\begin{itemize}
\item $\beta \in (0,1)$: fixed gSQG exponent; $U_\beta = J\nabla(-\Delta)^{-1+\beta/2}$, $G_\beta(z) = c_{2,\beta}|z|^{-\beta}$, whole-plane velocity kernel $K_\beta = J\nabla G_\beta$, periodic kernel $k_\beta$, cutoff operator $K_{\beta,d} f = J\nabla(G_{\beta,d}^{\mathrm{cut}} * f)$.
\item Fixed $\beta$-exponents: $a_\beta = \lceil 10(1+\beta)/\beta \rceil \ge 21$, $m_\beta = \lceil 2/\beta \rceil + 5 \ge 8$, $N_\beta = \lceil 100/\beta \rceil$, $N_\beta' = \lceil 4/\beta \rceil$; common time horizon $T = L_1^{a_\beta}$.
\item Strip scales ($j \ge 1$, with $w_j$ for $j \ge 2$): $L_j = L_{j-1}^{5/4}$, $Q_j = \exp((\log L_j)^2)$, $H_1 = 1$, $H_j = Q_j H_{j-1} \le Q_j^3$, $w_j = \exp(-\sqrt{L_{j-1}})$; for fixed $j \ge 2$, $L = L_j$, $l = L_{j-1}$, $Q = Q_j$, $H = H_j$, $H_p = H_{j-1} \le Q^{16/9} < Q^2$, $w = w_j$.
\item Cutoffs, accuracy parameters, and rectangles: $D = \exp(\frac{\beta^2}{10000}\sqrt{l})$, $D_* = D^{N_\beta}$, $R_0 = D_*^{N_\beta'}$, $\mathsf{M} = Q^{10000}$ ($\mathsf{M}_j = Q_j^{10000}$), $\mathsf{M}' = Q^{10001}$, $d = D/(100\mathsf{M})$, $d_1 = \gamma/4$, $R_b = D Q^{1000}$, $B_*(t) \in [\frac{1}{2}, Q^{500}]$, $\Omega_\xi(t) = \{|X| < \xi B_*(t), |Y| < \xi\}$, $r_j = \gamma\delta_j$ ($\delta_1 = 1$), $I_j = [T - \tau L_j^{a_\beta}/H_j, T]$.
\item Linear flow, matrices, and rescaling: $M(t), M_j(t), \widehat{M}_j(t), M_j^o(t), \mathcal{R}_j(t) \in \mathfrak{sl}_2(\mathbb{R})$, $A(t) = D_{X,Y}(K_{\beta,d} W)(t,0)$; $g = |Fe_1|$, $R = g(T)$, $O = (e,e^\perp)$, $\delta = w/g$, $a = H(w/R)^\beta$, $\nu = a/\delta^\beta = H(g/R)^\beta$, $s = -\int_t^T \nu(u)\,du$, $\mathcal{L}_M = \partial_t + (2\chi X + b_* Y)\partial_X$, $\lambda = \lambda_f R^2/g^2$, $x = \lambda X$, $\lambda(t_0) = Q^{3000/\beta}$, $B = b_0/\nu$, $\widehat{B} = b_*/\nu$, $\eta = -\lambda_s/\lambda$.
\item Wave scales, intervals, and cylinder period: $\lambda_c = \kappa_c(0)$, $\lambda_f = \lambda_c - c_* \mu^2 + O(\mu^4)$, $\mu = L^{-a_\beta}$, $h = \lambda_f\mu$, $r_0 = L^2\mu^2 = L^{2-2a_\beta}$, $r(s) = r_0 e^{hs}$, $S = (\log Q)^2/h$, $s_e = -S$, $I = [s_0, s_e]$, $J = [s_e, 0]$; weights $\omega$ (with exponent $\alpha_0$) on $I$, $\Omega$ on $J$, $W_*$ on $I \cup J$; long-cylinder period $2\pi N$ with $N = \lceil Q^{\lceil 3000/\beta\rceil + 2000} D\rceil$.
\item Comparison and spectral objects: older strips $P = P_{j-1}$, subsequent-strip ratio $\epsilon$, rescaled tail $v$; strip-profile width $\varepsilon_0$, plateau margin $\gamma$, terminal constant $\tau$; shear profile $b$, $p = -b'$, $\varphi = \sqrt{|p|}$, $E = \operatorname{supp} p$, $u = \varphi/\|\varphi\|_2$, $\Pi = u \otimes u$, scalar $b_{\mathrm{sc}} = 1 + B$ (written $b$ locally in Sections~\ref{sec:spectral}--\ref{sec:last-interval}), $\vartheta = \min(1, B + \kappa^{1+\beta})$, $G_\kappa^{(\beta)} = (\kappa^2 - \partial_y^2)^{-1+\beta/2}$, $D = \mathcal{B}|_{\mathrm{even}}$, $K = (j\mathcal{B}j)|_{\mathrm{even}}$, spectral bottom $\Delta$, eigenvectors $(q, P)$, growth rate $\sigma = \kappa z$, unstable set $A_+$, high-frequency projection $P_H$, projected high-frequency potential $\mathcal{G}_H = P_H T_0 P_H$, spectral projection $\mathcal{P}$, lift $\mathcal{Z}$, and frozen operator $\mathcal{F}_f$.
\item Constructed graphs: formal series $Z^a$ (Lemma~\ref{lem:approx-solution}), short-period wave $Z_p$ (Section~\ref{subsec:short-period}), slowly varying graphs $Z_e, Z_b$ (Lemma~\ref{lem:cutoff_cyl}), slow phase shift $\varphi_b$, modulated wave $\widetilde{Z}_p$, and long-cylinder solution $Z_+ = Z_b + \widetilde{Z}_p + f$ (Section~\ref{subsec:long-cyl}).
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}